\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]

\hypersetup{pdftitle={Radial pair counts and facet areas in cubic lattices},
  pdfauthor={Kerem Kat}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\vol}{\operatorname{vol}}

\title{Radial pair counts and facet areas in cubic lattices}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID 0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study which facet areas can be recovered from distance
multiplicities in simple, body-centred and face-centred cubic
lattice polytopes. We group facets by cubic symmetry and divide
each family's total area by the length of its primitive normal.
Fix a finite list of allowed families containing $100$. A finite
selection of site counts, radial pair counts and shell deficits
at all positive integer dilations determines a linear combination
of these weights exactly when its coefficient vector belongs to
the span of the quadratic coefficient rows. For the converse we
realize every nonzero rational kernel direction by two equal-volume
polytopes whose selected counts agree at every such dilation.

For each finite family list, some finite set of shells suffices
to recover all family areas from deficits. Even the complete distance data at
every dilation can leave two noncongruent centrally symmetric
crystals indistinguishable. For primitive normals of length at
most $R$, the worst-case cutoff in squared distance is at least
of order $R^3$ and is $O_\varepsilon(R^{7+\varepsilon})$.
If at most $k$ families occur, for fixed $k\ge3$, the worst cutoff
is $R^{2+o(1)}$ even when their identities are unknown.
\end{abstract}

\section{Introduction}\label{sec:intro}
Two simple-cubic crystals can have the same number of atoms and
the same number of nearest-neighbour pairs at \emph{every} positive
integer dilation, even though one has facets of type $110$ and the
other has none. Can a larger collection of distances resolve this
ambiguity? If a collection fails, could measuring the crystals at
more sizes compensate for the missing distances?

\paragraph{An example with three families.}
A family consists of the directions obtained from a primitive
integer normal by permuting coordinates and changing signs.
Write $100,110,111$ for the families of $(1,0,0),(1,1,0),(1,1,1)$.
For each family divide its total area by the length of its
representative and denote the resulting weight by $W_j$.
In this order the polytopes in Figure~\ref{fig:cubes} have weights
$W(P)=(2,4,0)$ and $W(P')=(4,0,2)$.
At dilation $H$ each has $(H+1)^3$ sites and
$2H(H+1)(3H+1)$ ordered nearest-neighbour pairs.
Their weight difference $W(P')-W(P)=2(1,-2,1)$ is invisible
to both counts at all sizes.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.78\linewidth]{figures/unimodular_cubes.png}
\caption{The two images of the unit cube in Theorem~\ref{thm:allorder}(b)
at the same scale. Only the left crystal has $110$ faces, yet the
site and nearest-neighbour counts agree.}
\label{fig:cubes}
\end{figure}

The surface term of each count is a linear function of the weights.
Here are three such functions, written as rows in the same order.
\[
\begin{array}{lcc}
\toprule
\text{Measurement} & \text{Response row} & \text{Pairing with }(1,-2,1)\\
\midrule
\text{Site count (row doubled)} & (1,1,1) & 0\\
\text{First shell deficit} & (1,2,3) & 0\\
\text{Second shell deficit} & (4,6,6) & -2\\
\bottomrule
\end{array}
\]
A shell deficit counts missing neighbours relative to the infinite
lattice. With the site count known, one can pass between deficits
and pair counts on each shell. The first two rows leave exactly one
undetermined direction. The third detects it. The row computation
explains the agreement of the surface terms. Why can all the other
coefficients of the counts agree as well?

\subsection{The inverse problem and its answer}

Let $P$ be a three-dimensional lattice polytope in a cubic lattice
$L$. At size $H$ we observe the sites of $L$ in $HP$. A shell of
index $t$ is the set $V_t$ of displacements $v\in L$ with $\|v\|^2=t$.
Throughout the paper a cutoff refers to \emph{squared} distance,
and $H$ refers to a dilation of one fixed base polytope.
For each family $j$ choose a representative $n_j$ and put
\[
 M_t=\bigl(M_t(n_j)\bigr)_j,\qquad
 M_t(n)=\sum_{v\in V_t}(v\cdot n)_+,
 \qquad x_+=\max(x,0).
\]
For large integer $H$ the deficit on this shell is a polynomial
of degree at most two in $H$. Its quadratic coefficient is
$M_t\cdot W/\covol(L)$. With the same factor $1/\covol(L)$,
the site count has row $g/2$, where $g_j$ generates
$n_j\cdot L$ and is positive. The ordered pair count on
the shell has row $|V_t|g/2-M_t$.

\paragraph{A. Which areas are identifiable? (Theorem~\ref{thm:span})}
Fix a finite list $J$ of allowed families containing $100$. Let
$M$ have the rows of any finite selection of site counts, shell
deficits and ordered shell counts. The answer for the three cubic
lattices of Section~\ref{sec:cubic} is
\[
 \boxed{\quad d\cdot W\ \text{is determined by the data at all sizes}
          \quad\Longleftrightarrow\quad d\in\operatorname{rowspan}_{\R} M.\quad}
\]
Here an observable is determined if any two admissible polytopes
agreeing on the selected measurements for every $H=1,2,\ldots$
give the same value of the observable. For sufficiency, interpolation
at finitely many large sizes already recovers the requisite quadratic
coefficients.

\paragraph{B. Can the other coefficients reveal more? (Theorem~\ref{thm:allorder-all})}
A direction in the kernel of $M$ might never occur as the
difference of two admissible weight vectors. Even if it did,
the volume or the lower-order terms might distinguish the
crystals. We rule out both possibilities. For every nonzero
rational kernel vector we construct two equal-volume lattice
polytopes whose weights differ
by a positive multiple of that vector. The key is that moving a
cutting plane changes a vertex position linearly but can change
a facet area quadratically. At opposite corners we vary the depths
in pairs with fixed sum. Three edge cuts and a change of box dimensions
let us balance the volume and the axis faces as well. The linear
and constant terms then agree simultaneously on every shell.
A common dilation gives agreement from $H=1$
onwards for the selected measurements. Remark~\ref{rem:finiteT}
explains where finiteness enters.

\paragraph{C. How far out must we measure? (Theorems~\ref{thm:angular} and~\ref{thm:cutoff})}
For each finite family list, we can choose finitely many shells whose
deficit rows have full column rank. This holds even for lists omitting
$100$ or containing several normals of the same length.

For all families of length at most $R$, write $T_L(R)$ for
the least cutoff giving full column rank on the deficit rows.
Theorem~\ref{thm:cutoff} gives, for each $\varepsilon>0$,
\[
 R^3\ll T_L(R)\ll_\varepsilon R^{7+\varepsilon}.
\]
For the lower bound we count the rows that remain after removing
repetitions. For the upper bound we recover angular data by
Poisson summation, distinguish normals by marked lattice planes,
and use theta series to control where a nonzero response first
appears. Corollary~\ref{cor:design} gives a polynomial-time choice
of shells and three dilation factors.

\paragraph{D. Do all distances determine the shape? (Theorem~\ref{thm:shape})}
Two noncongruent centrally symmetric crystals have the same counts
at every distance and every positive dilation. Their counts still
agree if we split each shell into cubic symmetry orbits. A single
directed displacement distinguishes them.

\paragraph{Computational evidence.}
The accompanying archive contains eight replayable certificates,
including exact counts at selected scales for examples of
Theorems~\ref{thm:allorder-all} and~\ref{thm:shape} and rank checks
for the shell census. The proofs for arbitrary dilations are analytical.

\paragraph{How close is the counting bound?}
The SC delays at 193 and 514 come from paired second differences,
whereas the delay at 241 comes from two different decompositions
of planar normals. The cutoff stays at 514 for 31 successive lists
while the counting bound rises from 369 to 513. Beyond this interval every list
in the census through $R=36$ attains the bound in all three
lattices (Section~\ref{subsec:small}). The asymptotic
gap between the cubic lower bound and the seventh-power upper
bound remains open. For a fixed number $k\ge3$ of families, the
worst cutoff is $R^{2+o(1)}$ (Theorem~\ref{thm:sparselists}).
The same exponent suffices to discover which families occur and
recover their weights when only the upper bound $k$ is known
(Corollary~\ref{cor:unknown-families}).
Even if we keep the full list and restrict squared distances to
one prescribed residue class modulo an odd squarefree $P\le R$,
the cutoff is $O_\varepsilon(P^{5/2}R^{7+\varepsilon})$
(Theorem~\ref{thm:progression-cut}).

\paragraph{How many sizes are needed?}
With a full-rank set of deficit rows, two proportional sizes
$H,2H$ suffice under the explicit absolute error bound of
Theorem~\ref{thm:twosizes}. Subtracting twice the first deficit
from the second removes the linear term, and integrality lets
us round away the bounded remainder. At one size,
Theorem~\ref{thm:single} bounds
the error by counting short lattice chords. For a class of
simple-cubic crystals of linear size comparable to $n$ with six
allowed families, Theorem~\ref{thm:minimax} proves matching
bounds of order $n$ for the absolute error with site and pair
counts through squared radius ten.

\subsection{Relation to the covariogram and to crystal measurements}
Pair-distance histograms arise in powder diffraction, atomic
pair distribution functions and EXAFS coordination-number analysis.
For the model clusters studied by Jentys \cite{jentys1999},
the first two coordination shells mainly indicate size, while
higher shells are more sensitive to shape. Geometric models
also relate coordination numbers to the shapes of regular
polyhedra \cite{glasnerFrenkel2007}. Other approaches fit
pair distribution functions and Debye-equation patterns
\cite{kodama2006,cervellino2010}. For identical scatterers, grouping
the ordered pairs in the Debye sum \cite[eq.~(3)]{gelisioScardi2016}
by distance gives a term $A_t(H)\sin(Q\sqrt t)/(Q\sqrt t)$
per positive shell after factoring out the common squared form
factor. Here $Q$ is the magnitude of the scattering vector.
We take the counts as exact inputs and ask what one can infer
without choosing a catalogue of candidate shapes.
We assume exact integer dilations of one lattice polytope, with
every lattice site occupied. The results do not cover shape changes
between samples, vacancies, lattice strain or thermal broadening
of the measured distances.

The continuous analogue is the covariogram $g_K(v)=\vol(K\cap(K+v))$ of a convex
body. Its derivative at the origin in direction $u$ is minus the brightness
(projection area) of $K$ orthogonal to $u$ \cite{matheron1975,gardner2006}, and the
full covariogram determines planar convex bodies and three-dimensional convex
polytopes up to translation and point reflection \cite{averkovBianchi2009,bianchi2009}.

In small-angle scattering, the isotropic correlation function of a
homogeneous particle is the spherical mean of $g_K(ru)/\vol(K)$ over
unit vectors $u$. Its slope at $r=0^+$ is $-S/(4\vol(K))$, where
$S$ is the total surface area \cite[Sec.~2]{ciccariello2021}.
Indeed, the mean projection area is $S/4$ by Cauchy's projection
formula. Each lattice shell samples only finitely many directions.
The resulting sums of projection areas (Remark~\ref{rem:forms})
can distinguish facet families.

Gardner, Gronchi and Zong introduced the discrete covariogram
\cite{gardnerGronchiZong2005}. For a finite lattice-convex set and a
primitive displacement, the drop from the value at zero counts the
occupied lattice lines parallel to the displacement. Indeed, a line
with $n>0$ consecutive sites contributes $n$ at zero and $n-1$ at
that displacement. Averkov and Langfeld studied reconstruction of planar
lattice-convex sets and constructed nontrivially homometric lattice-convex sets in every
dimension $d\ge3$ \cite{averkovLangfeld2012,averkovLangfeld2016}.
Our measurements sum the discrete covariogram over a whole
sphere of lattice vectors. We lose the direction of each displacement,
but we can follow the same sum as the crystal grows.
The surface term that appears below agrees with the crystalline perimeter
obtained as a $\Gamma$-limit of lattice pair energies by Del Nin and Petrache
\cite[Thm.~1.1]{delNinPetrache2021}. We extract it exactly from
finitely many dilations and study the resulting inverse problem.

Rosakis obtained exact bond counts for lattice polygons when the
interaction range is smaller than a geometric scale of the polygon
\cite[Lemma~2.3 and Proposition~3.1]{rosakis2014}. We study three-dimensional
crystals with unknown geometry and a prescribed list of possible facet families.

B\'ar\'any and Kantor \cite[Theorem~2]{baranyKantor1999} recover
the sum of the relative volumes of each pair of opposite facets
from site counts over all superlattices. In $\Z^3$ each such
relative area is the facet area divided by the length of its
primitive normal. Our lattice stays fixed and the shell measurements
recover sums over cubic families.

\paragraph{Why the lower coefficients matter.}
A surface term alone describes what survives after rescaling a
large crystal. Our inverse problem gives the observer the entire
count at each size, including contributions from edges and corners.
The construction in Section~\ref{sec:ambiguities} makes those
contributions agree while prescribing a difference of family
weights. This is what makes the row-space obstruction apply to
every reconstruction method.

\paragraph{Guide to the proofs.}
Sections~\ref{sec:polynomial}--\ref{sec:cubic} extract the rows.
Section~\ref{sec:ambiguities} proves that they capture every
identifiable linear observable. Sections~\ref{sec:recovery}
and~\ref{sec:cutoff} show that finitely many shells suffice and
bound the last shell. Sections~\ref{sec:conditioning}
and~\ref{sec:single} treat errors and the number of sizes.
Appendices~\ref{sec:low}--\ref{sec:computations} give optimal
low-index designs and explicit pairs. Appendices~\ref{sec:sparselists}
and~\ref{sec:edges} treat short lists. Appendices~\ref{sec:one-progression}
and~\ref{sec:mask-information} study periodic selection of shells
and its effect on the angular data. Appendix~\ref{sec:short-plane-transform}
uses plane lattices to construct delayed responses and to compute
matrix products. Appendix~\ref{sec:gaussian-stability} shows why
exact separation by Gaussian transforms can coexist with exponentially
small signals at every positive real scale.

\paragraph{Notation for the inverse problem and the cutoff.}
The first group of symbols describes a measurement on a crystal.
The second describes the matrix shared by all crystals with the
same allowed families. The last group occurs in the Fourier
argument for separating the columns of that matrix.

\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}l l l@{}}
\toprule
Symbol & Meaning & Where to look\\
\midrule
$L,P,H$ & Lattice, base polytope, integer dilation & \S\ref{sec:setting}\\
$X_H$ & Sites of the dilated crystal & \S\ref{sec:setting}\\
$V_t$ & Displacements of squared length $t$ & \S\ref{sec:setting}\\
$N_v,D_v$ & Ordered overlaps and losses at $v$ & \S\ref{sec:setting}\\
$A_t,B_t$ & Pair count and deficit on shell $t$ & \S\ref{sec:setting}\\
$\beta_t,c_2$ & Quadratic terms of deficit and site count & \S\ref{sec:leading}\\
\midrule
$n_j,W_j$ & Family representative and normalized area & \S\ref{sec:cubic}\\
$g_j$ & Positive generator of $n_j\cdot L$ & \eqref{eq:linear}\\
$M_t$ & Row of shell responses & \S\ref{sec:cubic}\\
$J(R)$ & Families of normal length at most $R$ & \S\ref{sec:cubic}\\
$T_L,T_L^+$ & Cutoffs without and with the site row & \S\ref{sec:cutoff}\\
\midrule
$m_n$ & Squared length of a primitive normal & \S\ref{sec:recovery}\\
$q,d$ & Squared transverse distance, axial distance & \S\ref{sec:recovery}\\
$b(q,d)$ & Weighted multiplicity of the pair $(q,d)$ & Lemma~\ref{lem:angular}\\
\bottomrule
\end{tabular}
\end{center}

\pdfbookmark[0]{Contents}{contents}
\tableofcontents

\section{The crystal and its measurements}\label{sec:setting}
All polytopes are full-dimensional unless stated otherwise.
Let $L\subset\R^3$ be a lattice with covolume $\covol(L)$ and dual lattice
$L^*=\{a:a\cdot x\in\Z\text{ for all }x\in L\}$. We say $P$ has \emph{rational facet directions} if
each facet $F$ has an outer normal in $L^*$; we write $a_F$ for the primitive one and
$u_F=a_F/\|a_F\|$. Then $P=\{x:a_F\cdot x\le b_F\text{ for all }F\}$. It is a
\emph{lattice polytope} if its vertices lie in $L$, in which case every $b_F$ is an
integer. For an integer $H\ge1$ put $X_H=HP\cap L$. For $v\in L$ and $t\ge0$ define
\[
N_v(H)=|X_H\cap(X_H-v)|,\qquad D_v(H)=|X_H|-N_v(H),\qquad V_t=\{v\in L:\|v\|^2=t\},
\]
the ordered shell count $A_t(H)=\sum_{v\in V_t}N_v(H)$ and the shell deficit
$B_t(H)=|V_t|\,|X_H|-A_t(H)=\sum_{v\in V_t}D_v(H)$. Thus $D_v(H)$ counts atoms
$x\in X_H$ whose translate $x+v$ falls outside the crystal. For $t>0$ unordered pair
counts are $A_t/2$.

\begin{lemma}\label{lem:overlap}
For $v\in\R^3$, $HP\cap(HP-v)=\{x:a_F\cdot x\le Hb_F-(a_F\cdot v)_+\text{ for all }F\}$,
where $s_+=\max(0,s)$.
\end{lemma}
\begin{proof}
The point $x$ lies in both sets if and only if $a_F\cdot x\le Hb_F$ and
$a_F\cdot x\le Hb_F-a_F\cdot v$ for every $F$.
\end{proof}

\section{The polynomial range}\label{sec:polynomial}
For a fixed displacement the two copies of $HP$ in
Lemma~\ref{lem:overlap} have the same facet directions. Only
the offsets change. To count the lattice points of the overlap
we first locate the last dilation at which a candidate vertex
can change feasibility. This also gives a threshold one can
use before the facet offsets of the unknown crystal are known.

This is a special case of the setting of vector partition functions.
In lattice coordinates translate $P$ by a lattice vector into the
positive orthant. The overlap then has nonnegative coordinates,
and adding nonnegative integral slacks gives the matrix $[A\ I]$
for integral right sides. Its nonnegative kernel is trivial by
boundedness. The general chamber result is quasipolynomiality
with a period lattice \cite[\S3.5, Corollaries 1 and 2]{brionVergne1997}.
Here we give an explicit last possible wall, a bound independent
of the facet offsets, and a period bound along the dilation ray.
The slopes of its eventual vertices explain why period one suffices
for lattice polytopes.

In this section fix coordinates in which $L\subseteq\Z^3$, and a presentation
$P=\{x:a_i\cdot x\le b_i,\ 1\le i\le m\}$ with integral rows $a_i$ and
one inequality per facet. Then $b_i$ is integral for lattice polytopes
and belongs to $\frac1D\Z$ for vertices in $\frac1D L$. For a displacement $v$
put $c_i=(a_i\cdot v)_+$. For a set $I$ of three rows with $\det A_I\ne0$ and a further
row $j$, and for a column vector $y\in\R^m$, write
\[
\Delta_{I,j}(y)=\det\begin{pmatrix}A_I& y_I\\ a_j& y_j\end{pmatrix},
\]
a four-by-four determinant. Define the critical value
\[
H_*(P,v)=\max\Bigl(\{0\}\cup\Bigl\{\frac{\Delta_{I,j}(c)}{\Delta_{I,j}(b)}:
\det A_I\ne0,\ j\notin I,\ \Delta_{I,j}(b)\ne0\Bigr\}\Bigr).
\]

\begin{theorem}[Polynomial range]\label{thm:polynomial}
Let $P$ be a lattice polytope and $v\in L$. For every integer $H>H_*(P,v)$, $N_v(H)$
equals $p_v(H)$ for a polynomial $p_v$ of degree at most three. If $\mathcal N$ is a
finite set of integral vectors containing every $a_i$, then
\[
H_*(P,v)\le H_{\mathcal N}(v):=\max\bigl|\det\bigl(n_k,\ (n_k\cdot v)_+\bigr)_{k=1}^4\bigr|,
\]
the maximum over four distinct vectors of $\mathcal N$; this bound does not depend on
$P$. If instead the vertices of $P$ lie in $\frac1D L$, then for each residue
$\rho\bmod D$, $N_v(H)$ agrees with a polynomial of degree at most three for all
$H\equiv\rho\pmod D$ with $H>D\,H_{\mathcal N}(v)$.
\end{theorem}

\begin{proof}
Write $Q_H=\{x:Ax\le Hb-c\}$, so that $N_v(H)=|Q_H\cap L|$ by Lemma~\ref{lem:overlap}.
For a basis $I$ put $p_I=A_I^{-1}b_I$, $r_I=A_I^{-1}c_I$ and $w_I(H)=Hp_I-r_I$, the
unique point at which the rows in $I$ are tight. For $j\notin I$, the slack of row $j$
at $w_I(H)$ is $s_{I,j}(H)=Hb_j-c_j-a_j\cdot w_I(H)$. By the Schur complement,
$\det(A_I)\,(y_j-a_jA_I^{-1}y_I)=\Delta_{I,j}(y)$, hence
\[
\det(A_I)\,s_{I,j}(H)=H\,\Delta_{I,j}(b)-\Delta_{I,j}(c).
\]
This affine function of $H$ has constant sign for $H>\Delta_{I,j}(c)/\Delta_{I,j}(b)$
when $\Delta_{I,j}(b)\ne0$, and constant sign for all $H$ otherwise. Therefore, on the
interval $H>H_*$, the set of feasible bases (those with all slacks nonnegative) and the
set of rows tight at each $w_I(H)$ do not depend on $H$.

For large $H$, $Q_H$ contains a translate of a dilate of a ball, since the shifts
$c_i$ are fixed; so feasible bases exist, and they exist for every $H>H_*$. The
polytope $Q_H$ is bounded, so its vertices are exactly the points $w_I(H)$ of feasible
bases, and the tangent cone at such a vertex is
$T_I=\{y:a_j\cdot y\le0\text{ for every row $j$ tight at }w_I\}$, independent of $H$.
Two feasible bases give the same vertex at one $H>H_*$ if and only if each is tight at
the other's point, which again does not depend on $H$. If $I$ is feasible for all large
$H$, then dividing $Hp_I-r_I\in Q_H$ by $H$ shows $p_I\in P$ with three independent tight
rows, so $p_I$ is a vertex of $P$ and $p_I\in L$.

Brion's theorem \cite[Thm.~2.2]{brion1988} expresses the
lattice-point generating function of a lattice polytope as the sum, over its vertices
$w$, of the generating functions of the vertex cones $w+T_w$, as rational functions.
For vertices in $L'=\frac1r L$ apply the theorem in $L'$ and average
the substitutions $z^x\mapsto\chi(x)z^x$ over all characters of $L'/L$.
This keeps precisely the exponents in $L$, also for each cone by first
working in its own domain of convergence and then using rationality.
This applies to $Q_H$ since its vertices have rational coordinates.
For $H>H_*$ each vertex is $Hp-r$ with $p\in L$, and translation by a lattice vector
multiplies a cone's generating function by a monomial:
\[
\sum_{x\in Q_H\cap L}z^x=\sum_{\text{vertices}}z^{Hp}\,\sigma_{T-r}(z).
\]
Choose lattice coordinates and a linear form $\xi$ that does not vanish on any ray
generator of any of the finitely many cones $T$. Each $\sigma_{T-r}(e^{\tau\xi})$ is a
finite signed sum of terms $e^{\tau\xi\cdot q}/\prod_{k=1}^{3}(1-e^{\tau\xi\cdot g_k})$
with lattice vectors $g_k$ (triangulate $T$ and sum over fundamental parallelepipeds),
so it is meromorphic at $\tau=0$ with a pole of order at most three. The left side is a
Laurent polynomial in $z$, so $N_v(H)$ is the constant term of the Laurent expansion
of the right side at $\tau=0$:
\[
N_v(H)=\sum_{\text{vertices}}\sum_{k=0}^{3}\frac{(H\,\xi\cdot p)^k}{k!}\,
[\tau^{-k}]\,\sigma_{T-r}(e^{\tau\xi}),
\]
a polynomial of degree at most three in $H$.

For the uniform bound, $b$ is integral, so $\Delta_{I,j}(b)$ is a nonzero integer
whenever it is nonzero, and $|\Delta_{I,j}(c)/\Delta_{I,j}(b)|\le|\Delta_{I,j}(c)|$, a
determinant with rows $(n_k,(n_k\cdot v)_+)$ from $\mathcal N$. In the rational case
$b\in\frac1D\Z^m$, so $|\Delta_{I,j}(b)|\ge1/D$, giving $H_*\le DH_{\mathcal N}(v)$; and
for $H=DH'+\rho$ each vertex is $H'(Dp)+(\rho p-r)$ with $Dp\in L$, so the argument above
applies to the variable $H'$ on each residue class.
\end{proof}

For $v=0$ all $\Delta_{I,j}(c)$ vanish, so $|X_H|$ is a polynomial for every $H\ge1$:
this is Ehrhart's theorem in the form we need.

\section{The leading coefficient}\label{sec:leading}
The polynomial range tells us when we may interpolate. We now
identify the coefficient that carries the areas. For a fixed
displacement only a bounded number of lattice layers next to
each facet can lose neighbours. Counting those layers gives the
quadratic term. Where two facets meet the double counting costs
only order $H$.

\begin{lemma}\label{lem:plane}
If $a\in L^*$ is primitive, then $\{a\cdot x:x\in L\}=\Z$ and $L\cap a^\perp$ has
covolume $\covol(L)\,\|a\|$ in the plane $a^\perp$.
\end{lemma}
\begin{proof}
The image $a\cdot L$ is a subgroup $g\Z$ with $g\ge1$, and $a/g\in L^*$, so $g=1$ by
primitivity. Hence $L$ is the disjoint union of the translates $L\cap\{a\cdot x=m\}$,
$m\in\Z$, of $L_a=L\cap a^\perp$, consecutive planes being at distance $1/\|a\|$.
Comparing volumes of a large ball gives $\covol(L)=\covol(L_a)/\|a\|$.
\end{proof}

\begin{theorem}[Leading coefficient]\label{thm:leading}
Let $P$ be a full-dimensional polytope with rational facet directions and $v\in L$. As $H\to\infty$ through
integers,
\[
D_v(H)=H^2\lambda_v(P)+O_{P,v}(H),\qquad
\lambda_v(P)=\frac1{\covol(L)}\sum_F\area(F)\,(u_F\cdot v)_+ .
\]
Consequently $B_t(H)=\beta_t(P)H^2+O(H)$ with
\[
\beta_t(P)=\frac1{\covol(L)}\sum_F\area(F)\,R_t(u_F),\qquad
R_t(u)=\sum_{v\in V_t}(v\cdot u)_+ .
\]
\end{theorem}

\begin{proof}
For a facet $F$ write $k_F=a_F\cdot v\in\Z$. An atom $x\in X_H$ is lost exactly when
$a_F\cdot x>Hb_F-k_F$ for some $F$, which requires $k_F>0$. Let $\Lambda_F$ be the set of
such atoms for a given $F$, so that $\{x\in X_H:x+v\notin HP\}=\bigcup_{k_F>0}\Lambda_F$.

\emph{Single layers.} Since $a_F\cdot x$ is an integer (Lemma~\ref{lem:plane}), $\Lambda_F$ is
the union over the $k_F$ integers $m\in(Hb_F-k_F,Hb_F]$ of the sets
$S_m=L\cap HP\cap\{a_F\cdot x=m\}$, each the set of points of a translate of the plane
lattice $L_{a_F}$ in the convex polygon $K_m=HP\cap\{a_F\cdot x=m\}$. For a convex polygon
$K$ in a plane lattice of covolume $\gamma$, the number of lattice points differs from
$\area(K)/\gamma$ by at most $C(\operatorname{perimeter}(K)+1)$, with $C$ depending only on
the lattice: compare with the fundamental cells meeting $K$, and note that the cells
meeting $\partial K$ lie in a neighbourhood of bounded width. Here the perimeter of $K_m$
is $O(H)$. The section area of $P$ at depth $\delta$ below the plane of $F$ is a
continuous piecewise quadratic function of $\delta$, so it equals $\area(F)+O(\delta)$;
scaling, $\area(K_m)=H^2\area(F)+O(H)$ because the depth of $K_m$ below $HF$ is at most
$k_F/\|a_F\|$. With Lemma~\ref{lem:plane},
\[
|\Lambda_F|=k_F\Bigl(\frac{H^2\area(F)}{\covol(L)\|a_F\|}+O(H)\Bigr)
=\frac{H^2\area(F)\,(u_F\cdot v)}{\covol(L)}+O(H).
\]

\emph{Pairwise overlaps.} Let $F\ne G$ and put
$\varphi(y)=(b_F-a_F\cdot y)/\|a_F\|+(b_G-a_G\cdot y)/\|a_G\|$, a linear function that is
nonnegative on $P$. If $F\cap G=\emptyset$ then $\varphi\ge\varphi_0>0$ on $P$; otherwise
$E=F\cap G=P\cap\{\varphi=0\}$ is a face. In the second case let $\varphi_0>0$ be the
least value of $\varphi$ at vertices of $P$ outside $E$. Writing $y\in P$ as a convex
combination $\sum\lambda_ip_i$ of vertices and moving the weight of the vertices outside
$E$ to a point of $E$ shows
$\operatorname{dist}(y,E)\le\operatorname{diam}(P)\,\varphi(y)/\varphi_0$. An atom of
$\Lambda_F\cap\Lambda_G$ is $x=Hy$ with $y\in P$ and $\varphi(y)\le2r/H$, where
$r=\max(k_F/\|a_F\|,k_G/\|a_G\|)$. In the first case this is impossible for $H>2r/\varphi_0$.
In the second, $x$ lies within $2r\operatorname{diam}(P)/\varphi_0$ of $HE$, a point or a
segment of length $O(H)$, so $|\Lambda_F\cap\Lambda_G|=O(H)$.

By the Bonferroni inequalities $D_v(H)=\sum_{k_F>0}|\Lambda_F|+O(H)$, and
$u_F\cdot v=k_F/\|a_F\|$. Summing over $v\in V_t$ gives the statement for $B_t$.
\end{proof}

\begin{remark}[Equivalent forms]\label{rem:forms}
The function $R_t$ is the support function of the zonotope
$Z_t=\sum_{v\in V_t}[0,v]$, so $\sum_F\area(F)R_t(u_F)=3V(P,P,Z_t)$, a mixed volume
\cite[Sec.~5.1]{schneider2014}. By Cauchy's projection formula
$\sum_F\area(F)(u_F\cdot w)_+=\vol_2(P\,|\,w^\perp)=:b_P(w)$ for unit $w$, since
$\sum_F\area(F)u_F=0$. Hence
\[
\beta_t(P)=\frac{\sqrt t}{\covol(L)}\sum_{v\in V_t}b_P\bigl(v/\|v\|\bigr):
\]
at leading order a radial shell measures the brightness function of the crystal summed
over the directions of the shell, in agreement with the derivative of the covariogram at
the origin \cite{matheron1975,gardner2006}. For a primitive $v$ and a lattice-convex set,
$D_v$ counts the lattice lines parallel to $v$ that meet the set
\cite{gardnerGronchiZong2005}.
\end{remark}

\begin{corollary}[Finite-difference extraction]\label{cor:differences}
Let $P$ be a lattice polytope and $H_t=\max_{v\in V_t}H_*(P,v)$. For integers $H>H_t$,
\[
B_t(H)=\beta_tH^2+\mu_tH+\nu_t,\qquad
B_t(H+2)-2B_t(H+1)+B_t(H)=2\beta_t .
\]
If the vertices of $P$ lie in $\frac1DL$, then
$B_t(H+2D)-2B_t(H+D)+B_t(H)=2D^2\beta_t$ for $H>D\max_{v\in V_t}H_{\mathcal N}(v)$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:polynomial} with $v$ and with $v=0$, $D_v(H)$ agrees with a polynomial of
degree at most three for $H>H_t$; by Theorem~\ref{thm:leading} it is $O(H^2)$, so its cubic
coefficient vanishes and its quadratic coefficient is $\lambda_v$. Sum over $V_t$. In
the rational case apply the same argument to each residue class; the quadratic
coefficient of every class is $\beta_t$, since Theorem~\ref{thm:leading} holds for rational
polytopes.
\end{proof}

The coefficients $\mu_t$ and $\nu_t$ are the edge and vertex terms: they collect the
$O(H)$ corrections from lattice planes near edges, the pairwise overlaps, and the
constant contributions near vertices. They have lower degree, and the second difference
removes both.

\begin{example}[Residue classes are necessary]\label{ex:residue}
In $L=\Z^3$ let $P=[0,\frac12]\times[0,1]^2$, so $D=2$. The atoms of $X_H$ lie on
$(H+1)^2+2(\lfloor H/2\rfloor+1)(H+1)$ lattice lines parallel to coordinate axes, and since
the six vectors of $V_1$ are primitive, $B_1(H)$ is twice that number. Its step-one
second differences alternate in sign ($-4,24,-12,32,\dots$), while the step-two second
differences equal $32=2\cdot2^2\beta_1$ with $\beta_1=4$.
\end{example}

\begin{example}[Thresholds must grow with the shell]\label{ex:threshold}
Let $P=\{x\ge0,\ x_1+x_2+x_3\le1\}$ in $\Z^3$ and put
$g(v)=\max(\sum_i(v_i)_+,\sum_i(v_i)_-)$. By Lemma~\ref{lem:overlap}, $HP\cap(HP-v)$ is the
lattice translate by $(-v)_+$ of $(H-g(v))P$, so $N_v(H)=\binom{H-g(v)+3}{3}$ for
$H\ge g(v)$ and $0$ otherwise. The polynomial continuation agrees with $N_v$ except at
$H\le g(v)-4$. Let $t=3a^2$ with $a\ge2$ and $H=3a-4$. Every $v\in V_t$ has
$g(v)\le\sum_i|v_i|\le3a$, with $g(v)=3a$ only for $v=\pm(a,a,a)$ by the equality case of
Cauchy--Schwarz. These two vectors contribute $0$ to $A_t(H)$ but $-1$ each to the
continuation; all others agree. So the shell polynomial misses $A_t(3a-4)$ by exactly
two, and no threshold of order $o(\sqrt t)$ works uniformly in $t$.
\end{example}

\begin{proposition}[Site counts]\label{prop:site}
For a lattice polytope,
$|X_H|=\frac{\vol(P)}{\covol(L)}H^3+c_2H^2+c_1H+1$ for all $H\ge0$, with
\[
c_2=\frac1{2\covol(L)}\sum_F\frac{\area(F)}{\|a_F\|}.
\]
\end{proposition}
\begin{proof}
Ehrhart polynomiality including $H=0$ \cite[Sec.~3.1]{brion1988}
gives the constant term $1$. Counting fundamental cells gives the leading
coefficient, since cells meeting the boundary lie in a fixed-width strip
of volume $O(H^2)$. By Ehrhart--Macdonald reciprocity
\cite[Theorem~(4.6)]{macdonald1971} (see also \cite{beckRobins2015}),
the number of interior lattice points of $HP$ is
$-|X_{-H}|$ evaluated as a polynomial, so the boundary count is
$2c_2H^2+O(H)$. The boundary consists of the facets $HF$, which pairwise meet in
$O(H)$ lattice points; each $HF$ contains $H^2\area(F)/(\covol(L)\|a_F\|)+O(H)$ lattice
points by Lemma~\ref{lem:plane} and the polygon estimate in the proof of Theorem~\ref{thm:leading}.
\end{proof}

\section{Cubic lattices}\label{sec:cubic}
We specialize the layer count to the three lattices of the
inverse problem. The choice of coordinates matters twice, for
the shell indices and for the primitive vector in the dual lattice.

\subsection{Coordinates and family weights}
The simple cubic lattice is $\mathrm{SC}=\Z^3$. For the two
centred lattices we choose the conventional cell edge to be two,
so that
\[
\begin{aligned}
 \mathrm{BCC}&=\{x\in\Z^3:x_1\equiv x_2\equiv x_3\pmod{2}\},\\
 \mathrm{FCC}&=\{x\in\Z^3:x_1+x_2+x_3\equiv0\pmod{2}\}.
\end{aligned}
\]
The covolumes are $1,4,2$ respectively. All three lattices and every shell $V_t$ are
invariant under the group $O_h$ of $48$ signed coordinate permutations.
From here on, positive shell indices $t$ are integers.

\begin{definition}
A \emph{facet family} is an $O_h$-orbit of primitive integral directions; it is labelled
by the decreasing absolute entries of a representative, and the six low-index examples use the representatives
$n_{100}=(1,0,0)$, $n_{110}=(1,1,0)$, $n_{111}=(1,1,1)$, $n_{210}=(2,1,0)$,
$n_{211}=(2,1,1)$, $n_{221}=(2,2,1)$. For a polytope whose outer facet normals lie in
declared families $J$, the \emph{family weight} is
$W_j=\sum_{F\in j}\area(F)/\|n_j\|$, and the integral \emph{response} of shell $t$ is
$M_t(n)=\sum_{v\in V_t}(v\cdot n)_+$.
\end{definition}

Because $V_t$ is $O_h$-invariant, $R_t(u_F)=M_t(n_j)/\|n_j\|$ for every facet in family
$j$, so Theorem~\ref{thm:leading} and Proposition~\ref{prop:site} read
\begin{equation}\label{eq:linear}
\covol(L)\,\beta_t=\sum_{j\in J}M_t(n_j)\,W_j,\qquad
\covol(L)\,c_2=\tfrac12\sum_{j\in J}g_j\,W_j,
\end{equation}
where $g_j$ is the positive generator of $n_j\cdot L$, so that $a_F=n_j/g_j$ up to the
orbit action. Only the family totals enter: redistributing area among the facets of one
family changes no leading coefficient of any shell or of the site count.

We write $J(R)$ for all families whose primitive integral
representative has Euclidean length at most $R$. The length
bound concerns the representative in $\Z^3$, even when the
primitive dual normal is $n_j/g_j$.

\subsection{Common shells and orbit sums}
\begin{lemma}[Reduction to simple-cubic shells]\label{lem:reduction}
For every $t\ge1$: $V_{4t}^{\mathrm{SC}}=2V_t^{\mathrm{SC}}$;
$V_t^{\mathrm{FCC}}=V_t^{\mathrm{SC}}$ for even $t$ and is empty for odd $t$;
$V_t^{\mathrm{BCC}}=V_t^{\mathrm{SC}}$ if $t\equiv3\pmod8$,
$V_t^{\mathrm{BCC}}=2V_{t/4}^{\mathrm{SC}}$ if $4\mid t$, and $V_t^{\mathrm{BCC}}$ is empty
otherwise. Consequently each nonempty shell gives a simple-cubic row
or twice one, and the rows at $t$ and $4t$ are proportional when both shells are nonempty.
\end{lemma}
\begin{proof}
Squares are $0$ or $1$ modulo $4$, and $0,1,4$ modulo $8$. A sum of three squares divisible
by $4$ has all terms even, which gives $V_{4t}^{\mathrm{SC}}=2V_t^{\mathrm{SC}}$. Since
$x^2\equiv x\pmod2$, $\|x\|^2\equiv x_1+x_2+x_3$, which is the FCC statement. A BCC vector
has all coordinates odd, so $\|x\|^2\equiv3\pmod8$, or all even, so $4\mid\|x\|^2$;
conversely $\|x\|^2\equiv3\pmod8$ forces all coordinates odd, and $4\mid\|x\|^2$ forces
all even.
\end{proof}

\begin{lemma}[Orbit sums]\label{lem:orbit}
For $v,n\in\R^3$,
\[
\Phi_n(v):=\sum_{g\in O_h}(gv\cdot n)_+=2\sum_{\sigma\in S_3}
\max\Bigl(\sum_i|v_{\sigma(i)}n_i|,\ 2\max_i|v_{\sigma(i)}n_i|\Bigr),
\]
and $M_t(n)=\frac1{48}\sum_{v\in V_t}\Phi_n(v)$.
\end{lemma}
\begin{proof}
For $x_1\ge x_2\ge x_3\ge0$, pairing each sign vector with its negative gives
\[
\begin{aligned}
 \sum_{\varepsilon\in\{\pm1\}^3}\Big(\sum_i\varepsilon_ix_i\Big)_+
 &= (x_1+x_2+x_3)+(x_1+x_2-x_3)\\
 &\quad +(x_1-x_2+x_3)+|x_1-x_2-x_3|\\
 &=2\max(x_1+x_2+x_3,2x_1).
\end{aligned}
\]
An element of $O_h$ is a
permutation followed by signs, and $gv\cdot n$ is a signed sum of the products
$v_{\sigma(i)}n_i$. The second identity averages
$\sum_{v\in V_t}(v\cdot n)_+=\sum_{v\in V_t}(gv\cdot n)_+$ over $g$.
\end{proof}

\paragraph{Flat surfaces and broken bonds.}
Mackenzie, Moore and Nicholas \cite[eq.~(1)]{mackenzie1962}
compute the density of broken bonds in each direction across
an atomically flat surface. Summing over a shell gives
$M_t(n)/(\covol(L)\|n\|)$ per unit area in our coordinates.
For primitive $n=(h,k,l)$ with $h\ge k\ge l\ge0$, their
nearest-neighbour totals $N_T$ are precisely
\[
 M_3^{\rm BCC}(n)=
 \begin{cases}
 4h & h\ge k+l,\\
 2(h+k+l) & h<k+l,
 \end{cases}
 \qquad M_2^{\rm FCC}(n)=4h+2k .
\]
Indeed their reference area $2\Omega|\boldsymbol h|$ is
$a^2\|n\|$ in BCC and $a^2\|n\|/2$ in FCC for conventional
cell edge $a$ \cite[eqs.~(10), (14) and Tables~2, 7]{mackenzie1962}.
Setting $a=2$ gives $\covol(L)\|n\|$ in each case.
The BCC boundary $h=k+l$ in their equation~(13) is the
change of maximum in \cref{lem:orbit} for the eight signs of
$(1,1,1)$. In FCC the three coordinate pairs contribute
$2h,2h,2k$. Our inverse problem asks which area combinations
the shell totals determine on finite crystals when edge and
vertex contributions are unknown.

Table~\ref{tab:rows} lists the integral rows, which also give every BCC and FCC row by
Lemma~\ref{lem:reduction}: the BCC shell $4t$ has row $2M_t$, and BCC shells with
$t\equiv3\pmod 8$ coincide with SC shells.

\begin{table}[t]
\centering\small
\begin{tabular}{rrl|rrrrrr|l}
$t$ & $|V_t|$ & representative & 100 & 110 & 111 & 210 & 211 & 221 & lattices\\
\hline
1 & 6 & $(1,0,0)$ & 1 & 2 & 3 & 3 & 4 & 5 & SC\\
2 & 12 & $(1,1,0)$ & 4 & 6 & 6 & 10 & 10 & 12 & SC, FCC\\
3 & 8 & $(1,1,1)$ & 4 & 4 & 6 & 8 & 8 & 10 & SC, BCC\\
4 & 6 & $(2,0,0)$ & 2 & 4 & 6 & 6 & 8 & 10 & SC, BCC, FCC\\
5 & 24 & $(2,1,0)$ & 12 & 20 & 24 & 30 & 32 & 40 & SC\\
6 & 24 & $(2,1,1)$ & 16 & 20 & 24 & 32 & 36 & 44 & SC, FCC\\
8 & 12 & $(2,2,0)$ & 8 & 12 & 12 & 20 & 20 & 24 & SC, BCC, FCC\\
9 & 30 & $(3,0,0)$ & 23 & 30 & 39 & 49 & 56 & 65 & SC\\
10 & 24 & $(3,1,0)$ & 16 & 28 & 36 & 42 & 48 & 60 & SC, FCC\\
11 & 24 & $(3,1,1)$ & 20 & 28 & 36 & 44 & 48 & 62 & SC, BCC\\
12 & 8 & $(2,2,2)$ & 8 & 8 & 12 & 16 & 16 & 20 & SC, BCC, FCC\\
13 & 24 & $(3,2,0)$ & 20 & 32 & 36 & 50 & 52 & 64 & SC\\
14 & 48 & $(3,2,1)$ & 48 & 64 & 72 & 100 & 108 & 132 & SC, FCC\\
16 & 6 & $(4,0,0)$ & 4 & 8 & 12 & 12 & 16 & 20 & SC, BCC, FCC\\
17 & 48 & $(4,1,0)$ & 48 & 68 & 90 & 110 & 124 & 150 & SC\\
18 & 36 & $(4,1,1)$ & 36 & 54 & 66 & 86 & 94 & 116 & SC, FCC\\
19 & 24 & $(3,3,1)$ & 28 & 36 & 42 & 60 & 64 & 74 & SC, BCC\\
20 & 24 & $(4,2,0)$ & 24 & 40 & 48 & 60 & 64 & 80 & SC, BCC, FCC\\
21 & 48 & $(4,2,1)$ & 56 & 80 & 96 & 120 & 132 & 168 & SC\\
22 & 24 & $(3,3,2)$ & 32 & 36 & 48 & 64 & 68 & 80 & SC, FCC\\
\hline
site & & $g_j$, SC & 1 & 1 & 1 & 1 & 1 & 1 & \\
site & & $g_j$, BCC & 1 & 2 & 1 & 1 & 2 & 1 & \\
site & & $g_j$, FCC & 1 & 1 & 2 & 1 & 1 & 1 & \\
\end{tabular}
\caption{Simple-cubic responses $M_t(n_j)$ for $t\le22$ (every nonempty shell), a
lexicographically largest sorted representative, and the lattices in which the shell occurs with this
row. The last rows give the site coefficients $g_j$ of \eqref{eq:linear}.
For a shell with several orbits, sum $|O|\Phi_n(v_O)/48$ over
the orbits $O$, with one representative $v_O$ per orbit.}
\label{tab:rows}
\end{table}

Let $J_k$ consist of the first $k$ families in the order
$100,110,111,210,211,221$. A set $T$ of positive shells is \emph{sufficient} for $J_k$
if the $|T|\times k$ matrix $(M_t(n_j))$ has rank $k$. With the site count we allow
the extra row $(g_j/2)$, labelled by $0$.

\section{Exact identifiability and geometric realization}\label{sec:ambiguities}

A raw pair count carries a different row from a deficit if the
site count is unavailable. The identity $A_t=|V_t||X_H|-B_t$
explains the third column below. All rows use the same factor
$\covol(L)$, which does not affect their span.

\begin{theorem}[Main theorem on identifiable observables]\label{thm:span}
Let $L$ be SC, BCC or FCC. Consider all lattice polytopes with facet
families in a fixed finite list $J$ containing $100$. Select
finitely many measurements from the following list, each observed at all
positive integer dilations:
\[
 \begin{array}{c|ccc}
 \text{measurement}& |X_H| & B_t(H)& A_t(H)\\ \hline
 \text{row}& g/2 & M_t & |V_t|g/2-M_t .
 \end{array}
\]
A real linear observable $d\cdot W$ is determined exactly if and only if
$d$ belongs to the real span of the selected rows. In particular full
recovery is equivalent to full column rank. Every nonzero rational kernel
direction is realized by a pair agreeing on all selected measurements
at every positive integer dilation.
\end{theorem}

Interpolation gives sufficiency. To prove necessity we must realize
a kernel vector without revealing it through any other coefficient.
We first illustrate this cancellation for cubes, then prove it for
arbitrary lists in Theorem~\ref{thm:allorder-all}.

\subsection{The three-family example revisited}
We return to the two crystals of Section~\ref{sec:intro}.
Writing them as images of the unit cube explains how the
nearest-neighbour counts can agree in every degree.

\begin{theorem}[All-order realizability by unimodular cubes]\label{thm:allorder}
\textup{(a)} Let $N\in GL_3(\Z)$ have rows $n_1,n_2,n_3$, let $a_1,a_2,a_3\ge1$ be integers and
$P=N^{-1}\prod_i[0,a_i]$. Then $P$ is a lattice polytope of $\Z^3$ with facet normals
$\pm n_i$, $W(P)=2\sum_ia_ja_k\,e_{j(n_i)}$ ($\{i,j,k\}=\{1,2,3\}$, $j(n)$ the family of
$n$), and for every $H\ge0$ and $v\in\Z^3$
\[
|X_H|=\prod_i(Ha_i+1),\qquad N_v(H)=\prod_i\bigl(Ha_i+1-|n_i\cdot v|\bigr)_+ .
\]
\textup{(b)} In SC let $P$ and $P'$ be the unit cubes ($a_i=1$) of
$N=\left(\begin{smallmatrix}1&1&0\\0&1&1\\0&0&1\end{smallmatrix}\right)$ and
$N'=\left(\begin{smallmatrix}1&1&1\\0&1&0\\0&0&1\end{smallmatrix}\right)$, spanned by
$(1,0,0),(-1,1,0),(1,-1,1)$ and by $(1,0,0),(-1,1,0),(-1,0,1)$. For every $H\ge1$,
$|X_H|=|X'_H|=(H+1)^3$ and $A_1(H)=A'_1(H)=2H(H+1)(3H+1)$, while
$W(P)=(2,4,0,0,0,0)$ and $W(P')=(4,0,2,0,0,0)$.
\textup{(c)} Hence all-order realizability holds for SC, $J=\{100,110,111\}$ and $T=\{1\}$
with the site row: the kernel is spanned by $(1,-2,1)$, and $(P',P)$ and $(P,P')$ realize
$c$ and $-c$ with $\lambda=2$.
\end{theorem}

\begin{proof}
(a) The map $x\mapsto Nx$ is a bijection of $\Z^3$ carrying $HP\cap\Z^3$ to the box
$B_H=\prod_i[0,Ha_i]\cap\Z^3$ and $\{x\in X_H:x+v\in X_H\}$ to $\{z\in B_H:z+Nv\in B_H\}$, whose
$i$-th coordinate ranges over an interval of $(Ha_i+1-|n_i\cdot v|)_+$ integers. The facet
of $P$ with normal $n_i$ is the image of a face $a_j\times a_k$ rectangle under the unimodular
map $N^{-1}$, so its lattice area is $a_ja_k$, which is its contribution $\area(F)/\|n_i\|$ to
$W$; the opposite facet contributes the same.
(b) The columns of $N$ and $N'$ are $(1,0,0),(1,1,0),(0,1,1)$ and $(1,0,0),(1,1,0),(1,0,1)$, so
$Nv=N'v$ for $v=\pm e_1,\pm e_2$, and $N'(\pm e_3)$ is $N(\pm e_3)$ with the first two
coordinates swapped, a symmetry of the box. By (a) the overlaps correspond bijectively,
$N_{\pm e_1}=H(H+1)^2$ and $N_{\pm e_2}=N_{\pm e_3}=H^2(H+1)$ for both cubes. The rows of $N$
lie in the families $110,110,100$ and those of $N'$ in $111,100,100$, which gives the weights.
(c) The rows of Table~\ref{tab:rows} for shell $1$ and the SC site row restricted to $J$ are
$(1,2,3)$ and $(1,1,1)$, with kernel $\R(1,-2,1)$, and $W(P')-W(P)=2(1,-2,1)$.
\end{proof}

This example also gives agreement at the infinite SC shell set
$\{4^j:j\ge0\}$. Indeed the same column permutations work for all
multiples of the coordinate vectors, including shifts larger than the box.

\subsection{Which coefficients depend only on the vertices?}\label{subsec:vertex}
For a general list it is useful to separate two tasks. We shall
adjust the areas by varying the cut depths, while preserving the
local facet systems that control the terms of lower degree.
The next expansion explains why it suffices to balance certain
linear functions of the vertex positions.
For a vertex $p$ of a lattice polytope $P=\{x:a_i\cdot x\le b_i\}$ and $v\in L$ put
\[
K_p(v)=\{y\in\R^3:\ a_j\cdot y\le-(a_j\cdot v)_+\ \text{for every row $j$ tight at $p$}\},
\]
a pointed rational polyhedron that depends only on the \emph{local system}
$R_p=\{a_j:\ j\text{ tight at }p\}$ and on $v$. Fix a linear form $\xi$ as in the proof of
Theorem~\ref{thm:polynomial}. For $K=K_p(v)$ define $\sigma_K$ to be the
sum of the rational generating functions of its translated vertex cones.

\begin{lemma}[Vertex-local expansion]\label{lem:local}
For $H>H_*(P,v)$,
\[
N_v(H)=\sum_{p}\ \sum_{k=0}^{3}\frac{H^k(\xi\cdot p)^k}{k!}\,
[\tau^{-k}]\,\sigma_{K_p(v)}(e^{\tau\xi}),
\]
the sum running over the vertices $p$ of $P$.
\end{lemma}

\begin{proof}
In the proof of Theorem~\ref{thm:polynomial}, every vertex of $Q_H$ is $w_I(H)=Hp_I-r_I$
with $p_I$ a vertex of $P$. Fix a vertex $p$. For $H>H_*$ a row not tight at $p$ has slack
with positive slope at every $w_I(H)$ with $p_I=p$. It is positive throughout
this interval by the determinant sign test. Thus the bases $I$ with $p_I=p$ that are feasible
for $Q_H$ are exactly the bases of rows of $R_p$ that are feasible for $K_p(v)$, the
corresponding vertices are $Hp+(\text{vertices of }K_p(v))$, and their tangent cones in
$Q_H$ and in $K_p(v)$ coincide, because both are cut out by the same tight rows.
The contribution is therefore $z^{Hp}\sigma_{K_p(v)}(z)$.
Grouping the vertex sum of the proof of
Theorem~\ref{thm:polynomial} by $p$ and taking the constant term at $\tau=0$ gives the formula.
\end{proof}

\begin{corollary}[Constant terms are combinatorial]\label{cor:constant}
Let $P,P'$ be lattice polytopes whose multisets of local systems $\{R_p\}$ coincide. Then
for every $v\in L$ the polynomials $p_v$ and $p'_v$ of Theorem~\ref{thm:polynomial} have the same
constant term, and their linear coefficients are
$\sum_p(\xi\cdot p)\,g_1(R_p,v)$ and $\sum_{p'}(\xi\cdot p')\,g_1(R_{p'},v)$ with
$g_1(R,v)=[\tau^{-1}]\sigma_{K(R,v)}(e^{\tau\xi})$, linear functions of the vertex positions.
In particular, for every shell $t$ the constant terms $\nu_t$ of $B_t$ agree, and the
remaining lower-order data are the $|T|+1$ linear functionals $c_1$ and $\mu_t$, $t\in T$.
\end{corollary}

\begin{proof}
The $k=0$ term of Lemma~\ref{lem:local} is $\sum_p[\tau^0]\sigma_{K_p(v)}$, a sum over the multiset
of local systems; the $k=1$ term is as displayed. $B_t=|V_t||X_H|-A_t$ is a sum of
$p_0$ and the $p_v$.
\end{proof}

\subsection{Simultaneous cuts for arbitrary families}\label{subsec:cuts}

We now allow any finite list of primitive normal orbits. The construction uses
two corners and three disjoint edges, independently of the size of the list.
The idea is to vary several cutting planes together in each local coordinate
system. This replaces a collection of separate scalar depth parameters at
different vertices by one vector of depths at each of two vertices.

\begin{lemma}[Orthant cuts]\label{lem:profiles}
Let $d=2$ or $3$, and let $n_j$ be a nonempty finite list of pairwise
nonproportional strictly positive integral vectors in dimension $d$. In the
nonnegative orthant retain the points satisfying $n_j\cdot x\ge k_j$ for
every $j$, and let $F(k)$ be the removed $d$-volume.
There is an open conical chamber of positive depths on which every new facet
is present, all vertex systems are fixed, and $F$ is a homogeneous polynomial
of degree $d$ over $\Q$ with positive definite Hessian. The $j$th component
of its gradient is the new facet measure divided by $\|n_j\|$.
\end{lemma}
\begin{proof}
Initially choose $k_j=(\prod_i n_{ji})^{1/d}$. At $x_i=k_j/(d n_{ji})$,
plane $j$ is tight and all other inequalities hold strictly by the
arithmetic--geometric mean inequality, with strictness from nonproportionality.
This persists under small perturbations by rescaling each witness. Avoid the
finitely many proper hyperplanes on which a basis changes feasibility or
gains a tight row. The remaining open chamber contains rational points.
Vertices are linear in the depths with rational coefficients. Decompose
the removed set into pyramids from the origin to the new facets and
triangulate each facet with fixed vertex indices. This gives the polynomial.
Moving just plane $j$ by $dk_j/\|n_j\|$ gives the asserted first variation.

Radial integration over the positive spherical orthant gives
\[
 F(k)=\frac1d\int_{S^{d-1}_+}
       \max_j\left(\frac{k_j}{n_j\cdot u}\right)^d\,d\sigma(u).
\]
Each integrand is convex in positive depths. In a nonzero direction $w$,
choose $j$ with $w_j\ne0$. There is a compact patch of positive measure
where $j$ wins strictly, by radial projection of an interior part of its
facet. On this patch the same index wins for $k\pm tw$ for small $t$.
The centered second difference divided by $t^2$ there has a uniformly
positive lower bound. Elsewhere it is nonnegative. Taking the limit
for the polynomial $F$ proves positive definiteness.
\end{proof}

\begin{lemma}[Lower coefficients of isolated cuts]\label{lem:isolated}
Fix a cubic lattice, a site count or a shell count, and a chamber
of Lemma~\ref{lem:profiles}. Cut an axis-parallel box at one corner
or along one entire edge in inward coordinates. Assume the cut
reaches no opposite transverse face and both boxes have lattice
vertices. The change in the linear coefficient is $L_C(k)$ for a
corner and $L_E(k)+b l$ for an edge of length $l$, with $k$ the
depth vector. The linear forms, scalar $b$ and change in the
constant coefficient depend only on the fixed data and cut type.
For cuts with disjoint closed removed regions these changes add.
\end{lemma}
\begin{proof}
Fix the site count or the ordered count on one shell. For a single
cut site subtract the polynomial of the uncut box from that of the
box cut only at this site. This difference is intrinsic. Translating
both boxes by a lattice vector translates their dilates by lattice
vectors, and a signed permutation simply permutes the displacements
in the shell. These operations preserve the counts at every dilation
and hence their eventual polynomials. Individual summands of the
vertex formula need not be invariant.

First apply Lemma~\ref{lem:local} in the original frame. Unchanged
vertices have identical contributions, and the changed vertex sets
are disjoint, so the total change is the sum of the isolated
differences. We may now compute each difference in its own standard
inward frame, with the old corner or one old edge endpoint at zero.
Choose one generic $\xi$ after this transport, avoiding the finitely
many ray hyperplanes for all these systems and displacements.

More explicitly, a frame change $x\mapsto U(x-x_0)$ sends
a dilated site $y$ to $U(y-Hx_0)$ and the second site $y+v$
to its translate by $Uv$. This is a bijection for $x_0\in L$
and $U$ a signed permutation. We compare whole isolated shell
sums before choosing the common form in these coordinates.
For each fixed tight-row system and displacement, the shifted
polyhedron in Lemma~\ref{lem:local} is now independent of depths
and lengths. Only finitely many such polyhedra occur even as the
parameters vary in the chamber. Thus the same $\xi$ works throughout
it, including at the two distinct types of edge endpoint.

For a fixed displacement $v$ (use $v=0$ for sites) the changes in
degrees one and zero are respectively
\[
 \sum_x \epsilon_x(\xi\cdot x)g_1(R_x,v),\qquad
 \sum_x \epsilon_x[\tau^0]\sigma_{K_x(v)}(e^{\tau\xi}),
\]
where $\epsilon_x$ is $+1$ for new vertices and $-1$ for removed
vertices. Within a chamber the systems $R_x$ are fixed. At a corner
each new vertex solves a fixed nonsingular system with right side
linear in the depth vector $k$. At an edge its transverse coordinates
have the same property and its axial coordinate is either zero or
the edge length $l$. The old endpoints obey the same description.
Thus after summation the changes in degree one have the forms
\[
 L_C(k),\qquad L_E(k)+b l
\]
for fixed linear forms and scalar $b$. Joint linearity excludes a
product of depth and length. In particular the coefficient of $l$
comes just from the far endpoint systems, including the subtracted
old endpoint. The constant changes use no vertex coordinates.
The auxiliary form drops out of both coefficients since the
isolated difference is determined by its values for large integer
dilations. Disjointness was used before transport, so no relation
between the forms in different original frames is needed.
\end{proof}

We now use the Hessian in two dimensions to adjust the areas of
edge cuts and in three dimensions to adjust those of corner cuts.
The changes in the axis faces and in the volume leave two scalar
equations for the box dimensions. The last step returns to
Lemma~\ref{lem:local} to check every term of lower degree.

\begin{theorem}[Simultaneous realization]\label{thm:allorder-all}
Let $L$ be SC, BCC or FCC and $J$ any finite collection of primitive cubic
families containing $100$. For each nonzero $c\in\Q^J$ there are two
lattice polytopes of equal volume, each having precisely the families in $J$,
with $W(P)-W(P')=\lambda c$ for some $\lambda>0$. Their site and shell
polynomials agree in their linear and constant coefficients for every
shell simultaneously.
\end{theorem}
\begin{proof}
Work first with rational polytopes. Write $\Delta$ for the first value
minus the second. Split the nonaxis representatives into a corner list $C$
with three positive entries and an edge list $E$ with two, omitting the
zero coordinate for the latter. Each nonaxis family contributes
exactly one decreasingly sorted positive representative in its
dimension. Primitivity makes distinct representatives
nonproportional. Apply Lemma~\ref{lem:profiles} to obtain a
cubic $V$ and a quadratic $G(k)=k^TRk/2$ respectively. Choose rational
chamber points $q,p$ for these lists. Omit all corresponding terms and
cuts for an empty list. We seek $\Delta W=s c$ for a small positive rational
$s$.

\paragraph{Corner contributions.}
By Lemma~\ref{lem:isolated}, two cuts with depths $q+r$ and
$q-r$ contribute $2L_C(q)$ to the linear term, independently
of $r$. Their combined area vector still depends quadratically
on $r$. Compare this pair with the depths $q\pm r'$ in the
second box. Polarization gives the difference of the area vectors
as $D^2V(r+r')(r-r')$. We can therefore prescribe the sum of
the perturbations first, then solve a linear system for their
difference. Take
\[
 r+r'=q/2,\qquad r-r'=2s(D^2V(q))^{-1}c_C .
\]
They stay in the chamber since at $s=0$ the two depths are $3q/4,5q/4$.
Since $D^2V$ is linear, the area difference is $s c_C$.
The paired volume difference is its scalar product with $q$,
namely $s q\cdot c_C$.
Indeed $V(q+r)+V(q-r)=2V(q)+r^TD^2V(q)r$, and the third derivative
is symmetric. These are differences of \emph{removed} volumes.

\paragraph{Edge contributions.}
In each box choose three disjoint edges, one in each direction,
leaving two opposite corners free (Figure~\ref{fig:cuts}).
For a box with sides $(a,b,h)$, the inward coordinates at these
five sites are as follows. The coordinate after the bar runs
along the edge.
\[
\begin{array}{ll}
 C_+:(a-x,b-y,z) & C_-:(x,y,h-z)\\
 E_1:(y,z\mid x) & E_2:(a-x,h-z\mid y)\\
 E_3:(x,b-y\mid z)
\end{array}
\]

\begin{figure}[htbp]
\centering
\includegraphics[width=.84\linewidth]{figures/balanced_cuts.png}
\caption{The sites of the balanced cuts. Each vertex belongs to
exactly one site. The right panel illustrates the layout on a
$10\times8\times7$ box. The two transverse coordinates sum to $1$
on each green face and the three inward coordinates to $2$ on
each orange face.
The proof varies the depths and allows several planes at each site.}
\label{fig:cuts}
\end{figure}

Write $\ell,\ell'$ for the two side vectors. We want to vary
the edge depths by opposite increments $\pm z_i u$ in the two
boxes. For the linear coefficients to cancel, it suffices that
the increments sum to zero and the boxes have equal side sums.
The quadratic part of the removed volume difference is
$\tfrac12u^TRu$ times $\sum_i(\ell_i-\ell'_i)z_i^2$.
Thus we seek
\[
 \sum_i z_i=0,\qquad
 (\ell-\ell')\cdot(1,1,1)=
 (\ell-\ell')\cdot(z_1^2,z_2^2,z_3^2)=0.
\]
Choose $z=(1,2,-3)$. The cross product of $(1,4,9)$ and
$(1,1,1)$ is $(-5,8,-3)$, so take $\ell-\ell'$ to be
$\delta$ times this vector. We leave three parameters free to
adjust the axis areas and volume, writing
\[
 \ell=(a,a+8\delta+U,a+5\delta+Y),\qquad
 \ell'=(a+5\delta,a+U,a+8\delta+Y).
\]
Put
\[
 \sigma=(\ell+\ell')\cdot z=-18\delta+4U-6Y,\qquad
 u=(s/\sigma)R^{-1}c_E .
\]
The choices below ensure $\sigma\ne0$.
On edge $i$ use the transverse depths $p+z_i u$ and $p-z_i u$
respectively, in frames related by signed permutations. The new family
weights from this edge are the length times the transverse gradient.
Hence their aggregate difference is $\sigma R u=s c_E$. Since $\sum_i z_i=0$,
the aggregate end-face losses $2\sum_i G(p\pm z_i u)$ are equal.
The removed volume difference is
\[
 \sum_i\bigl[\ell_iG(p+z_i u)-\ell'_iG(p-z_i u)\bigr]
 =\sigma p^TRu=s p\cdot c_E .
\]
The constant terms cancel by equal side sums and the quadratic terms by
$\sum_i(\ell_i-\ell'_i)z_i^2=\delta(-5+32-27)=0$.

\paragraph{Two box equations.}
By vector-area closure in each orthant the axis faces lose, apart from
the end losses already counted, $\sum_{j\ne100}\|n_j\|_1 W_j$ in total.
For the edge cuts this follows from the same identity in the transverse
plane multiplied by length. An uncut box contributes $2e_2$ to $W_{100}$
and $e_3$ to volume, where $e_i$ are elementary symmetric functions of
the side vector. We thus need
\[
 \Delta e_2=s A,\quad \Delta e_3=s B,\qquad
 A=\tfrac12\left(c_{100}+\sum_{j\ne100}\|n_j\|_1c_j\right),\quad
 B=q\cdot c_C+p\cdot c_E .
\]
Expansion gives $\Delta e_2=-8\delta U+3\delta Y$ and
$\Delta e_3=a\Delta e_2-5\delta U(8\delta+Y)$.
By negating $c$ and finally interchanging the pair we may arrange $A>0$
or $A=0,B\le0$.
\begin{itemize}
\item For $A>0$ take $\delta=1$, $U=3$, $Y=8+sA/3$ and
$a=(sB+15(8+Y))/(sA)$. As $s\downarrow0$, $a\to\infty$ and $\sigma\to-54$.
\item For $A=0,B<0$ take $U=3\delta$, $Y=8\delta$ and
$s=-240\delta^3/B$ with $\delta>0$ small. Then $\sigma=-54\delta$.
\item For $A=B=0$ take $\delta=1$, $U=Y=0$ and small $s>0$. Then $\sigma=-18$.
\end{itemize}
Choose the free parameters rational throughout. In the last two cases
take $a$ arbitrarily large. These choices satisfy
both equations and allow $s/|\sigma|$ arbitrarily small. Thus all depth
vectors stay in their respective chambers and are bounded. Each removed
region is within a bounded distance of its defining corner or edge, by
positivity of the transverse entries. The chosen sites are separated by
at least the shortest side, so for large sides there is no interference.
All axis faces retain interior points.

\paragraph{Lower coefficients.}
Clear denominators by a common dilation, including uncut box vertices and
vertices of each isolated cut, with an additional factor two for BCC and
FCC. This scales the weight difference by a positive square.
In particular the translations to the inward frames are now lattice
translations. Apply Lemma~\ref{lem:isolated} to the site count or to
any fixed shell. Each cut type occurs equally often in both boxes,
so its constant terms cancel.

Suppressing the common scale factor, the two corner depths sum to
$2q$ in either box, and the three transverse depths sum to $3p$
because $\sum_i z_i=0$. Hence the cut contribution in degree one is
$L_C(2q)+L_E(3p)+b\sum_i\ell_i$ in the first box and the same expression
with $\ell'$ in the second, omitting unused types. The side sums agree.
Finally, the uncut box has fixed vertex systems and vertices linear
in its sides. Its constant coefficient is fixed and its linear
coefficient is a symmetric linear form, hence a multiple of the
side sum. This proves both equalities. The geometry was independent
of the chosen shell, so the conclusion holds for every shell.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:span}]
The rows evaluate to the quadratic coefficients times $\covol(L)$ by
\eqref{eq:linear}. Polynomial interpolation in the uniform range recovers
them. Conversely, if $d$ is outside the span, the common kernel has a
rational vector $c$ with $d\cdot c\ne0$, since the rows are rational.
For the pair of Theorem~\ref{thm:allorder-all} the cubic terms agree by
equal volume, the quadratic terms by construction, and the other terms
by the theorem. Replace both polytopes by a common integer multiple
exceeding all their critical values for the finitely many displacements.
This restricts each count sequence to that arithmetic subsequence, giving
equality from the first dilation on while retaining a nonzero difference
of the observable.
\end{proof}

\begin{remark}[Finiteness of the measurement list]\label{rem:finiteT}
For an infinite list the balanced pair gives equality of the eventual
polynomials on every selected shell separately, but the thresholds need
not be uniformly bounded. The cube example gives an infinite agreement
set for a particular direction. It does not settle the general infinite
case, for instance $J=\{100,111,211\}$, $c=(-1,3,-2)$ and SC shells
$4^j$, $j\ge0$ with site counts.
\end{remark}

\paragraph{Two active planes at each corner.}
Here is an SC instance of the balancing argument in
Theorem~\ref{thm:allorder-all} for the direction in
Remark~\ref{rem:finiteT}. At the origin and the opposite corner
use inward coordinates and retain
\[
 x+y+z\ge B+C,\qquad 2x+y+z\ge 2B,\qquad 0<C<B.
\]
Use side lengths $(31,32,36)$ with $(B,C)=(6,5),(6,1)$ for $P$,
and $(30,34,35)$ with $(7,4),(5,2)$ for $P'$. In the depth coordinates $(B+C,2B)$
these are $q\pm(2,0)$ and $q\pm(2,2)$ with $q=(9,12)$.
This uses the paired-depth cancellation directly, without the
auxiliary choice $r+r'=q/2$ used to solve for general directions.
Lemma~\ref{lem:isolated} therefore gives identical lower coefficients
for every shell, since the box side sums also agree. The two planes meet at $x=B-C$, $y+z=2C$,
so both facets occur and the vertices are integral. The removed
volume and new weights at one corner are
\[
 V=\tfrac23(B^3+C^3),\qquad W_{111}=2C^2,\qquad W_{211}=B^2-C^2.
\]
Indeed the transverse triangle has leg
$\max(2B-2x,B+C-x,0)$. Integrate half its squared leg and
differentiate in the two depths $B+C,2B$. The boxes agree in
$e_1,e_2$ and differ by 12 in $e_3$, exactly the difference
of the removed volumes. Axis loss is $3W_{111}+4W_{211}$,
giving $\Delta W=4(-1,3,-2)$.

At dilation $H$ a slice at integer $x$ with positive leg $a$
removes $a(a+1)/2$ sites. Splitting at $H(B-C)$ gives per corner
\[
 \tfrac23(B^3+C^3)H^3+\tfrac12(3B^2+C^2)H^2+\tfrac16(5B-C)H .
\]
Thus the site counts agree for every $H$. Each axis line in the box
meets at most one cut, since each removed corner lies within $14H$
of its endpoint in every coordinate. Each line retains at least
$16H+1$ sites. At $t=4^j$ the only displacements are axial,
of length $d=2^j$. For $d\le16H+1$ each line loses $d$ pairs
per direction, giving the same deficit
$2d(e_2H^2+2e_1H+3)$ in both crystals.
Direct grid enumeration gives the following check, with common
entries for sites and $A_1$.
\[
\begin{array}{c|rrrrr}
H&|X_H|& A_1 & \Delta A_2 & A_{1024}(P)& A_{1024}(P')\\\hline
1 & 38570 & 224498 & 24 & 11930 & 14196\\
2 & 295457 & 1745864 & 96 & 912646 & 912646\\
3 & 982702 & 5836338 & 216 & 3980244 & 3980244\\
4 & 2312345 & 13768160 & 384 & 10484950 & 10484950\\
5 & 4496426 & 26813570 & 600 & 21699004 & 21699004\\
\end{array}
\]
Thus the first five shells in the progression agree for every
positive integer dilation. The next agrees for $H\ge2$ but fails
at $H=1$. This pair illustrates the obstruction to interchanging
the quantifiers in Remark~\ref{rem:finiteT}.

\paragraph{Three active edges.}
In the frames $E_1,E_2,E_3$ of Theorem~\ref{thm:allorder-all},
retain the points whose two inward coordinates sum to at least
$k_i$ on edge $i$. Use no corner cuts. Take
\[
\begin{array}{c|cc}
&\ell& k\\\hline
P & (20,28,24) & (6,7,2)\\
P' & (25,20,27) & (4,3,8)\\
\end{array}
\]
Thus $k_i=5\pm z_i$ for $z=(1,2,-3)$ and
$\ell-\ell'=(-5,8,-3)$. Both side sums are 72, both depth
sums are 15 and $\sum_i\ell_i z_i^2=\sum_i\ell'_i z_i^2=348$.
The cuts remove volume $\sum_i\ell_i k_i^2/2$ and give
$W_{110}=\sum_i\ell_i k_i$ and
$W_{100}=2e_2-2W_{110}-\sum_i k_i^2$.
Both remaining volumes are $12346$. In the order $(100,110)$
the weight difference is $\Delta W=(18,-12)$.

For a displacement $(r,s,w)$ in the local edge frame, the
number of ordered pairs lost to this cut for $t\le16$ and $H\ge1$ is
\[
 (\ell_i H+1-|w|)\frac{d(d+1)}2,\qquad
 d=k_i H-\frac{|r|+|s|-|r+s|}{2}.
\]
Indeed the smallest allowed transverse starting coordinates in
the box are $(-r)_+,(-s)_+$. A pair is lost if the original
starting sum is less than $k_iH+(-r-s)_+$. Subtract the two
minima to obtain the triangle of sums less than $d$.
The correction to $k_iH$ is at most two, so $d\ge0$.
The triangle fits since each side
exceeds every depth by more than four. Any two removed regions
are separated along a common transverse axis by at least $7H$,
so no pair is lost twice. Sum over the shell separately in each
frame. At $t=8$, two displacements have $d=k_iH-2$ and $w=0$.
The other ten have $d=k_iH$, two with $w=0$ and eight with
$|w|=2$. Thus the coefficient of $H$ in the change
(cut minus uncut) is $6k_i-2\ell_i$. The two terms in
Lemma~\ref{lem:isolated} are both present. They cancel between
boxes after summation. The formula is polynomial from $H=1$
on this range, so $\Delta |X_H|=3H^2$ and $\Delta A_t=c_t H^2$
there for every $H\ge1$.

\paragraph{Direct check of both pairs.}
For each pair put $c_t=(|V_t|g/2-M_t)\cdot\Delta W$ in its
own family order. Direct grid counts give $\Delta A_t=c_tH^2$
at $H=1,\ldots,5$ on every nonempty SC shell through 16.
The two rows give $c_t$ for the corner and edge pairs respectively.
\[
\begin{array}{c|rrrrrrrrrrrrrr}
t & 1 & 2 & 3 & 4 & 5 & 6 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 16\\\hline
\text{Corners} & 0 & 24 & 8 & 0 & 16 & 64 & 48 & 72 & 16 & 32 & 16 & 64 & 192 & 0\\
\text{Edges} & 24 & 36 & 0 & 30 & 96 & 24 & 36 & 36 & 120 & 48 & -24 & 96 & 48 & 42\\
\end{array}
\]

\subsection{Can all the distances determine the shape?}
Theorem~\ref{thm:angular} below shows that the full shell data
determine the family weights. To see which information about shape
is lost, split each shell into its $O_h$-orbits $O$ and record
$\sum_{u\in O}N_u(H)$ separately. Even this finer measurement can
miss the arrangement of facets.

\begin{theorem}[Shape ambiguity at every dilation]\label{thm:shape}
There are two noncongruent centrally symmetric polytopes $P,P'$
with vertices in $2\Z^3$, both with precisely the facet families
$100,110,111,321$ and with the same family weights. For each of
SC, BCC and FCC and every real $H>0$, the sets $HP\cap L$ and
$HP'\cap L$ have equal site counts and equal ordered pair counts
on every $O_h$-orbit of displacements. In particular all their
radial pair counts agree.
\end{theorem}

Mallows and Clark constructed two noncongruent convex dodecagons
with the same chord-length distribution \cite[Fig.~1]{mallowsClark1970}
and corrected their proof in \cite{mallowsClark1971}.
As Garc\'ia-Pelayo explains \cite[Fig.~1, Theorem~2.3 and Sec.~5]{garciaPelayo2016},
their caps can be placed on complementary sets of four sides of a
regular octagon. We use the same cyclic pattern for vertex cuts.
Group labels let us count lattice pairs separately on each
displacement orbit at every real scale.

\begin{proof}
Put $G=O_h$, $a=(3,2,1)$, $v=4a$ and $Q=\operatorname{conv}(Gv)$.
The vertices $gv$ have unique labels $g$ since the entries of $v$
are positive and distinct. The sums of the largest one, two and
three absolute coordinates are bounded by $12,20,24$, respectively.
These inequalities describe $Q$. By symmetry it suffices to
maximize a linear functional with decreasing nonnegative
coefficients. It is a nonnegative combination of
$x_1,x_1+x_2,x_1+x_2+x_3$, all maximized at $v$.
The three facet types have eight, four and six vertices, respectively,
by listing the maximizing signed permutations.

\paragraph{Cutting vertices.}
At label $g$ impose $(ga)\cdot x\le55$, one unit below the supporting
value $56$. At $v$ the three active old planes give primitive inward
edge directions $(-1,1,0),(0,-1,1),(0,0,-1)$, each pairing to
$-1$ with $a$. The three edges run for $4,4,8$ primitive steps.
Thus the closed cap is a tetrahedron with integral vertices
within distance $\sqrt2$ of $v$, and likewise at each label.
Distinct vertices are at least $4\sqrt2$ apart. The cuts are disjoint
and leave part of every old edge. Write $Q_D$ for the result of
cutting a set $D$ of labels. Use $2Q_D$ for all three lattices
so every vertex is in $2\mathbb Z^3$.

\paragraph{Choosing the cuts.}
Let $r$ be a counterclockwise quarter turn in the first two coordinates, $s$ the
reflection changing the second sign, and $c=-I$. Take
\[
 K=\langle r,s\rangle\times\{1,c\},\qquad
 A=\{1,r,s,r^2s\}\{1,c\},\qquad B=K\setminus A.
\]
Both sets have half the size of $K$ and are stable under $c$,
so $P=2Q_A$ and $P'=2Q_B$ are centrally symmetric.
Starting at $sv$, the upper layer in Figure~\ref{fig:complement}
has counterclockwise labels $s,1,rs,r,r^2s,r^2,r^3s,r^3$.
Thus $A$ occupies positions $\{1,2,4,5\}$ and $B$ occupies
$\{3,6,7,8\}$, as in the octagon.
In each case the old facets persist and the new triangles have
normals in family $321$. Each cut removes the same total area
from each old family and adds the same triangle area. Hence
$W(P)=W(P')$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{figures/complementary_cuts.png}
\caption{Complementary cuts in Theorem~\ref{thm:shape}.
The two solids use the same projection. The insets plot the
first two coordinates of $gv/4$ for $g\in K$ with $(gv)_3>0$.
Filled dots mark the cut vertices, open dots the retained ones.
Central reflection supplies the lower layer. The arrangements
differ even though all cubic orbit counts agree.}
\label{fig:complement}
\end{figure}

\paragraph{Counting pairs.}
Figure~\ref{fig:complement} suggests counting how often two
cuts occur in a given relative position. Fix $k\in K$ and draw
an arrow from each $g$ to $gk$. There is one incoming and one
outgoing arrow at every label. Thus as many arrows leave $A$
as enter it. Since $A$ and $B$ have the same size, they also
have the same number of internal arrows. Equivalently,
\[
 \#\{g\in B:gk\in B\}=|K|-2|A|+\#\{g\in A:gk\in A\}
                     =\#\{g\in A:gk\in A\}.
\]
For a fixed real $H>0$ the lattice indicator of $2HQ_D$ is the parent
indicator minus the sum of the indicators of its removed caps,
using strict inequality on the removed side. The cap at $g$ is
the image under $g$ of the cap at the identity, since $G$ preserves
the lattice. Site counts thus agree. Expand the pair count bilinearly
with kernel $\mathbf1_{\{y-x\in O\}}$ for any $G$-orbit $O$.
The parent with one cap gives a term independent of its label.
For two caps at $g,h$ the term depends only on $g^{-1}h$ by applying
$g^{-1}$ to both arguments. The identity above gives equality of
the sums, including the diagonal. We match multiplicities of relative
positions directly, without requiring the correspondences between
pairs to induce a single matching of caps.

\paragraph{Excluding congruences.}
The new facets are precisely the triangles. Every old
facet retains at least four sides. Deleting the triangle inequalities
recovers the common parent, so any congruence preserves its center
and permutes its octagonal faces. Their normals are the six
signed coordinate vectors. Thus the congruence belongs to $G$ and acts on
the labels by left multiplication. A multiplier carrying $A$ to
$B$ lies in $K$ since $1\in A$. Modulo $\{1,c\}$ a rotation $r^i$
must take the rotation exponents $\{0,1\}$ to $\{2,3\}$, forcing
$i=2$, and the reflection exponents $\{0,2\}$ to $\{1,3\}$,
forcing $i$ odd. A reflection would have to take adjacent rotation
exponents to opposite reflection exponents, which is impossible.
\end{proof}

One directed displacement separates this pair. The vertices
$\pm2v$, where $v=4(3,2,1)$, remain in $P'$ and are cut off in $P$.
They are the unique extrema of $a\cdot x$ on $2Q$, so at $H=1$
the count at $4v$ is one for $P'$ and zero for $P$. More generally,
for a centrally symmetric lattice polytope with center $z$,
the convex hull of all its site differences is $P-P=2(P-z)$
because the sites include the vertices. Thus retaining each
displacement separately recovers the centered polytope.

\section{Separation of arbitrary finite family lists}\label{sec:recovery}

Suppose a linear combination vanishes on \emph{every}
shell. We will recover finer information from the resulting
Gaussian identity and use it to identify one family in the
support. Two issues arise. The transform must distinguish axial
distances at a common transverse distance, and a pair of distances
must in turn distinguish a family up to cubic symmetry.

\begin{theorem}[Finite shell separation]\label{thm:angular}
For SC, BCC and FCC, the columns $(M_t(n))_{t\ge1}$ indexed by distinct
signed-permutation orbits of primitive integral normals are linearly independent
over $\R$ on every finite list. Thus any prescribed finite family set admits a
finite sufficient shell set, without the site row.
\end{theorem}

We first recover more information from a relation among radial sums. Throughout
this argument $n$ runs over a finite list of orbit representatives in SC. For
$k\in\Z^3$ put
\[
 m_n=\|n\|^2,\qquad d_n(k)=|n\cdot k|/\sqrt{m_n},\qquad
 q_n(k)=\|k\|^2-d_n(k)^2 .
\]
These are the squared normal length, absolute axial coordinate and squared
transverse distance, respectively.

\begin{lemma}[Angular multiplicities]\label{lem:angular}
If $\sum_n c_n M_t(n)=0$ for every $t\ge1$, then for each $q,d\ge0$
\[
 b(q,d):=\sum_n c_n\|n\|\,\#\{k\in\Z^3:q_n(k)=q,\ d_n(k)=d\}=0 .
\]
\end{lemma}
\begin{proof}
Multiply the relations by $e^{-st}$ and sum for $s>0$. By central symmetry
the summands on $\Z^3$ are $f_n(x)=|n\cdot x|e^{-s\|x\|^2}/2$. With Fourier
kernel $e^{-2\pi i k\cdot x}$, integration in the transverse plane gives
\[
 \widehat f_n(k)=\frac{\pi}{s}\|n\|e^{-\pi^2 q_n(k)/s} I_s(d_n(k)),\qquad
 I_s(d)=\int_0^\infty x e^{-sx^2}\cos(2\pi dx)\,dx .
\]
Here $I_s(0)=1/(2s)$. For $d>0$ and each integer $N\ge0$,
\[
 I_s(d)=-\sum_{j=0}^{N-1}\frac{(2j+1)!\,s^j}{j!(2\pi d)^{2j+2}}
          +O_N(s^N d^{-2N-2}).
\]
Indeed, scale $x=y/\sqrt s$ and integrate by parts $2N+2$ times. The odd
derivatives of $y e^{-y^2}$ at zero give the displayed terms, with the last
boundary term absorbed in the error along with the integral of the last
derivative, which is absolutely integrable.

The projections of $\Z^3$ lie in $m_n^{-1}\Z^3$ and form a planar lattice.
On each fiber the signed axial coordinates are spaced by $\sqrt{m_n}$ and
belong to $m_n^{-1/2}\Z$. Thus the $N=0$ estimate gives absolute summability
of the Fourier coefficients for fixed $s$, by summing first over each fiber
and then against the transverse Gaussian. The continuous periodization of
$f_n$ therefore equals its absolutely convergent Fourier series. Evaluation
at zero gives
\[
 0=\sum_q e^{-\pi^2 q/s}\sum_d b(q,d)I_s(d).
\]
The possible $q$ lie on a common rational grid. If any multiplicity is
nonzero, take the least such $q$ and divide by its exponential. All larger
levels together are $O(e^{-\eta/s})$ as $s\downarrow0$ for some $\eta>0$,
by the grid gap and the same summability bound with half the exponential
retained, absorbing the factor $1/s$. Hence $b(q,0)=0$ by the pole at zero.
Termwise expansion to arbitrary order, justified by the uniform remainder
and the positive lower bound on nonzero $d$, gives
$\sum_{d>0}b(q,d)d^{-2j-2}=0$ for all $j\ge0$.
Take the smallest $d_0>0$ with nonzero weight, multiply by $d_0^{2j+2}$
and let $j\to\infty$. Absolute summability with weight $d^{-2}$ permits
dominated convergence and gives $b(q,d_0)=0$, a contradiction.
\end{proof}

\begin{lemma}[Extension of a marked plane isometry]\label{lem:extension}
Let $(n,k)$ and $(n',k')$ be ordered pairs in $\Z^3$ with the
same Gram matrix of determinant $D=p$ or $2p$ for an odd prime $p$.
A signed permutation takes the first pair to the second.
\end{lemma}
\begin{proof}
Write $z=n\times k$ and $z'=n'\times k'$.
Both cross products are primitive since their squared lengths are
squarefree. Thus $n,k$ form a basis of $B=z^\perp\cap\Z^3$ by comparison
of covolumes, and similarly for $B'$. Let $T:B\to B'$ be the isometry
matching these bases. To extend it, choose integral $v$ with $z\cdot v=1$
and write $v=b+z/D$. Then $b\in B^*$ and its class has exact order $D$
by primitivity of $z$, so it generates $B^*/B$ since the Gram determinant
is $D$. Define $v',b'$ similarly. Write $Tb\equiv r b'\pmod{B'}$.
Squared norm modulo one is constant on a dual class, and both $b,b'$
have squared norm $-1/D$ modulo one. Hence $r^2\equiv1\pmod D$.
As $D=p$ or $2p$, this forces $r\equiv\sigma\pmod D$ with $\sigma=\pm1$.
Extend $T$ orthogonally by $Tz=\sigma z'$. Then $Tv-\sigma v'\in B'$.
Since $B+\Z v=\Z^3$, this is an integral orthogonal map, hence a signed
permutation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:angular}]
Suppose a nontrivial relation exists in SC and choose $n$ of maximal
$m=\|n\|^2$ in its nonzero support. We will find $k$ for which the marked
pair $(q_n(k),d_n(k))$ isolates this orbit, even among normals of equal length.

Choose $u\in\Z^3$ with $n\cdot u=1$. The lattice $K=n^\perp\cap\Z^3$ has
Gram determinant $m$ by Lemma~\ref{lem:plane}. Let $g$ be the content
of its binary norm form, the gcd of its three integral coefficients.
Then $g\mid\|n\times u\|^2=m\|u\|^2-1$, so $(g,m)=1$. Also $g$ divides
both diagonal entries and twice the off-diagonal entry of the Gram matrix,
whence $g^2\mid4m$ and $g\in\{1,2\}$.
The primitive positive definite integral binary form $\|z\|^2/g$ on $K$
represents infinitely many primes by the classical prime representation
theorem \cite[Sec.~1.1]{zaman2017}. Choose one such $z$
giving an odd prime $p\nmid m$. Put $k=z\times u$, so $n\times k=z$,
and write $D=gp$. Then
\[
 q_n(k)=D/m,\qquad \gcd(D,m)=1.
\]
If another $n',k'$ in the support has the same $q,d$, then $m$ divides
$\|n'\|^2$ by the reduced denominator, hence $\|n'\|^2=m$ by maximality.
Changing signs of $k,k'$ as needed, the pairs now have identical Gram
matrices of determinant $D$. By Lemma~\ref{lem:extension} the normals
belong to the same orbit. Only the chosen orbit can contribute to this
multiplicity, contradicting Lemma~\ref{lem:angular}.

For all three lattices $V_{4t}=2V_t^{\rm SC}$. The SC conclusion thus
suffices. The rows span the finite-dimensional family space by triviality
of their common kernel, and a basis is finite.
\end{proof}

\subsection{Why the number of families alone does not bound the radius}
The preceding proof allows the shell set to depend on the
normals. This dependence is necessary even when there are just
three families. In the example below the first useful displacement
is the shortest one that gives two linear forms opposite signs.

\begin{proposition}[Unbounded shell requirements with three families]\label{prop:large}
For every integer $K\ge2$ take representatives
$(1,0,0),(K+1,1,0),(2K+1,2,0)$. Put $a=K+1$ and $\epsilon=K\bmod 2$.
The least largest squared radius for full rank is
\[
\begin{array}{c|ccc}
 &\mathrm{SC}&\mathrm{FCC}&\mathrm{BCC}\\ \hline
\text{deficits alone}&a^2+1&a^2+1+\epsilon&(a+\epsilon)^2+2\\
\text{with sites}&a^2+1&a^2+1+\epsilon&
\begin{cases}4&K\text{ even},\\(a+1)^2+2&K\text{ odd}.\end{cases}
\end{array}
\]
\end{proposition}
\begin{proof}
The row dotted with $(1,-2,1)$ is a sum of
$x_++y_+-(x+y)_+$ with $x=v_1$, $y=(2K+1)v_1+2v_2$.
Each summand is nonnegative, strictly positive exactly for opposite
strict signs. Up to overall sign this requires $v_1\ge1$ and
$-v_2>(K+1/2)v_1$. For $v_1=1$ the shortest witnesses in SC, FCC
and BCC are respectively $(1,-a,0)$, $(1,-a,\epsilon)$ and
$(1,-a-\epsilon,1)$ by parity. Taking $v_1\ge2$ forces
$-v_2\ge2K+2$, already too large.
The earlier rows at $4,8$ are twice $(1,K+2,2K+3)$ and
$(4,4K+6,8K+8)$ respectively by direct summation. They are independent,
so the first strict defect completes the rank. The site indices are
$(1,1,1)$ except in BCC with even $K$, where they are $(1,2,1)$.
Only the latter row has nonzero defect. In this case the independent
BCC rows at $3,4$ are $4(1,K+1,2K+1)$ and $2(1,K+2,2K+3)$.
Only shell $3$ is nonempty below $4$, proving minimality.
\end{proof}

We next bound the required squared radius in terms of the
longest normal.

\section{A polynomial cutoff for radial recovery}\label{sec:cutoff}

Theorem~\ref{thm:angular} gives a finite set of shells for each
finite list. How large must the last squared distance be?
Counting the available rows gives a cubic lower bound. To prove
an upper bound we argue by contradiction. Suppose a nonzero
combination of columns vanishes on all shells through $T$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/shell_separation.png}
\caption{Proof dependencies for the deficit rows $M_t$.
Above, the marked pair in Theorem~\ref{thm:angular} and
Lemma~\ref{lem:angular} rule out a relation on all shells.
Below, Lemmas~\ref{lem:firstq} and~\ref{lem:localmoment} supply
a detectable contribution to the Gaussian transform. Comparing it
with the decay forced by vanishing through squared distance $T$
bounds $T$ in Theorem~\ref{thm:cutoff}. The argument gives no
conditioning estimate.}
\label{fig:separation}
\end{figure}

\paragraph{Strategy for the upper bound.}
Recall the axial distance $d$ and squared transverse distance $q$
from Lemma~\ref{lem:angular}. The Gaussian transform of the
combination has two expansions. In the shell expansion the first
possible term lies beyond $T$. In the dual expansion the first
nonzero transverse level lies at some $q_0<1$. The maximum
modulus principle lets us combine the resulting decay estimates.

We need a contribution large enough to contradict this decay.
Section~\ref{subsec:first-level} locates a nonzero level using
theta series. Section~\ref{subsec:moments} shows how to detect a
level from finitely many moments of its axial distances. Finally,
Section~\ref{subsec:gaussian-rank} separates that contribution
from its neighbours by oscillation. The key trade-off is that
levels requiring more moments are farther from the other levels.

\paragraph{Where the exponent seven enters.}
For a list of $p$ families, a kernel of dimension $r>0$ contains
a nonzero integer vector whose logarithmic height costs at most
a constant times $(p/r)\log R$ in the range needed below. Up to
logarithms and arbitrarily small powers of $R$, the estimate in
Theorem~\ref{thm:cutoff} has the form
\[
 T\ \lesssim\
 \underbrace{R^4}_{\text{level separation}}
 \left(\underbrace{R^2}_{\text{moments}}+
       \underbrace{p/r}_{\text{height}}\right).
\]
On the full list $p$ has order $R^3$. The seventh power comes
from allowing the last remaining relation to have $r=1$.
This explains the upper bound and leaves its sharpness open.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning in the cutoff proof\\\midrule
$T,p,r$ & Last squared radius, number of families, nullity\\
$c,\mathcal H$ & Integral relation and its height $\|c\|_\infty$\\
$\mathcal M,m_{\max}$ & Squared normal lengths and their maximum\\
$D,\kappa_D,\Lambda$ & Reduced denominator, period cost, separation cost\\
$b_\infty(q),M_j(q)$ & Maximum absolute weight at level $q$, axial moment\\
$Y,\nu$ & Real part of the transform parameter, truncation order\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The cutoff, the nullity and the height of a relation}
Recall that $J(R)$ contains every primitive family with a
representative of length at most $R$. Write $T_L(R)$ for
the least integer $T$ for which the
deficit rows through $T$ have full column rank on $J(R)$, and
$T_L^+(R)$ for the corresponding threshold with the site row added.
By restriction of columns these are also worst-case thresholds over
all lists with this length bound.

Three parameters enter the upper bound. The first is the
number $p$ of columns. The other two measure the arithmetic
cost of separating the transverse levels in Lemma~\ref{lem:angular}.
We distinguish a large space of relations, of dimension $r$,
from a single integer relation whose largest entry in modulus
is $\mathcal H$. This height is independent of the dilation used to obtain the rows.

For a nonempty list let $\mathcal M$ be its set of distinct squared
normal lengths. Define
\[
 v(j)=\max\{r\in\Z_{>0}:r^2\mid j\},\qquad
 \kappa_D=\sum_{\substack{m\in\mathcal M\\ D\mid m}}v(m/D),\qquad
 \Lambda=\max_{\substack{D:\,\kappa_D>0\\ m'\in\mathcal M}}
       \kappa_D\,\operatorname{lcm}(D,m').
\]
Here $\kappa_D$ counts the periods needed at denominator $D$, with
each period weighted by its length. The least common multiple measures
how close a level from another normal can come.

\begin{theorem}[Polynomial shell cutoff]\label{thm:cutoff}
For $R\ge2$ and $L=\mathrm{SC},\mathrm{BCC},\mathrm{FCC}$ respectively,
put $\delta_L=5/8,1/4,11/32$. For every $\varepsilon>0$,
\[
 \frac{\pi R^3}{36\zeta(3)\delta_L}-O(R^2)
 \ \le\ T_L^+(R)\ \le\ T_L(R)\ \ll_\varepsilon\ R^{7+\varepsilon} .
\]
More precisely, suppose the deficit rows through $T$ on a subset of
$p$ families in $J(R)$ have nullity $r>0$. Then
\begin{equation}\label{eq:nullity}
 T\ll_\varepsilon R^\varepsilon\Lambda(\kappa_1+p/r)
 \ll_\varepsilon R^{4+2\varepsilon}(R^2+p/r).
\end{equation}
If a nonzero integer vector $c$ of height $\mathcal H=\|c\|_\infty$ lies in
their kernel, then
\begin{equation}\label{eq:heightcut}
 T\ll_\varepsilon R^\varepsilon\Lambda(\kappa_1+\log \mathcal H)
 \ll_\varepsilon R^{4+2\varepsilon}(R^2+\log \mathcal H).
\end{equation}
\end{theorem}

The lower bound has a geometric consequence. By Theorem~\ref{thm:span},
below $T_L^+(R)$ there are two lattice polytopes with different family
weights, equal site counts and equal pair counts on the measured shells
at \emph{every} dilation. The upper bound concerns exact rank. It gives
no guarantee on conditioning.

\begin{proof}[Proof of the lower bound]
Unit cubes give $4\pi r^3/3+O(r^2)$ nonzero integer points in a ball of
radius $r\ge1$. M\"obius inversion over common divisors $a\le R$ replaces
the volume term by $4\pi R^3/(3\zeta(3))$ up to $O(R^2)$, since
$\sum a^{-2}<\infty$ and $\sum_{a>R}a^{-3}=O(R^{-2})$.
Only $O(R^2)$ points have a zero component or two equal absolute
components. Dividing by $48$ thus gives
$|J(R)|=\pi R^3/(36\zeta(3))+O(R^2)$.

Write $t=4^a u$ with $4\nmid u$. Lemma~\ref{lem:reduction} allows at
most one independent row per $u$, and squares modulo eight require
$u\bmod8\in\{1,2,3,5,6\}$. In SC the first possible index is $u$.
In BCC it is $u$ for residue $3$ and $4u$ otherwise. In FCC it is
$u$ for residues $2,6$ and $4u$ otherwise. Thus the respective numbers
of possible rows through $T$ are bounded by $\delta_L T+O(1)$, with
densities $5/8$, $1/8+4/32$ and $2/8+3/32$. Sites add at most one.
\end{proof}

\subsection{When the counting bound is attained}\label{subsec:small}
Call the first possible indices for the distinct $u$ in the preceding
proof \emph{eligible}. Let $B_L(p)$ be the $p$th such index in increasing
order. Then $T_L(R)\ge B_L(p)$ for $p=|J(R)|$. We first explain
why this inequality can be strict without using any modular ranks.

\begin{proposition}[A delayed simple-cubic cutoff]\label{prop:sc-cutoffs}
For $22\le R^2<25$ one has $T_{\rm SC}(R)\ge26$ although
$B_{\rm SC}(|J(R)|)=25$.
\end{proposition}
\begin{proof}
On $J(\sqrt{22})$ there is an exact row identity
\[
 M_{25}=5M_1+2M_2+M_{13}.
\]
Indeed shell 25 consists of the axis orbit of $(5,0,0)$ and
the orbit of $(4,3,0)$, while shell 13 is the orbit of $(3,2,0)$.
For each unordered pair of coordinate positions of a normal, write
$a\ge b$ for their absolute entries. Summing positive parts over
the four signs gives twice the larger product. Thus the contribution
of this pair to the difference of the two nonaxis orbits is
\[
 2\big(4a+\max(3a,4b)-3a-\max(2a,3b)\big).
\]
Either $a=b$ or $a\ge3b/2$, since the smallest unequal pair
with smaller ratio is $(4,3)$, of squared length 25. In both
cases the display equals $4a$, twice the contribution to $M_2$.
The axis orbit supplies $5M_1$. To count the columns, group the
sorted primitive triples by largest coordinate $1,2,3,4$. There
are respectively $3,3,7,3$ possibilities through squared length 22
and none new at 23 or 24. With 16 columns and only 15 eligible rows
before the dependent row at 25, full rank requires at least shell 26.
\end{proof}

\begin{proposition}[A delayed body-centred cutoff]\label{prop:bcc-delay}
In BCC the deficit rows on any list containing $110,320,430$
cannot have full column rank below squared radius 75. More precisely,
writing $M_t(abc)$ for the response at $(a,b,c)$, we have
\[
 M_t(430)=M_t(320)+M_t(110)\qquad(t<75).
\]
The equality fails at $t=75$.
\end{proposition}
\begin{proof}
The representative $(4,3,0)$ is the sum of the other two.
Positive parts add unless $3x+2y$ and $x+y$ have opposite strict
signs for a displacement $(x,y,z)$. Up to simultaneous negation
this requires $x>0$ and $x<-y<3x/2$. For even coordinates the
smallest possible pair $(x,-y)$ is $(6,8)$, already too long.
For odd coordinates it is $(5,7)$ and $|z|\ge1$. At shell 75
the vector $(5,-7,1)$ gives strict subadditivity, which cannot
cancel since every summand is subadditive.
\end{proof}

\begin{lemma}[Sums of two normals]\label{lem:normal-sum}
Let $n_1,n_2$ be nonparallel integral normals and suppose that
$n_3=n_1+n_2$ has length at most $R$. In each of SC, BCC and FCC
there is a shell $t\le4R^2$ with
$M_t(n_3)<M_t(n_1)+M_t(n_2)$.
\end{lemma}
\begin{proof}
Choose a coordinate vector $e_i$ with
$e_i\cdot(n_1\times n_2)\ne0$. Then $v=2e_i\times n_3$ belongs
to $2\Z^3\subseteq L$, has length at most $2R$, and gives opposite
nonzero dot products with $n_1,n_2$. Strict subadditivity at $v$
survives summation over the shell $t=\|v\|^2$ because the positive
part is subadditive at every displacement.
\end{proof}

\paragraph{The two face-centred delays.}
The six-family obstruction in Theorem~\ref{thm:recovery} recurs
at a larger scale.
\begin{proposition}[Face-centred dependencies]\label{prop:fcc-delay}
Put $\mathbf e=(1,1,1)$ and let $e_i$ be the
coordinate vectors. For any integer $k\ge1$ set
$\mathbf r_k=k\mathbf e+e_1$, $\mathbf s_k=(k+1)\mathbf e-e_1$ and
$d_k=(2k+1)^2+(k+1)^2+(k+2)^2$. In FCC,
\[
 3M_t(\mathbf s_k)-3M_t(\mathbf r_k)=M_t(\mathbf e)\qquad(t<d_k).
\]
The equality fails at $t=d_k$.
\end{proposition}
\begin{proof}
Sum over the three choices of $e_i$ using permutation
symmetry. By antipodal symmetry we may use half the absolute
value in place of each positive part. For $v=(x_1,x_2,x_3)$ take
$S=\sum_i x_i\ge0$ by negation. If $S=0$ the two absolute values
coincide for each $i$. Otherwise $S\ge2$ by parity. If
$kS+x_i<0$, then $|x_i|\ge2k+1$ and the other two coordinates
sum to at least $2k+3$. Balancing them gives $\|v\|^2\ge d_k$.
If $(k+1)S-x_i<0$, then $x_i\ge2k+3$ and the other two sum to
at most $-2k-1$, giving squared length at least
$(2k+3)^2+k^2+(k+1)^2>d_k$. Below $d_k$ both forms are therefore
nonnegative, and summing their differences gives $3S-2S=S$.
At $d_k$ the first form can be negative, as witnessed by
$(-(2k+1),k+1,k+2)$, while the second still cannot. Taking absolute
values therefore makes the left side strictly smaller at this shell.
\end{proof}

For $k=1$ the first failure is at 22 for $211,221$, and for $k=2$
it is at 50 for $322,332$. The same lower bounds hold on any list
containing the three columns of the respective relation.

On the full list the transition occurs at $k=3$. The smallest full list
containing $\mathbf s_3$ (family $443$) is $J(\sqrt{41})$. Grouping by
largest coordinate $1,\ldots,6$ gives $3+3+7+9+9+3=34$ families.
There are eleven eligible FCC indices per block of 32, starting
with 2, so $d_3=90<98=B_{\rm FCC}(34)$.

In fact $d_k<B_{\rm FCC}(|J(\|\mathbf s_k\|)|)$ for every $k\ge3$.
For $4\le k\le15$ we check this by exact enumeration in the
computation below, comparing the number of primitive triples through
squared length $3k^2+4k+2$ with the number of eligible indices
through $d_k$. For $k\ge16$ put $h=k+1$. Every primitive triple
in $\{1,\ldots,h\}^3$ fits, since only $(h,h,h)$ is too long.
At most $h^3\sum_{j\ge2}j^{-3}<h^3/4$ triples have a common
divisor greater than one, by bounding the tail after 2 by an integral.
Dividing by at most six permutations gives more than $h^3/8$
families. The eligible indices are $2\bmod4$ and $4,12,20\bmod32$,
giving eleven per block of 32. Counting the last partial block as a
whole block bounds their number through $d_k$ by
\[
 11\lceil d_k/32\rceil\le 11d_k/32+11
 \le 33h^2/16<h^3/8,
\]
since $d_k=6h^2-2h+2\le6h^2-32$ for $h\ge17$.

\paragraph{Exact computation (computer-assisted).}
Each lattice has 810 distinct nonempty lists through $R=36$, ending with 3762 families. Of the 2430 cases, 48 exceed the counting bound (37 SC, 6 BCC and 5 FCC).
Table~\ref{tab:cutoff} groups consecutive delayed lists with the
same cutoff. The ranges refer to actual changes of list, so a
missing squared length does not count as another case.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrrr}
\toprule
Lattice & $R^2$ & Lists & $p$ & $B_L(p)$ & $T_L$\\
\midrule
SC & 22 & 1 & 16 & 25 & 26\\
SC & 106--110 & 4 & 112--119 & 178--189 & 193\\
SC & 130 & 1 & 148 & 235 & 241\\
SC & 181--229 & 31 & 231--321 & 369--513 & 514\\
SC & 1294 & 1 & 3762 & 6018 & 6018\\
\midrule
BCC & 25--26 & 2 & 17--19 & 67--72 & 75\\
BCC & 106--110 & 4 & 112--119 & 443--472 & 483\\
BCC & 1294 & 1 & 3762 & 15044 & 15044\\
\midrule
FCC & 9--11 & 3 & 6--8 & 14--20 & 22\\
FCC & 22--25 & 2 & 16--17 & 44--46 & 50\\
FCC & 1294 & 1 & 3762 & 10942 & 10942\\
\bottomrule
\end{tabular}
\caption{All delays without sites and the last list in each lattice.
Each row gives the first and last breakpoints in its group.
Nonzero modular minors certify the upper bounds. The row count gives
the lower bound $B_L(p)$, strengthened at exceptions by exact integer
kernel vectors. Propositions~\ref{prop:sc-cutoffs}, \ref{prop:bcc-delay} and
\ref{prop:fcc-delay} explain the delays through $R^2=101$.}
\label{tab:cutoff}
\end{table}

\paragraph{The SC delays at 193 and 514.}
Append a zero coordinate to planar normals and put
$\Delta_u^2 M(n)=M(n-u)+M(n+u)-2M(n)$.
In each row consider $\Delta_u^2 M(n)-\Delta_{u'}^2 M(n')$.
\[
\begin{array}{c|cc|cc}
m=\|n\|^2 & (n,u) & (n',u') & \|2n-u\|^2 & \|2n'-u'\|^2\\\hline
65 & ((7,4),(2,1)) & ((8,1),(1,0)) & 193 & 229\\
145 & ((9,8),(1,1)) & ((12,1),(1,0)) & 514 & 533\\
\end{array}
\]
All four bases are unimodular. As in Theorem~\ref{thm:six-delays},
orient a rotated projection $an+bu$ so $a\ge0$. Its opposite pair
contributes $2(a-|b|)_+$. The terms with $b=0$ cancel at equal
$m$, including every vertical lift. For $0<|b|<a$ the minimum
occurs at $(2,-1)$ since $m>2n\cdot u$ and $n\cdot u>\|u\|^2$.
Thus each difference first takes value 2 at the smaller cost.
The longest normals have squared lengths 106 and 181 respectively.
The upper certificates give equality through the last lists in
the corresponding rows of Table~\ref{tab:cutoff}.

\paragraph{The SC delay at 241.}
Use instead the difference of the two defects
$M(u)+M(v)-M(u+v)$ with
\[
 (u,v)=((4,1),(7,2))\quad\text{and}\quad ((4,3),(5,4)).
\]
Both determinants are one. In the cone coordinates of
Theorem~\ref{thm:cone-coordinates} a contributing projected
pair has cost $\|ju+iv\|^2$ and weight $2\min(i,j)$ for
positive integers $i,j$. The terms $i=j=1$ cancel with all
their lifts since $(11,3)$ and $(9,7)$ have squared length 130.
By positivity the next cost is the lesser of $\|2u+v\|^2$
and $\|u+2v\|^2$. These minima are 241 and 269, each attained
only at $2u+v$. The difference therefore vanishes through 240
and equals 2 at 241.

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{figures/cutoff_census.png}
\caption{Ratio $T_L(R)/B_L(|J(R)|)$ at each change of list in the
exact census, without sites. Green marks show delays. Dashed lines
compare the two leading terms below. They do not predict the last delay.}
\label{fig:census}
\end{figure}

\paragraph{Comparing scales.}
Theorem~\ref{thm:six-delays} gives a lower bound
$(c_L-\epsilon)R^2$ for all sufficiently large $R$, with
$c_L=4,9,4$ in SC, BCC and FCC. Equating $c_L R^2$ with the
leading counting term $\pi R^3/(36\zeta(3)\delta_L)$ gives
$R=36\zeta(3)\delta_L c_L/\pi$, about $34.4,31.0,18.9$
respectively. These reference lengths in Figure~\ref{fig:census}
ignore the error terms and the dependence on $\epsilon$.
The census crosses all three but extends only slightly beyond
the largest. It cannot establish an asymptotic law.

\paragraph{Certificate and replay.}
Sort primitive triples $a\ge b\ge c\ge0$ through length 36 by
$(a^2+b^2+c^2,a,b,c)$. Each block of equal length ends one prefix.
For each lattice use as many eligible shells as there are columns.
Enumerate nonnegative ordered triples of squared length $t$ and
sum signs as in Lemma~\ref{lem:orbit}, dividing by two for each
zero coordinate to remove repeated signs.
Eliminate columns in order modulo the prime $1000003$, choosing
the first unused row with nonzero reduced entry. After $p$ columns
the product of pivots, corrected for row order, is the determinant
of the minor on those $p$ rows. Its largest index gives an upper
bound. If this exceeds $B_L(p)$, the archive lists the rows and
an integer vector checked against every earlier eligible shell
and nonzero on the last. Repeated shells follow by scaling.
This proves minimality over $\Q$ independently of any modular
rank deficiency. For the separate FCC
comparison above we use the same triple enumeration with upper
coordinate limit $\lfloor\|\mathbf s_k\|\rfloor$ and count eligible
indices by their residue classes. This comparison requires no ranks.

\subsection{Locating a nonzero transverse level}\label{subsec:first-level}

We now turn from the finite census to the upper bound.
For a primitive normal $n$ and $k\in\Z^3$, recall that
$d=|n\cdot k|/\|n\|$ and $q=\|k\|^2-d^2$.
The quantity $b(q,d)$ sums the multiplicities of this pair
with weights $c_n\|n\|$. In the qualitative proof we could use
the first nonzero pair wherever it occurred. Here we need a bound
on its transverse coordinate independent of $R$.

\begin{lemma}[First transverse level]\label{lem:firstq}
For any nonzero real vector $c$ on $J(R)$, some $b(q,d)$ of
Lemma~\ref{lem:angular} is nonzero with $q<1$ and $d>0$.
\end{lemma}
\begin{proof}
We first record all the axial coordinates in one square class of
normal lengths. For $m=m_n$ put $K_n=n^\perp\cap\Z^3$, choose
$n\cdot u_n=1$ with $u_n\in\Z^3$, and set $w_n=u_n-n/m$.
As in the proof of Lemma~\ref{lem:extension}, $w_n$ generates $K_n^*/K_n$
and $\|w_n\|^2\equiv-1/m\bmod1$. For $h\bmod m$ and
$\operatorname{Im}\tau>0$ form the column with components
\[
 \theta_{m,h}(\tau)=\sum_{m_n=m} c_n
   \sum_{x\in K_n+h w_n} e^{\pi i\tau\|x\|^2}.
\]
The plane $n\cdot k=h$ in $\Z^3$ projects bijectively to the indicated
coset. Write $e(x)=e^{2\pi i x}$. For $\gamma=\left(\begin{smallmatrix}
a&b\\c'&d'\end{smallmatrix}\right)\in{\rm SL}_2(\Z)$ use the action
\[
 (f|_l\gamma)(\tau)=(c'\tau+d')^{-l}
 f\big((a\tau+b)/(c'\tau+d')\big).
\]
With $S:\tau\mapsto-1/\tau$ and $T:\tau\mapsto\tau+1$ represented
by the usual matrices with bottom rows $(1,0),(0,1)$, respectively,
\[
 \begin{aligned}
 \theta_m|_1 S&=-i F_m\theta_m,&
 (F_m)_{jh}&=m^{-1/2}e(-jh/m),\\
 \theta_m|_1 T^2&=B_m\theta_m,&
 (B_m)_{jh}&=\mathbf1_{j=h}e(-j^2/m).
 \end{aligned}
\]
Indeed Poisson summation on $K_n$ gives the factor
$(-i\tau)/\sqrt m$ and phase $e(jh\|w_n\|^2)$ on dual coset $h$
for input coset $j$. Translation uses the squared norm modulo one.
Indeed $\|x+jw_n\|^2-j^2\|w_n\|^2$ is integral for $x\in K_n$,
which explains the use of $T^2$ even for an odd lattice. The diagonal
phases have modulus one and the rows of $F_m$ are orthonormal by
the sum of a geometric progression.

Choose the squarefree part $\ell$ of a maximal supported $m_n$.
For all supported $m=\ell r^2$ take $A$ the least common multiple of
these $r$, and $M=\ell A^2$. For each such $m$ put $t=A/r$, so
$M=mt^2$. Define a map from columns modulo $m$ to columns modulo $M$ by
\[
 (V_m v)_j=\begin{cases}v_{j/t\bmod m}&t\mid j,\\0&t\nmid j.\end{cases}
\]
The identity $B_M V_m=V_m B_m$ follows on the support $j=tu$
from $j^2/M=u^2/m$. For the Fourier transform, the lifts of $h$
are $t(h+am)$ for $0\le a<t$.
For $F_m$, the $j$th entry of $F_M V_m\mathbf e_h$ equals
\[
 M^{-1/2}e(-jth/M)\sum_{a=0}^{t-1}e(-ja/t)
 =(V_m F_m\mathbf e_h)_j .
\]
Indeed the sum vanishes unless $j=tu$, when the entry becomes
$m^{-1/2}e(-uh/m)$.
Thus $\Theta=\sum_m\sqrt m\,V_m\theta_m$, summing over this square
class, transforms by unitary matrices under $\Gamma=\langle S,T^2\rangle$.
For any integer $j>0$, the coefficient of $e^{\pi i q\tau}$ in
$\Theta_{j\bmod M}$ is $b(q,j/\sqrt M)/2$. Indeed a positive axial
coordinate $j/\sqrt M$ requires $n\cdot k=j/t$ for the positive sign.
No other square class can give that distance, and the negative sign
contributes equally. The marked pair for a maximal supported normal in
the proof of Theorem~\ref{thm:angular} gives a nonzero coefficient.
One may shift $k$ by a multiple of $n$ to make $n\cdot k>0$,
preserving the squarefree determinant and the isolation argument.

Let $Q$ be the first exponent of this nonzero vector. To bound it
independently of $M$, take the tensor product
\[
 G=\Theta\otimes(\Theta|_1T)\otimes(\Theta|_1TS).
\]
The weight-three action on $G$ applies the weight-one action to
each factor. Right multiplication of $I,T,TS$ by $S$ fixes the
first factor and exchanges the last two up to left factors in
$\Gamma$, since $S^2=-I$. Right multiplication by $T$ exchanges
the first two and preserves the third up to such factors, since
$T^2\in\Gamma$ and $TST=(-ST^{-2})(TS)$. Thus the action preserves
the product of the three Euclidean norms, which equals the tensor
norm. With $y=\operatorname{Im}\tau$ we obtain
\[
 \|G(\gamma\tau)\|=|c'\tau+d'|^3\|G(\tau)\|,\qquad
 \operatorname{Im}(\gamma\tau)=y/|c'\tau+d'|^2 .
\]
Hence $y^{3/2}\|G(\tau)\|$ is invariant under $\mathrm{SL}_2(\Z)$.
Each factor is holomorphic and nonzero off a discrete set, so the
product is nonzero somewhere. For bounded real part
and $y\to\infty$ the first two factors are $O(e^{-\pi Q y})$ and
the third is bounded. Indeed a planar Gaussian sum at height $v$
is $O(1+1/v)$ by counting in disks, giving
$O(|\tau|^{-1}+|\tau|/y)$ for the third factor.
Constants here may depend on the vector and on $M$.

If $Q>0$, the invariant function attains a positive maximum at some
$\tau$ with $y\ge\sqrt3/2$. Indeed one can maximize height in an orbit
by minimizing $|c'\tau+d'|$, then translate to
$|\operatorname{Re}\tau|\le1/2$, where inversion forces $|\tau|\ge1$.
For $0<Q'<Q$ the norm of $G(z)e^{-2\pi i Q'z}$ is periodic in the
real direction and decays at infinity. Its maximum above height $y/2$
is on that boundary by the maximum principle, applied at a putative
interior maximum to a scalar projection onto the maximizing vector.
Comparing with $\tau$ and using maximality of the invariant function
gives
\[
 e^{2\pi Q'y}\|G(\tau)\|
 \le e^{\pi Q'y}\sup_{x\in\R}\|G(x+iy/2)\|
 \le 2^{3/2} e^{\pi Q'y}\|G(\tau)\|.
\]
Cancel and let $Q'\uparrow Q$. Since $y\ge\sqrt3/2$, we obtain
$Q\le3\log 2/(\pi\sqrt3)<1$, also true for $Q=0$. Each residue has
a positive representative $j$, proving the lemma.
\end{proof}

\subsection{Detecting one level by axial moments}\label{subsec:moments}
For a fixed transverse level $q=a/D\ge0$ in lowest terms with nonzero
multiplicity, set
\[
 K=\kappa_D,\qquad b_\infty(q)=\sup_{d\ge0}|b(q,d)|,\qquad
 M_i(q)=\sum_{d>0}b(q,d)d^{-2i-2}.
\]
The following estimate is relative to $b_\infty(q)$, even when the weights at
other levels are much larger.

\begin{lemma}[Axial moments at one level]\label{lem:localmoment}
Fix $\eta>0$. For all sufficiently large $R$, uniformly in the level
and the real vector $c$, either $|b(q,0)|=b_\infty(q)$ or
\[
 |M_i(q)|\ge b_\infty(q)\exp(-K R^\eta)
 \quad\text{for some integer }0\le i\le K R^\eta .
\]
\end{lemma}
\begin{proof}
\textbf{Progressions and node count.}
For a contributing normal, $D\mid m_n$ since $m_n q$ is integral.
Write $m_n=D f r^2$ with $f$ squarefree and $fr^2\le R^2/D$. If
$x=d^2>0$, then $Dx$ is integral and $f r^2 Dx=(n\cdot k)^2$.
Consequently
\[
 x=f j^2/D,\quad |n\cdot k|=frj,\quad
 f j^2\equiv-a\pmod D,\qquad j\ge1.
\]
The pair $(f,j)$ is uniquely determined by $x$. Distinct possible $x$
differ by at least one, since $q+x$ is integral, and over these values
$\sum_x 1/x\le D\zeta(2)\sum_{f\le R^2/D}1/f$. The number of allowed
residues $j\bmod D$ per $f$ is $R^{o(1)}$ uniformly. Indeed for $D>1$
the congruence requires $f,j$ to be units. Comparing two roots by
factoring the difference of squares gives at most two roots per odd
prime power and four for a power of two. Thus the bound follows by the
Chinese remainder theorem, since for every $\delta>0$ one has
$2\le p^\delta$ outside finitely many primes. For $D=1$ there is
one residue.

Fix a squarefree $f$ occurring above and an allowed residue $1\le j_0\le D$.
Put $j=j_0+lD$ for $l\ge0$
and $y_l=b(q,\sqrt x)$. For each $r$ the corresponding summand is
periodic in $l$ with period $r$, because increasing $j$ by $rD$
increases $frj$ by $m_n$, and translation by $n$ preserves $q$.
Here one can count the positive signed coordinate and double.
It follows by finite Fourier expansion that
$y_l=\sum_\lambda a_\lambda\lambda^l$ over the $L_f$ distinct roots
of unity satisfying $\lambda^r=1$ for some $r$ with
$Dfr^2\in\mathcal M$. Thus
\[
 L_f\le\sum_{r:\,Dfr^2\in\mathcal M}r\le R^2/(Df),
 \qquad \sum_f L_f\le K.
\]
Distinct roots have distance at least $R^{-2}$ by the spacing of
fractions. Applying the coefficients
of $\prod_{\mu\ne\lambda}(z-\mu)/(\lambda-\mu)$ to the initial
$L_f$ values recovers $a_\lambda$, so
\begin{equation}\label{eq:progression}
 \sup_l|y_l|\le L_f(2R^2)^{L_f}\max_{0\le l<L_f}|y_l|.
\end{equation}

Take the first $4L_f$ values of $x$ on each progression as interpolation
nodes, including possible zeros of $b$. There are at most
$K R^{o(1)}$ nodes by summing $4L_f$ over $f$ and residues.
They lie between $R^{-2}$ and $16R^4$ since $x\le16 f D L_f^2$.

\paragraph{Coefficient growth.}
Suppose $|b(q,0)|<b_\infty(q)$. Put $J=\lceil K R^{\eta/2}\rceil$ and
choose $x_*$ maximizing $|b(q,\sqrt x)|x^{-J}$ over the first $L_f$
nodes of all progressions. Denote the maximum by $B$. By
\eqref{eq:progression}, $B\ge b_\infty(q)\exp(-O(J\log R))$.
Form the polynomial
\[
 P(z)=\prod_{\substack{x\text{ a node}\\x\ne x_*}}
 \frac{z-1/x}{1/x_*-1/x}.
\]
Its coefficient $\ell^1$ norm is at most $\exp(K R^{o(1)})$ since
each factor costs at most
$x_*(x+1)/|x-x_*|\le16R^4(16R^4+1)$.
Only the number of roots modulo $D$ introduces a subpower loss
in the node count. It is at most $4\cdot2^{\omega(D)}$ with
$\omega(D)$ the number of distinct prime divisors. Since $D\le R^2$,
this loss and the logarithm of the factor bound are uniform in
the level and in the choice of length set.
This bound, with a possibly different $o(1)$, also holds for
$|P(1/x)|$ at all possible $x$ since $1/x\le R^2$.

\paragraph{Omitted tail.}
Every omitted $x$ is at least $16 f D L_f^2$, whereas the first
$L_f$ values on \emph{its own} progression are at most $f D L_f^2$. Hence
$|b(q,\sqrt x)|x^{-J}\le B\,16^{-J}\exp(O(K\log R))$
by \eqref{eq:progression}. Since $\sum_x1/x\ll D\log(2R)$, the
absolute contribution of the omitted values is at most
\[
 B\,16^{-J}\exp(KR^{o(1)})\,O(D\log(2R))\le B/(2x_*).
\]
Here $J\ge K R^{\eta/2}$ dominates both $KR^{o(1)}$ and $\log R$,
and $D,x_*$ are polynomially bounded. Of the retained nodes only
$x_*$ contributes, with absolute value $B/x_*$. Thus
\[
 \left|\sum_x b(q,\sqrt x)x^{-J-1}P(1/x)\right|
 \ge B/(2x_*) .
\]
Expanding $P$ bounds the left side by
$\|P\|_1\max_{J\le i\le J+\deg P}|M_i(q)|$.
Since $J\log R=o(K R^\eta)$, this proves the claim.
\end{proof}

\subsection{From the Gaussian transform to the rank bound}\label{subsec:gaussian-rank}

We now have a level below one and a bound on the number of
moments needed at any fixed level. The largest term after
Gaussian weighting need not occur at the first nonzero level.
We select the largest weighted term, separate it from the other
frequencies, and only then pass from integer height to nullity.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:cutoff}]
It suffices to treat SC, since shell $4t$ in either other lattice
doubles the SC row at $t$. Thus its kernel through $T$ lies in the
SC kernel through $\lfloor T/4\rfloor$, which has at least the same
nullity. Write $m_{\max}=\max\mathcal M$. Since
$\sum_{j\le X}v(j)\le\sum_{r\le\sqrt X}r\lfloor X/r^2\rfloor
\ll X\log(2X)$, we have
\[
\begin{gathered}
 \kappa_D\le\kappa_1,\qquad
 \kappa_D\ll (m_{\max}/D)\log(2m_{\max})\quad(D\le m_{\max}),\\
 m_{\max}\kappa_1\le\Lambda\ll m_{\max}^2\log(2m_{\max}).
\end{gathered}
\]
Fix $\alpha=\min(1/8,\varepsilon/4)$ and put $Y=\Lambda R^\alpha$.
Throughout this proof the lower threshold on $R$ depends only on
$\alpha$ (chosen in terms of $\varepsilon$), uniformly in the list,
the nullity, $T$ and the vector, including its height. In particular
$R^\alpha\le Y\ll R^{4+\alpha}\log(2R)$, so $Y^2\le R^9$ for large
$R$. We first work below this auxiliary ceiling and then exclude a
kernel at the ceiling itself.
Initially let $T\le Y^2\le R^9$ be an integer and $c$ any nonzero integer
kernel vector through $T$, extended by zeros to $J(R)$.
Let $q_0$ be the least level with $b_\infty(q_0)>0$.
By Lemma~\ref{lem:firstq}, $q_0<1$. Moreover $b_\infty(q_0)\ge1$.
Indeed at positive $d$ all contributing $m_n$ have the same squarefree
part since $d\sqrt{m_n}$ is integral. Hence a nonzero weight has
magnitude at least one. If only $d=0$ contributed, then $q_0=0$ since
$q_0+d^2$ is integral. At level zero the points are multiples of
the primitive normals. For the smallest $m$ with
$\sum_{m_n=m}c_n\ne0$, the weight at $d=\sqrt m$ is then
$2\sqrt m\sum_{m_n=m}c_n\ne0$, a contradiction.

\paragraph{Complex Gaussian parameter.}
Set $s=\pi^2/(Y(1+iw))$ and
\[
 G_q(w)=\sum_d b(q,d)sI_s(d).
\]
Work on $|\operatorname{Re}w|\le2$, $|\operatorname{Im}w|\le1/2$,
so $\sigma=sY$ lies in a fixed compact subset of the right half-plane.
For $d>0$ the expansion of Lemma~\ref{lem:angular} gives
\begin{equation}\label{eq:complexexp}
 sI_s(d)=-\sum_{j=0}^{\nu-1}
 \frac{(2j+1)!}{j!(2\pi)^{2j+2}}(s/d^2)^{j+1}
 +O\left(\frac{(C \nu)^\nu}{(Yd^2)^{\nu+1}}\right)
\end{equation}
with an absolute $C$ for every $\nu\ge1$. Indeed substitute $x=\sqrt Y\,v$
in the integral and integrate by parts $2\nu+2$ times. For
$h(v)=v e^{-\sigma v^2}$ and $|z|=\sqrt \nu$ we have
$|h(v+z)|\le(v+\sqrt \nu)e^{-c_0 v^2+C_0\nu}$ for $v\ge0$ with uniform
$c_0,C_0>0$. Cauchy's derivative estimate then bounds
$|h^{(2\nu+1)}(0)|+\int_0^\infty|h^{(2\nu+2)}(v)|\,dv$
by $(C\nu)^\nu$ after increasing $C$. Also $sI_s(0)=1/2$.

Write $D$ for the reduced denominator of $q$. On the supported
positive axial grid, $d^{-2}\le D$ and, by Lemma~\ref{lem:localmoment},
$\sum d^{-2}\ll D\log(2R)$. Summing \eqref{eq:complexexp} with
$\nu=1$ and using $\sum d^{-4}\le D\sum d^{-2}$ gives
\[
 |G_q(w)|\ll b_\infty(q)
 \left(1+(D/Y+D^2/Y^2)\log(2R)\right).
\]
For each normal the projections lie on a grid of mesh $1/m_n$
in a ball of radius $\sqrt q$. At fixed absolute axial coordinate
each projection lifts to at most two points. Hence
\[
 b_\infty(q)\le 2p\mathcal H R(1+2R^2\sqrt q)^3.
\]
There are at most $\sum_{D\le R^2}(D+1)=O(R^4)$ possible levels
per unit interval. These bounds justify holomorphy in the interior and absolute convergence.
Poisson summation in Lemma~\ref{lem:angular} extends to this parameter
by analytic continuation (the same estimates hold on compact subsets
of $\operatorname{Re}s>0$ with constants depending on the compact set).

\paragraph{Combining the two decay factors.}
Allow $z=\pi^2/s$ to vary over $\operatorname{Re}z>0$. The two
expressions for the transform are
\[
 F(z)=\frac{s^2}{\pi}\sum_{t>T}e^{-st}\sum_n c_n M_t(n)
     =\sum_{q\ge q_0} e^{-qz}\sum_d b(q,d)sI_s(d).
\]
Consider $F(z)\exp(q_0 z+\pi^2 T/z)$ on the closed region
$\operatorname{Re}z\ge1$, $|z|\le R^{10}$. Here
$|s|\le\pi^2$ and $\rho=\operatorname{Re}s\ge\pi^2 R^{-20}$.
On the straight boundary $|e^{q_0 z}|\le e$. The first series after
multiplication by $e^{Ts}$ is bounded by $\mathcal H R^{O(1)}$, using
$M_t(n)=O(Rt^2)$ by counting in a cube and summing
$(T+j)^2e^{-j\rho}$ for $j\ge1$. This last sum is
$O(T^2/\rho+\rho^{-3})$, so only the ceiling $T\le R^9$,
$p=O(R^3)$ and the lower bound on $\rho$ enter the polynomial cost.
On the circular boundary $T|s|\le\pi^2/R$. The second series after
multiplication by $e^{q_0 z}$ is bounded by $\mathcal H R^{O(1)}$.
Indeed two integrations by parts in $I_s$ give for $d>0$
\[
 |sI_s(d)|\le \frac{|s|}{(2\pi d)^2}
 \left(1+3|s|/\rho+2|s|^2/\rho^2\right),
\]
by integrating the absolute second derivative of $x e^{-s x^2}$.
Use the axial sum bound and sum over unit intervals in $q-q_0$
with weight $e^{-(q-q_0)}$. The factor in parentheses is
$O(R^{40})$ and the remaining level sum, apart from the grid and
multiplicity factors above, is bounded by the absolute constant
$\sum_{j\ge0}(3+j)^{3/2}e^{-j}$ since $q_0<1$.

Write $\Omega=\{z:\operatorname{Re}z>1,\ |z|<R^{10}\}$.
The normalized function is holomorphic on a neighbourhood of its
closure. The two boundary estimates and maximum modulus give
\[
 \max_{\overline\Omega}|F(z)e^{q_0z+\pi^2T/z}|
 =\max_{\partial\Omega}|F(z)e^{q_0z+\pi^2T/z}|
 \le \mathcal H R^{O(1)} .
\]
For real $|w|\le1$, $z=Y(1+iw)$ lies inside $\Omega$, and
$\operatorname{Re}(1/z)=1/(Y(1+w^2))\ge1/(2Y)$. Dividing out
the exponential therefore gives
\[
 |F(Y(1+iw))|\le \mathcal H R^{O(1)}
       \exp\big(-Yq_0-\pi^2T/(2Y)\big).
\]
The part with $q>2$ costs at most $\mathcal H R^{O(1)}e^{-2Y}$.
Since $T/Y\le Y$ and $q_0<1$, we obtain
\begin{equation}\label{eq:smallband}
 \left|\sum_{q\le2}e^{-Yq}e^{-iYqw}G_q(w)\right|
 \le \mathcal H R^{O(1)}e^{-Yq_0-T/Y}
 \qquad(-1\le w\le1)
\end{equation}
for all sufficiently large $R$.

\paragraph{Detecting one amplitude.}
Choose a level $q=a/D\le2$ maximizing $A=e^{-Yq}b_\infty(q)$.
We have $A\ge e^{-Yq_0}$ by the bound on $b_\infty(q_0)$. Set $K=\kappa_D$ and
$\nu=\lceil K R^{\alpha/2}\rceil$. We claim
\begin{equation}\label{eq:amplitude}
 \|G_q\|_{L^2[-1/2,1/2]}\ge b_\infty(q) e^{-C_1 \nu}
\end{equation}
for a fixed constant $C_1$. With $v=(1+iw)^{-1}$,
\eqref{eq:complexexp} approximates $G_q$ by the polynomial
\[
 P(v)=\frac{b(q,0)}2-\sum_{j=0}^{\nu-1}
 \frac{(2j+1)!}{j!(2\pi)^{2j+2}}M_j(q)(\pi^2 v/Y)^{j+1}.
\]
The error is at most $b_\infty(q) R^{O(1)}(C \nu D/Y)^\nu$ since
$\sum_{d>0}d^{-2}\le R^{O(1)}$ on the supported grid.
Here $\nu D/Y=O(R^{-\alpha/2})$ since $KD\le\Lambda$.
Some coefficient has magnitude at
least $b_\infty(q) e^{-\nu}$ for large $R$, by Lemma~\ref{lem:localmoment}
with $\eta=\alpha/4$, since $K R^{\alpha/4}\log R=o(\nu)$.

Divide $[-1/2,1/2]$ into $\nu+1$ equal intervals and choose in the middle
half of each a point $w_j$ with
$|G_q(w_j)|\le\sqrt{2(\nu+1)}\|G_q\|_2$. The corresponding $v_j$
have modulus at most one and $|v_j-v_k|\ge c_1|j-k|/\nu$ for an
absolute $c_1>0$. The sum of the coefficient norms of the Lagrange
basis is at most
$\sum_{j=0}^\nu (2\nu/c_1)^\nu/(j!(\nu-j)!)\le C_2^\nu$.
The error times this factor is $o(b_\infty(q) e^{-\nu})$.
Comparing with the large coefficient proves \eqref{eq:amplitude}.

\paragraph{Separating neighboring levels.}
Multiply the sum in \eqref{eq:smallband} by
$(1-w^2)^\nu e^{iYqw}\overline{G_q(w)}$ and integrate from $-1$ to $1$.
By \eqref{eq:amplitude} the diagonal term is at least
\[
 A b_\infty(q) (3/4)^\nu e^{-2C_1\nu}.
\]
For a different level $q'\le2$, the product
$(1-w^2)^\nu G_{q'}(w)\overline{G_q(\bar w)}$ is holomorphic near
the interval and vanishes to order at least $\nu$ at both ends.
Cauchy's estimate on circles of radius $1/4$ bounds its $\nu$th
derivative on the interval by $b_\infty(q')b_\infty(q) R^{O(1)}(C_3 \nu)^\nu$.
Integrating by parts $\nu$ times and using $e^{-Yq'}b_\infty(q')\le A$
therefore bounds the absolute contribution by
\[
 A b_\infty(q) R^{O(1)}
 \left(\frac{C_3 \nu}{Y|q-q'|}\right)^\nu .
\]
The denominator of $q'$ divides some $m'\in\mathcal M$, so
$Y|q-q'|\ge Y/\operatorname{lcm}(D,m')\ge K R^\alpha$.
Consequently the sum of all off-diagonal terms is negligible compared
with the diagonal, since $\nu\ge R^{\alpha/2}$ and the ratio inside
the parentheses is $O(R^{-\alpha/2})$. More explicitly, after
division by the diagonal the total costs at most
$R^{O(1)}(C_4 R^{-\alpha/2})^\nu$. The polynomial pays for
$O(R^4)$ levels and two normalized amplitudes on the Cauchy
circles. The height never enters this ratio.
By \eqref{eq:smallband} the entire integral is bounded by
$A b_\infty(q) \mathcal H R^{O(1)}e^{-T/Y}$. Comparing with half the diagonal gives
\[
 T/Y\le \log \mathcal H+O(\nu+\log R),\qquad \nu\le 2\kappa_1 R^{\alpha/2}.
\]

\paragraph{From height to rank.}
For nullity $r>0$ choose $d=p-r$ independent rows $a_i$. Put
$w(a)=\max(1,\sum_j|a_j|)$ and $\mathcal W=\prod_i w(a_i)$.
Choose $B$ with $B^r\le\mathcal W<(B+1)^r$. On $\{0,\ldots,B\}^p$
the integer values of $a_i$ occupy an interval of at most
$1+B\sum_j|a_{ij}|\le(B+1)w(a_i)$ integers. There are fewer
than $(B+1)^p$ images. Subtracting distinct preimages gives a
nonzero integer vector killing every row, of height
$\mathcal H^r\le B^r\le\mathcal W$. In particular, if the rank through
$t\le T$ is $k$, extend an early basis to obtain
\[
 \mathcal H^r\le \mathcal B(t)^k \mathcal B(T)^{d-k},\qquad
 \mathcal B(t)=\max\{1,2p(2s+1)^2R(s+1)\},\quad s=\lfloor\sqrt t\rfloor.
\]
Indeed two coordinates and the sign of the third specify a displacement
at fixed squared norm. Since $p=O(R^3)$ and $T\le R^9$, this gives
$\log\mathcal H\ll(p/r)\log R$.
Inserting this height into the transform estimate gives
\[
 T\ll \Lambda R^\alpha\bigl((p/r)\log R+\kappa_1R^{\alpha/2}\bigr).
\]
At each $m$ there are $O(m_{\max})$ triples by fixing two coordinates, so
$p\ll m_{\max}|\mathcal M|\le m_{\max}\kappa_1\le\Lambda$.
Consequently the right side is $o(Y^2)$ uniformly for $r\ge1$.
Positive nullity at $\lfloor Y^2\rfloor$ is impossible for large
$R$, and adding rows cannot restore it. This removes the ceiling.

For an arbitrary relation the transform bound gives
$T\ll\Lambda R^\alpha(\log \mathcal H+\log R+\kappa_1R^{\alpha/2})$.
Since $\kappa_1\ge1$ and $2\alpha\le\varepsilon$, these two bounds
give \eqref{eq:heightcut} and \eqref{eq:nullity}. Finally
$\Lambda\ll R^4\log(2R)$, $\kappa_1\ll R^2\log(2R)$ and $p\ll R^3$.
Thus for $r\ge1$ the last rank-deficient index is
$O_\varepsilon(R^{7+\varepsilon})$, absorbing the logarithms in
the spare powers of $R$. The reduction through $\lfloor T/4\rfloor$
costs only a constant factor. Theorem~\ref{thm:angular} covers bounded $R$.
\end{proof}

\subsection{Rank increments and the height of a circuit}

Let $t_1<\dots<t_p$ be the shells increasing rank on a nonempty
list. The last pivot may cost more than most of the others. In fact,
for some $A_\varepsilon=O_\varepsilon(R^{6+\varepsilon})$,
\[
 \frac1p\sum_{j=1}^p(t_j-A_\varepsilon)_+
 \ll_\varepsilon R^{4+\varepsilon}.
\]
Just before $t_{p-i+1}$ the nullity is $i$. Apply \eqref{eq:nullity}
with $\varepsilon/4$, taking $A_\varepsilon$ to absorb one plus
the term independent of $i$. The remaining bounds sum to
$O_\varepsilon(R^{4+\varepsilon/2}p(1+\log p))$, as required.

The following test isolates the arithmetic quantity that would
suffice to improve the bound even for the last pivot.

\begin{proposition}\label{prop:primitive-order}
Let $P$ be the integer shell matrix through $T$ on $p$ columns, of
real rank $d<p$. Select $d$ rows and $d+1$ columns giving a matrix
$M$ of rank $d$. Such a choice always exists. Number the selected
columns from zero and put
\[
 \delta_j=(-1)^j\det M_{\widehat j},\qquad
 g=\gcd_j |\delta_j|,\qquad v_j=\delta_j/g .
\]
Choose $k$ maximizing $|\delta_k|$. Then $v$ extends by zeros to a
nonzero integer relation on $P$. Its height is the order of the
class of $M_k$ in the quotient of $\mathbb Z^d$ by the lattice
generated by the other $d$ columns. In particular, if
$T\le A+B\log \mathcal H$ for every nonzero integer relation of height $\mathcal H$,
with $B\ge0$, then
\[
 T\le A+B\log(|\delta_k|/g)\le A+B\log |z_k|
\]
for every integral $z$ with $Mz=0$ and $z_k\ne0$.
\end{proposition}
\begin{proof}
Choose a column basis, add one more column and select a row basis
of this restriction. For any choice as in the statement, appending
any row of $P$ restricted to these columns as a first row gives a
singular square matrix. Expansion along this row proves the assertion
for $\delta$, hence for $v$. Some $\delta_j$ is nonzero by full row rank.
Any integer kernel vector of $M$ is rationally proportional to $v$.
Since $\sum_j a_j v_j=1$ for some integers $a_j$, the multiplier
is integral. Thus the attainable values of $z_k$ are exactly
$v_k\mathbb Z$. They are also the multipliers taking $M_k$ into
the indicated lattice. Finally $|v_k|=\max_j |v_j|$.
\end{proof}

After dropping any zero coefficients, the support is a circuit
of the column matroid. For fixed selected columns, changing the
independent rows preserves the integer kernel, so every $|v_j|$
is unchanged. The restriction need only have one more column
than its rank, regardless of the nullity of $P$. Consequently it
would suffice to find \emph{one} such restriction with
$\log(|\delta_k|/g)\ll_\varepsilon R^{2+\varepsilon}$ at each deficient
full-ball prefix. Indeed \eqref{eq:heightcut} would then give
$T\ll_\varepsilon R^{6+\varepsilon}$ after reducing the input
exponents. The existence of such a restriction is open.

\begin{proposition}\label{prop:shell-content}
Every $d$-row square shell minor for $d\ge1$ is divisible by
$2^{d-1}$, even for mixed lattice rows. If the shell index is
not a perfect square, every entry in its row is even.
\end{proposition}
\begin{proof}
For a displacement $x$ and normal $n$ the integer
$(x\cdot n)_+-\sum_j n_j(x_j)_+$ is unchanged under $x\mapsto-x$
and vanishes at zero. Pairing and permutation symmetry give
\[
 M_t^L(n)\equiv (n_1+n_2+n_3)M_t^L(1,0,0)\pmod 2.
\]
At nonsquare $t$ the involution $(x,y,z)\mapsto(x,-y,-z)$
has no fixed point and preserves $x_+$. Thus the axis coefficient
is even. In a square minor, add a row of odd axis coefficient,
if one exists, to each other such row. At least $d-1$ rows are
now even. Extract their factors of two.
\end{proof}

\subsection{Choosing the shells and dilation factors}
The two terms in \eqref{eq:nullity} give an immediate improvement
when the number of columns is small. The height estimate
\eqref{eq:heightcut} gives another when the shape is bounded.

In particular, $O_\varepsilon(R^{6+\varepsilon})$ suffices on any
list of at most $R^2$ families. The same bound determines the weights
on the full list if the base lattice polytope has diameter at most
$\exp(R^2)$. Indeed $2W$ is integral by triangulating each facet,
since a triangle's integral cross product is an integer multiple of
the primitive normal. Each facet has area $O(\exp(2R^2))$ and each
family has at most $48$ facets. Thus two different weight vectors
would yield the nonzero integer kernel vector $2(W-W')$ with
$\log \mathcal H=O(R^2)$ if all their measured leading coefficients agreed.
Apply \eqref{eq:heightcut}. This is uniqueness on a bounded class,
without an assertion of full column rank on $J(R)$ at this radius.

\begin{corollary}[Choosing measurements]\label{cor:design}
Fix $L$ equal to SC, BCC or FCC in the coordinates of
Section~\ref{sec:cubic}. For integer $R\ge2$ let $p=|J(R)|$.
Consider lattice polytopes whose
facet families lie in $J(R)$. In time polynomial in $R$ one
can select $p-1$ positive shells with least possible maximum index
$T=T_L^+(R)$ such that site and pair counts on the three dilations
$H,H+1,H+2$ determine all $p$ weights, where
\[
 H=\lfloor 4R^4\sqrt T\rfloor+1\ll_\varepsilon R^{15/2+\varepsilon}
 \qquad(\varepsilon>0).
\]
With sites available, no fixed set of fewer positive shells suffices
even at all dilations.
\end{corollary}
\begin{proof}
Start with $g/2$ and scan increasing shell indices, retaining precisely
the rows increasing rank until rank $p$ is reached. This attains $T$
without knowing the implied constant in Theorem~\ref{thm:cutoff}.
Enumeration in boxes of radii $R$ and $\lceil\sqrt T\rceil$ takes
polynomial time in $R$, as do exact rank tests by fraction-free
elimination, since after doubling the site row all entries are integers
of polynomial size and all minors have polynomial bit length.

Divide the last column of each determinant defining $H_{\mathcal N}(v)$
in Theorem~\ref{thm:polynomial}
by $\sqrt T$. Every row then has length at most $\sqrt2 R$, so
Hadamard's inequality bounds the original determinant by $4R^4\sqrt T$.
Thus Corollary~\ref{cor:differences} recovers every selected deficit
coefficient. The three site counts determine $c_2$ as well, since
$(|X_h|-1)/h$ is quadratic in $h$ with linear coefficient $c_2$.
Full rank now gives the weights. Minimality follows from
Theorem~\ref{thm:span} since $100\in J(R)$ and one site row and
fewer than $p-1$ other rows have rank below $p$.
\end{proof}

\subsection{Improved bounds from the squared lengths}

The divisor structure of the lengths can improve the cutoff
even for lists larger than $R^2$. The next result includes
lists of order $R^{5/2}$ with no common divisor greater than
one among their squared lengths.

\begin{corollary}[Lists with restricted squared lengths]\label{cor:lengths}
Suppose that for an integer $1\le B\le R^2$ each $m\in\mathcal M$
either is divisible by $B$ or satisfies $m\le R^2/B$. Full rank
holds by squared radius
\[
 O_\varepsilon\bigl(R^{7+\varepsilon}v(B)/B^2\bigr).
\]
In particular, the exponent $6+\varepsilon$ suffices for squarefree
$B\ge\sqrt R$, and for arbitrary $B\ge R^{2/3}$.
For a single squared length $m\ge2$ the bound is
$O_\varepsilon(m^{3/2+\varepsilon}v(m))$.
\end{corollary}
\begin{proof}
First observe that for $b\le R^2$ and $1\le X\le R^2$,
\[
 \sum_{j\le X}v(bj)\le v(b)X R^{o(1)} .
\]
Write $b=s v(b)^2$, $j=t r^2$ with $s,t$ squarefree. Then
$v(bj)=v(b)r\gcd(s,t)$. Summing $\gcd(s,t)$ over all
$t\le X/r^2$ costs at most $(X/r^2)\sum_{d\mid s}1$ by summing
over common divisors. Sum over $r$ and use the elementary divisor
bound proved after Theorem~\ref{thm:twosizes}.

Put $g=\gcd(D,B)$. For the multiples of $B$ contributing to
$\kappa_D$, write $m/D=(B/g)j$ with $j\le R^2g/(DB)$.
The smaller lengths contribute at most $\sum_{j\le R^2/(BD)}v(j)$.
Thus
\[
 \kappa_D\le R^{2+o(1)}g\,v(B)/(DB),\qquad
 \operatorname{lcm}(D,m')\le DR^2/g\quad(m'\in\mathcal M).
\]
The second bound uses $g\mid m'$ for multiples and $g\le B$ for
the other lengths. Hence $\Lambda\le R^{4+o(1)}v(B)/B$.
There are at most $2R^2/B$ lengths, each with at most $R^{1+o(1)}$
triples by the same sum-of-two-squares count used after
Theorem~\ref{thm:twosizes}. Now apply \eqref{eq:nullity} with
$r\ge1$, using $v(B)\le\sqrt B\le R$. For one length take
$B=m$ and $R=\max(2,\sqrt m)$.
\end{proof}

The squarefree case includes lists of order $R^{5/2}$ even with
$\gcd(\mathcal M)=1$. Take $B$ an odd prime, $R=B^2$, and all
families allowed by Corollary~\ref{cor:lengths}, including $100$.
There are $B^2-1$ nonzero solutions of
$x^2+y^2+z^2=0$ modulo $B$. Indeed, for the quadratic character
$\chi$ extended by zero, $\sum_x\chi(x^2-a)=-1$ for $a\ne0$
by counting $(x-y)(x+y)=a$. Thus there are $B-\chi(-1)$ choices
of $(x,y)$ for each $z\ne0$, and $B+(B-1)\chi(-1)$ for $z=0$
before removing the origin. In the cube $[1,X]^3$ with
$X=\lfloor R/\sqrt3\rfloor$ these classes give
$(1+o(1))X^3/B$ triples. A common divisor $d$ is coprime to $B$.
For $2\le d\le X/B$, the count of triples divisible by $d$ is at
most $(B^2-1)(X/(dB)+1)^3$. Their sum is bounded by
\[
 (\zeta(3)-1)X^3/B+O(X^2+BX\log X).
\]
The remaining $d>X/B$ cost $O(XB^2)$ by summing $(X/d)^3$.
Both errors are $o(X^3/B)$, leaving $\gg R^{5/2}$ primitive triples
and at most $48$ per family. Counting the same residue classes in
$[-R,R]^3$ and adding $O((R^2/B)^{3/2})$ short vectors gives
the matching upper bound.

This list size is sharp up to subpolynomial factors for the
full-rank estimate obtained by setting $r=1$ in \eqref{eq:nullity}
when $\max\mathcal M\asymp R^2$. Indeed
$p\le R^{1+o(1)}|\mathcal M|\le R^{1+o(1)}\kappa_1$ and
$\Lambda\ge\kappa_1\max\mathcal M$. Thus
$\Lambda(\kappa_1+p)\ge p^2 R^{1-o(1)}$, so a bound of
$R^{6+o(1)}$ from this expression requires $p\le R^{5/2+o(1)}$.
This restriction applies only to the estimate.

\subsection{Two restrictions on the recovery problem}
The two bounds below concern the same deficit matrix as
Theorem~\ref{thm:cutoff}. The first restricts the columns,
the second the available rows.

\begin{corollary}[Short lists and missing shells]\label{cor:restricted}
Let $\varepsilon>0$ and use any of the three lattices.
\begin{enumerate}
\item For fixed $k\ge3$ the largest cutoff among lists of $k$
families in $J(R)$ lies between $c_kR^2$ and
$C_{k,\varepsilon}R^{2+\varepsilon}$ for sufficiently large $R$.
\item Fix an odd squarefree $P\le R$ and any $a\bmod P$.
On $J(R)$ the rows with $t\equiv a\bmod P$ span by squared radius
$C_\varepsilon P^2\sqrt{P/\gcd(P,a)}\,R^{7+\varepsilon}$.
Consequently one can select $P$ disjoint bases of rows by
$C_\varepsilon P^{5/2}R^{7+\varepsilon}$.
\end{enumerate}
\end{corollary}
\begin{proof}
For the first part take $r=\lfloor k/2\rfloor$ in
Theorem~\ref{thm:sparselists}. For the second apply
Theorem~\ref{thm:progression-cut} with $p=|J(R)|=O(R^3)$
and $\sqrt{P/\gcd(P,a)}\,R^2\le R^3$. Select a basis in each class.
\end{proof}
The second assertion tolerates the loss of any $P-1$ rows
from the indicated prefix, since at least one basis remains
intact. Neither assertion concerns numerical conditioning.

\begin{corollary}[Unknown facet families]\label{cor:unknown-families}
Fix $k\ge3$ and one of the three cubic lattices. Consider all lattice
polytopes with at most $k$ facet families in $J(R)$. Assign weight
zero to every absent family. Let $U_{L,k}(R)$ be the least squared
radius through which the deficit coefficients $\beta_t$ determine
this entire vector on the class. For each $\varepsilon>0$ and all
sufficiently large $R$,
\[
 c_k R^2\le U_{L,k}(R)\le C_{k,\varepsilon}R^{2+\varepsilon}.
\]
The bounds also hold if one observes the site and ordered pair counts
at every positive integer dilation instead.
\end{corollary}
\begin{proof}
Two candidates together use at most $2k$ families. If the measured
coefficients agree, their weight difference lies in the kernel of
the deficit matrix restricted to that union. Enlarge the union to
$2k$ families if necessary. Corollary~\ref{cor:restricted}(1) gives
full column rank by the stated upper bound, uniformly over these
choices. The nonzero entries identify the families, since every
facet has positive area. Site and pair counts supply the same
coefficients by Corollary~\ref{cor:differences}.

Conversely, take the three families of Proposition~\ref{prop:large}
with $K$ the largest odd integer at most $R/3$. For large $R$ all
three lie in $J(R)$. The vector $(1,-2,1)$ annihilates the site
row and every deficit row through $(K+1)^2$ in each lattice.
The list contains $100$, so Theorem~\ref{thm:span} gives two
actual polytopes with different weights and identical site and
pair counts on this prefix at every positive integer dilation.
This proves both lower bounds.
\end{proof}

\section{Several sizes and the effect of count errors}\label{sec:conditioning}
Full rank decides uniqueness for exact measurements. To compare
designs under measurement error we also need the inverse matrix
and the spacing between sizes. We compare consecutive and
proportional dilations. These are conditioning estimates for
exact designs. For instance, the sufficient condition
$H>243$ for the six-family SC deficit design in Table~\ref{tab:recovery}
is a uniform polynomiality guarantee. It says nothing about the
precision of a measurement at that size.

If the reported datum is mean coordination $z_t=A_t/N$, then
$B_t=N(|V_t|-z_t)$. Absolute errors bounded by $e_N,e_z$ give
\[
 |\delta B_t|\le \bigl||V_t|-z_t\bigr|e_N+(N+e_N)e_z .
\]
A common error in $N$ couples different shells. For a fixed
crystal and shell, $N$ grows cubically, so even with known $N$
a fixed absolute tolerance on the deficit requires
$e_z=O(H^{-3})$ in the worst case. The proportional rounding
test below instead allows a deficit error of order $H^2$
with a sufficiently small constant.

\subsection{Amplification at consecutive dilations}
Measure the same shape at $H,H+1,H+2$ in the polynomial range.
Write $N(h)=|X_h|$ and $\mathbf d=(1,-2,1)/2$. Applying $\mathbf d$ to the three
deficits gives $\beta_t$. To include the site row, use $N(0)=1$
as in Corollary~\ref{cor:design}. The linear coefficient of
$(N(h)-1)/h$ is $c_2$. Taking that coefficient in quadratic
Lagrange interpolation gives
\begin{equation}\label{eq:site-three}
 c_2=\sum_{i=0}^2 C_i(N(H+i)-1),\qquad
 C=\left(-\frac{2H+3}{2H},\ 2,\ -\frac{2H+1}{2(H+2)}\right).
\end{equation}
Let $M_T$ be an invertible matrix of the chosen deficit rows
and, if used, the site row $g/2$ labelled by zero. By
\eqref{eq:linear}, $W=\covol(L)M_T^{-1}y$, where $y_t=\beta_t$
at positive indices and $y_0=c_2$ when present.
In the coordinates of Section~\ref{sec:cubic}
the family area at unit dilation is $S_j=W_j\|n_j\|$. Thus an exact
matrix $G$ maps raw count errors to area errors $\delta S$.
In model M1 the site counts are exact and each shell
count has an independent error of standard deviation $\sigma$; in M2 the site counts have
such errors too. To make the dependence on the design explicit,
write $u_{jt}$ for the entries of $M_T^{-1}$ and put $u_{j0}=0$
if the site row is absent. Write $b_j=\|n_j\|\covol(L)$.
Then the squared
standard deviation divided by $\sigma^2$ is
\[
 b_j^2\left\{
 \frac32\sum_{t>0}u_{jt}^2+
 \mathbf1_{\rm M2}
 \left\|u_{j0} C+\left(\sum_{t>0}|V_t|u_{jt}\right)\mathbf d\right\|_2^2
 \right\}.
\]
Indeed each positive shell has its own independent count errors,
whereas all deficits use the same site counts. The latter
coefficients must be added before squaring.

This expression measures amplification under the stipulated count
model. For errors bounded individually by one, the sharp bound is
the row $\ell^1$ norm, attained by matching signs. Under M1 it is
$2b_j\sum_{t>0}|u_{jt}|$.
For $c_2$ alone the sharp multiplier of a uniform absolute site error
bound is $\|C\|_1=4+3/(H(H+2))$. For comparison, fitting an
unrestricted cubic through $N(H),\ldots,N(H+3)$ gives by Newton
interpolation
\[
 C_{\rm cubic}=(\mathbf d,0)-\tfrac{H+1}{2}(-1,3,-3,1),\qquad
 \|C_{\rm cubic}\|_1=4H+6 .
\]
Each sampled site count grows like $H^3$ for a fixed base polytope.
Thus if each raw count can err by a fraction $\eta$ of its value,
matching the signs gives worst-case errors in $c_2$ of order
$\eta H^3$ for \eqref{eq:site-three} and $\eta H^4$ for the
unrestricted fit. The three-point deficit estimate also has
worst-case error of order $\eta H^3$ for a fixed nonempty shell,
since its coefficients stay fixed and the ordered counts grow
like $H^3$.

\paragraph{Radius versus stability.}
For $J_3$ take three deficit rows under M1 and express areas in
units of the conventional cell face. If one coordinate unit is
$\rho$ cell edges ($1$ in SC, $1/2$ in BCC and FCC), the largest
family standard deviation per unit $\sigma$ is
\[
 G_{\max}=\rho^2\max_j b_j\sqrt{\tfrac32\sum_t u_{jt}^2}.
\]
Among all nonsingular triples of nonempty shells through the
indicated limit, we minimize first the last shell and then
$G_{\max}$ in the left columns, and reverse these priorities on
the right. We compare squared gains as rationals and break any
remaining ties lexicographically. Only the displayed gains are rounded.
\begin{center}
\begin{tabular}{@{}lrcrcr@{}}\toprule
& & \multicolumn{2}{c}{Minimum radius} & \multicolumn{2}{c}{Minimum gain}\\
Lattice & Limit & Shells & $G_{\max}$ & Shells & $G_{\max}$\\\midrule
SC & 30 & $ (1,2,3)$ & 1.6202 & $ (26,27,29)$ & 0.2283\\
BCC & 60 & $ (3,4,8)$ & 0.9682 & $ (27,35,43)$ & 0.2094\\
FCC & 60 & $ (2,4,6)$ & 0.8927 & $ (42,50,58)$ & 0.0788\\
\bottomrule\end{tabular}
\end{center}
Larger shells can reduce amplification at fixed absolute count
noise. This comparison assumes the polynomial range for each design
and the stated raw-count error model.

\subsection{Proportional dilations}

\begin{proposition}[Three samples and a two-sample alternative]\label{prop:scales}
Fix a finite normal set, a lattice and a nonempty positive shell. Let $H$
be a positive integer in the uniform polynomial range, and write
$N(H)=|X_H|$. Then
\[
 \beta_t=\frac{B_t(3H)-2B_t(2H)+B_t(H)}{2H^2},\qquad
 c_2=\frac{2-5N(H)+4N(2H)-N(3H)}{2H^2}.
\]
Moreover there is a constant $C_t$, uniform over lattice polytopes with
these facet normals, such that if measured deficits $Y_i$ at $iH$ have
$|Y_i-B_t(iH)|\le\varepsilon$ for $i=1,2$ and $H^2>C_t+3\varepsilon$, then
\[
 \beta_t=\operatorname{nearest\ integer}
 \left(\frac{Y_2-2Y_1}{2H^2}\right).
\]
\end{proposition}

\begin{proof}
Substitute the quadratic and cubic polynomials, using $N(0)=1$.
Every shell deficit is even by pairing $v,-v$, so the consecutive
second difference shows that $\beta_t$ is integral.
By Lemma~\ref{lem:local} the constant term $\nu_t$ is a sum over local
systems of terms independent of vertex positions. Use primitive facet
rows and one generic form for the finitely many possible cones.
The number of vertices is bounded by the number of triples of normals,
so $|\nu_t|$ is uniformly bounded by some $C_t$.
Now $B_t(2H)-2B_t(H)=2H^2\beta_t-\nu_t$. The error before rounding
is at most $(C_t+3\varepsilon)/(2H^2)<1/2$.
\end{proof}

The proportional three-sample formulas give absolute coefficient errors
at most $2\varepsilon/H^2$ and $5\varepsilon/H^2$ respectively if the
respective input errors are bounded by $\varepsilon$. Thus the worst-case
order from relative raw count error is $O(\eta H)$ for fixed $P,t$.
These designs require known multiples of a common base polytope and
observations up to $3H$ for the three-sample formulas.

\subsection{An explicit two-size design}

The constant term in the deficit polynomial is the only geometric
quantity left in the rounding test. We bound it by moving the vertices
of the overlap back to dilation zero while keeping their incident edge
directions fixed. Some edges can reverse in this process, so the count
at zero has signs.

\begin{theorem}[Two-size recovery]\label{thm:twosizes}
Let $L$ be SC, BCC or FCC, and let $P$ be a lattice polytope with
facet families in $J(R)$, $R\ge2$. Let $m$ be an upper bound on the
number of allowed oriented primitive normals, for example
$(2\lfloor R\rfloor+1)^3$. Set $E=3m-6$, $U=\min\{E,26R^2+E/R\}$,
$u=\sqrt t$ and
\[
 C_t=|V_t|\left[1+2(3R^3u+2)(u+2)
 \big((u+2)E+2R^2u U\big)\right].
\]
Then $|\nu_t|\le C_t$ for every positive shell. In particular choose
any full-rank set of deficit rows with maximum index $T$. Measurements
of these deficits at $H,2H$ with absolute errors at most $\varepsilon$
determine the weights exactly if
\[
 H>\max\left\{4R^4\sqrt T,\,
        \sqrt{\max_{t\ {\rm selected}} C_t+3\varepsilon}\right\}.
\]
No site coefficient is used for this design.
\end{theorem}
\begin{proof}
Fix $v\in V_t$ and use the integral primitive normals $a_i$ of the
facets. We bound $p_v(0)$ from Theorem~\ref{thm:polynomial}.
Perturb the overlap inequalities to
\[
 a_i\cdot x\le H b_i-c_i+\delta_i,\qquad c_i=(a_i\cdot v)_+,
\]
with fixed generic rational $0<\delta_i<1$. This preserves the lattice points
at every integer $H$. For all sufficiently large $H$ the polytope is
simple with fixed vertex bases and tangent cones. Indeed the slacks
are affine in $H$, and generic perturbations exclude identically
vanishing slacks outside each basis. Its vertices have the form
$Hp_I+y_I$ with $p_I\in L$ as in Theorem~\ref{thm:polynomial} and
$y_I=A_I^{-1}(\delta_I-c_I)$. Choose the perturbations so small that
every $y_I$ is within $1/10$ of $Y_I=-A_I^{-1}c_I$ and no four
shifted planes at $H=0$ meet. We retain the face incidences of the
large polytope throughout.

\paragraph{Signed counts at zero.}
Choose a linear form $\xi$ nonzero on every edge direction. At each
vertex translate the tangent cone to $y_I$. Reverse every generating
ray with positive $\xi$ and require a strictly positive coefficient
on each reversed ray, leaving the other coefficients nonnegative.
Give the resulting cone sign $(-1)^k$ for $k$ reversals.
Write $S(x)$ for the sum of these signed indicators.
For each facet or edge use the same rule within its shifted affine
span, using only the original rays belonging to that face.

Across a shifted facet plane, in the direction of its original
interior half-space, the jump of $S$ is the corresponding facet sum
away from other planes. At each incident vertex exactly one generator
is transverse. If unchanged it enters, and if reversed it leaves with
an extra minus sign. The same proof applies to the jump across a
shifted edge line inside a facet. On an edge the two original rays
are opposite, so the signed sum vanishes outside the segment joining
its shifted endpoints and has magnitude at most one away from them.
It follows successively in dimensions two and three that the sums
vanish outside a sufficiently large ball off the supporting planes.
All jumps vanish there, the exterior is connected, and the sums
vanish in the direction of increasing $\xi$.

No lattice point lies on a shifted plane. We have
\[
 p_v(0)=\sum_{x\in L} S(x).
\]
In fact, for $z=e^{\tau\xi}$ with $\tau>0$ the reversed cones give
absolutely convergent expansions of the rational vertex terms at
$y_I$. To see this, take lattice generators $g$ on the original rays
and sum over the translated fundamental parallelepiped with coefficients
in $[0,1)$. On a reversed ray expand
$(1-z^g)^{-1}=-\sum_{j\ge1}z^{-jg}$, producing exactly the open
condition above. The total is a finite sum by compact support.
Its value at $\tau=0$ is the constant in $H$ of the Brion calculation
for $Hp_I+y_I$, since the monomials $z^{Hp_I}$ contribute only their
constant terms in $H$. The perturbed and original count polynomials
coincide by agreement at all large integers.

\paragraph{Counting the possible contributions.}
On each shifted facet plane choose $h_i$ within $1/10$ of $0$ if
$a_i\cdot v\le0$, and within $1/10$ of $-v$ otherwise. This is possible
for sufficiently small perturbations. For each incident edge $e$ write
$y,y'$ for its shifted endpoints. Then
\[
 |S(x)|\le \sum_{i,e\subset i}
 \mathbf1_{\operatorname{conv}\{0,h_i,y,y'\}}(x)
 \qquad(x\in L).
\]
Indeed, follow the ray from $0$ through a generic $x$ out to infinity
and sum the absolute jumps beyond $x$. At each crossing point on
facet plane $i$, repeat the argument in that plane on the ray from
$h_i$ through the crossing point. An edge contributes only on its
shifted segment. The two rays can be taken generic simultaneously
since each shifted plane misses $0$ and radial projection to it is
locally open at a transverse crossing. Thus the crossing point lies in the triangle with
that segment and $h_i$, giving the indicated tetrahedron. The argument
extends to every $x$ off the planes by local constancy and closedness
of the finitely many tetrahedra.

Let $a,b$ be the two incident normals of $e$, $w=a\times b$, and
$Y,Y'$ the unperturbed endpoints. Since
$A_I(Y+v/2)=-|A_Iv|/2$ componentwise, the cross-product formula
for the inverse gives $\|Y+v/2\|\le3R^3u/2$, and likewise for $Y'$.
Consequently the four unperturbed points have diameter at most
$3R^3u$. Take the first axis parallel to $w$. The projections of
$Y,Y'$ onto $w^\perp$ coincide. Take the second axis along this
common projection, arbitrarily if zero. The third width is at most
$u$. The second width is at most $\max\{u,2R^2u/\|w\|\}$, since both
$\|Y\times w\|$ and $\|(Y+v)\times w\|$ are at most $2R^2u$ by
the vector triple product. Unless $a\cdot v$ and $b\cdot v$ have
opposite strict signs, the line through the endpoints defined by
the two planes contains $0$ or $-v$, so this width is at most $u$.
Unit cubes about the lattice points have disjoint interiors and
fit in the unperturbed box enlarged by one on each side, since
$1/10+\sqrt3/2<1$.

There are at most $E$ edges by Euler's formula for a simple
three-polytope. Call an edge mixed if the two signs are strictly
opposite. We have
\[
 \sum_{e\ {\rm mixed}}\frac1{\|w_e\|}\le U .
\]
Indeed the interior of the positive span of the two normals in
their plane meets $v^\perp$ in a ray. This ray determines the exposed
edge of the large polytope, so distinct mixed edges give distinct rays.
Each unoriented primitive direction parallel to $w_e$ therefore occurs
at most twice, once for each ray of $w_e^\perp\cap v^\perp$.
For primitive vectors of length at most $R$ the sum is bounded by
counting both signs and grouping by maximum coordinate magnitude,
giving $\sum_{k\le R}(24k^2+2)/k\le26R^2$. Longer vectors cost
at most $E/R$ in total, and the trivial bound is $E$.

Multiplying the three padded widths, summing over edges and counting
each twice bounds $|p_v(0)|$ by the second term inside the brackets
in $C_t$. Since $\nu_t=\sum_{v\in V_t}(1-p_v(0))$, this proves the
bound. The dilation condition now follows from the determinant
estimate of Corollary~\ref{cor:design} and Proposition~\ref{prop:scales}.
\end{proof}

\paragraph{Which errors enter the threshold?}
The tolerance in Theorem~\ref{thm:twosizes} applies to the deficits
themselves. If the site count $N=|X_H|$ and each ordered pair count instead
have absolute error at most $e$ at each size, then
\[
 |\delta B_t|\le |V_t|\,|\delta N|+|\delta A_t|
 \le (|V_t|+1)e .
\]
Opposite signs attain the bound for a given shell. Thus one may
use $\varepsilon=e\max_{t\ {\rm selected}}(|V_t|+1)$ for raw counts.

Taking $m=(2\lfloor R\rfloor+1)^3$ gives
$C_t=O(|V_t|R^7t^{3/2})$. We have $|V_t|\le t^{1/2+o(1)}$.
Indeed, fix the last coordinate and count pairs with $x^2+y^2=n\le t$.
For $n>0$ divide by their gcd, leaving a primitive pair of squared norm
$b$. For $b>1$ the first coordinate is a unit modulo $b$, and the
slope modulo $b$ is a square root of $-1$. Two pairs with the same
slope have determinant divisible by $b$ and of magnitude at most $b$,
so are parallel or perpendicular. Thus each slope costs at most four
pairs, and the number of slopes is $t^{o(1)}$ as in
Lemma~\ref{lem:localmoment}. The cases $n=0$ and $b=1$ are immediate.
There are at most $t^{o(1)}$ gcd choices for $n>0$, by the divisor
bound obtained from $a+1\le p^{\delta a}$ for every $a\ge1$ outside
finitely many primes, with a constant per exceptional prime for any
fixed $\delta>0$. With fixed absolute error,
$H=O_\eta(R^{21/2+\eta})$ suffices for every $\eta>0$ by
Theorem~\ref{thm:cutoff}. This uses a basis of deficit rows alone,
so it can require one more positive shell than Corollary~\ref{cor:design}.

\section{What one crystal determines}\label{sec:single}
With a single crystal $Q$ there is no second difference to take.
Instead we count the sites on lines parallel to a displacement.
The discrepancy from the area term is governed by the perimeter
of a projected polygon and the number of short chords. We then
construct a pair of crystals to test whether a more general
estimator could improve the order of this bound.

\subsection{The contribution of short chords}

For a primitive $w\in L$ let $\pi_w$ be the orthogonal projection onto $w^\perp$ and
$\Lambda_w=\pi_w(L)$, a plane lattice of covolume $\covol(L)/\|w\|$. The \emph{shadow}
$\pi_w(Q)$ is a lattice polygon of $\Lambda_w$, because the vertices of $Q$ lie in $L$. Let
$b_w(Q)=|\partial\pi_w(Q)\cap\Lambda_w|$ be its lattice perimeter, and for $m\ge1$ let
$S_{w,m}(Q)$ be the number of $y\in\pi_w(Q)\cap\Lambda_w$ whose chord $Q\cap\pi_w^{-1}(y)$ is
shorter than $m\|w\|$. Write $\lambda_v(Q)=\covol(L)^{-1}\sum_F\area(F)(u_F\cdot v)_+$ as in
Theorem~\ref{thm:leading}.

\begin{theorem}[One crystal]\label{thm:single}
Let $Q$ be a full-dimensional lattice polytope (so that its shadows are lattice polygons
with nonempty interior and Pick's theorem applies), $w\in L$ primitive,
$m$ a positive integer and $v=mw$. Then
\[
m\Bigl(\frac{b_w(Q)}2+1-S_{w,m}(Q)\Bigr)\ \le\ D_v(Q\cap L)-\lambda_v(Q)\ \le\
m\Bigl(\frac{b_w(Q)}2+1\Bigr).
\]
For $m=1$ equality holds on the right if and only if every lattice line parallel to $w$
that meets $Q$ contains a lattice point of $Q$. Moreover
\[
S_{w,m}(Q)\le\frac{8\varepsilon\,p_w(Q)+4\pi\varepsilon^2}{\pi r_w^2},\qquad
\varepsilon=m\|w\|\frac{\operatorname{diam}\pi_w(Q)}{c_w(Q)}+\frac{r_w}2,
\]
where $p_w(Q)$ is the Euclidean perimeter of the shadow, $c_w(Q)$ the longest chord of $Q$
parallel to $w$, and $r_w$ the minimum distance of $\Lambda_w$.
\end{theorem}

\begin{proof}
By Cauchy's formula (Remark~\ref{rem:forms}),
\[
\lambda_w(Q)=\|w\|\area(\pi_wQ)/\covol(L)=\area(\pi_wQ)/\covol(\Lambda_w),
\]
since $L\cap\R w=\Z w$ gives $\covol(L)=\|w\|\covol(\Lambda_w)$.
Also $\lambda_v=m\lambda_w$. For every $y\in\pi_wQ\cap\Lambda_w$
let $n_y$ count the points of $X=Q\cap L$ on $\pi_w^{-1}(y)$.
Include lines meeting $Q$ even when $n_y=0$. The sites on each
line are consecutive, so precisely $\min(m,n_y)=m-(m-n_y)_+$
lack a forward neighbour at displacement $v$. Pick's theorem
counts $\lambda_w+b_w/2+1$ projected points. Thus
\begin{equation}\label{eq:chord-loss}
 D_v(X)-\lambda_v(Q)=m\Bigl(\frac{b_w(Q)}2+1\Bigr)
 -\sum_{y\in\pi_wQ\cap\Lambda_w}(m-n_y)_+ .
\end{equation}
A chord of length at least $m\|w\|$ contains at least $m$ sites.
Each shorter chord costs at most $m$, so the sum lies between
zero and $mS_{w,m}(Q)$. For $m=1$ it counts exactly the empty
lines, proving the equality criterion.

For the bound on $S$, the chord length $c(y)$ is a concave function on $\pi_wQ$. Let $y^*$
attain $c_w(Q)$. If $c_w(Q)<m\|w\|$ the strip of width
$m\|w\|\operatorname{diam}(\pi_wQ)/c_w(Q)$ covers the entire shadow.
Otherwise, for $y$ with $c(y)<m\|w\|$, extend the ray from $y^*$ through $y$ to the
boundary point $z$; concavity on $[y^*,z]$ gives $c(y)\ge c_w(Q)|y-z|/|y^*-z|$, so
$\operatorname{dist}(y,\partial\pi_wQ)\le|y-z|<m\|w\|\operatorname{diam}(\pi_wQ)/c_w(Q)$.
Disks of radius $r_w/2$ about the points of $\Lambda_w$ have disjoint interiors, and those about such
points lie in the $\varepsilon$-neighbourhood of $\partial\pi_wQ$, whose area is at most
$2\varepsilon p_w+\pi\varepsilon^2$ for a convex polygon (outer and inner parallel bodies).
\end{proof}

For the dilates $Q=HP$, $b_w(HP)=Hb_w(P)$, $p_w$ is linear in $H$ and $\varepsilon$ does not
depend on $H$; so the edge term is $\frac H2\sum_vm_vb_{w_v}(P)+O(1)$ up to the short-chord
correction, which is at most linear in $H$ with the explicit constant above. The upper
bound is attained: for the octahedron $|x_1|+|x_2|+|x_3|\le H$ and shell $1$ the shadow is a
square of lattice perimeter $4H$ and $B_1=12H^2+(12H+6)$, the second term being exactly
$\sum_{v\in V_1}(b_v/2+1)$.

\begin{corollary}[Areas from one crystal]\label{cor:single}
Let $Q$ be a full-dimensional lattice polytope with facet normals in $J$, let $T$ consist of $|J|$ sufficient shells with matrix $M_T$, and put
$\widehat W=\covol(L)M_T^{-1}(B_t(Q))_{t\in T}$. Then
\[
\bigl|\widehat W_j-W_j(Q)\bigr|\le\covol(L)\sum_{t\in T}\bigl|(M_T^{-1})_{jt}\bigr|\,
\sum_{v\in V_t}m_v\Bigl(\frac{b_{w_v}(Q)}2+1+S_{w_v,m_v}(Q)\Bigr),
\]
with $v=m_vw_v$, $w_v$ primitive. For $Q=HP$ the right side is $O(H)$ while $W(HP)=H^2W(P)$, so
the estimator $\widehat W$ determines the family weights to relative accuracy $O(1/H)$ with
the explicit constant of Theorem~\ref{thm:single}, and for $\widehat W$ this order cannot be
improved in general. Relative error here uses a norm of the weight
vector, avoiding division by an absent family weight.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:single} to each $v\in V_t$, sum, and apply $M_T^{-1}$ to
\eqref{eq:linear}. Sharpness for $\widehat W$ follows from the octahedron, whose deficit
exceeds its leading term by $12H+6$.
\end{proof}

\subsection{Sharp error over a class of single crystals}

The dimensions below come from the witness. Its largest cut depth
is at most $320n$, so a side of $700n$ leaves a central interval
$[320n,(700-320)n]$ of length $60n$ on every axis. This margin
separates the cuts and supplies a uniform inner cube for the upper
bound. The constants are convenient choices.
\begin{theorem}[One-size minimax error in SC]\label{thm:minimax}
Let $\mathcal P_n$ be the class of SC lattice polytopes with allowed
families $J_6$ satisfying
$[320n,380n]^3\subseteq Q\subseteq[0,700n]^3$, for positive integers $n$.
Observe $D_T(Q)=(|Q\cap\Z^3|,(A_t(Q))_{t\in T})$ at this one size.
If $\{1,2,3,5,6,9\}\subseteq T\subseteq\{1,\ldots,10\}$, then
\[
 \frac{72}{n}\ \le\
 \inf_{\widehat W}\ \sup_{Q\in\mathcal P_n}
 \frac{\|\widehat W(D_T(Q))-W(Q)\|_\infty}{n^2}
 \ \le\ \frac{C}{n}
\]
for a constant $C$ independent of $n$, with the infimum over all estimators.
The lower bound holds for every $T\subseteq\{1,\ldots,10\}$.
\end{theorem}
\begin{proof}
For the upper bound use the six indicated rows of Table~\ref{tab:recovery}.
The inner cube gives a longest chord of length at least $60n$ in every
direction. The outer cube bounds every shadow diameter and perimeter by
$O(n)$ (perimeter is monotone under convex inclusion). The lattice perimeter
is at most the Euclidean perimeter divided by the minimum lattice spacing.
Thus the strip width in Theorem~\ref{thm:single} is uniformly bounded,
and Corollary~\ref{cor:single} bounds the absolute error by $O(n)$.

For the lower bound take two cubes of side $700n$ and cut each of the
eight corners once. Use distances from that corner as inward coordinates.
Each row gives a family and the depths $an+b$ and $a'n+b$ at the same
corner. Use the displayed family representative in the inward frame.
Here $\Delta$ is first minus second and the family order is that of $J_6$.
\[
\begin{array}{c|rrr}
\text{family}&a&a'&b\\ \hline
111 & 112 & 80 & -8\\
111 & 152 & 32 & 0\\
111 & 224 & 280 & -6\\
211 & 16 & 208 & -8\\
211 & 16 & 128 & 4\\
211 & 320 & 208 & -8\\
221 & 170 & 74 & -20\\
221 & 74 & 170 & -16\\
\end{array}
\qquad \Delta W=n(-144,0,80,0,96,-96).
\]
The cuts have integral intercepts on all coordinate axes and depths
between $8n$ and $320n$. They are disjoint and leave the inner cube
intact. The weight difference follows by Lemma~\ref{lem:cuts}.

We prove equality of the counts by summing the contributions
of the eight corners.
For a positive normal $a$ let $F_a(m)$ count nonnegative integer triples
$y$ with $a\cdot y<m$. Its generating series in $m$ is
$z/((1-z)\prod_i(1-z^{a_i}))$ by summing geometric series.
For the three normals used here its coefficients are polynomials of degree
at most three on each parity class, by partial fractions at $1,-1$.
For a local displacement $v$ a pair in the uncut cube has endpoints
$y+(-v)_+$ and $y+v_+$ with $y\ge0$. The cut of depth $k$ removes
\[
 F_a(k-d),\qquad d=\min\{a\cdot(-v)_+,a\cdot v_+\}
\]
such pairs. Indeed the smaller of the two plane values must be below $k$.
For $\|v\|^2\le11$ the components have magnitude at most three,
$d\le8$, and $640n+3<700n$ precludes clipping by the far faces or
double removal. Reflections permute the shell, so one can sum this formula
over the same shell in each inward frame. The zero shell gives the sites.

In family order $111,211,221$, the generating
series gives, for even $m\ge0$,
\[
24(F_{111},F_{211},F_{221})(m)=
(4m^3+12m^2+8m,\ 2m^3+9m^2+10m,\ m^3+6m^2+8m).
\]
For odd $m$ add $(0,3,3m+6)$, as follows also by checking the first
four values of each parity. Substituting the depths into the even
formulas, the cubic and quadratic terms of the total site difference
cancel and the linear coefficient is $128-1664+1536=0$ after division
by $24$. Write $d_1,d_2,d_3$ for the three shifts $d$
in the order $111,211,221$. Subtract the site removals from the pair
removals at each corner. After combining corners in the common inward
frame, the difference of these corrections divided by $16n$ is
\[
 3d_1^2-11d_1+3d_2-3d_2^2+6d_3 .
\]
Here the linear coefficient for
$221$ depends on parity, but its contribution cancels because the
two $221$ depth sums coincide. The other two linear coefficients are
independent of parity, and constant terms cancel between corresponding
cuts. To sum the displayed expression over an orbit, first
place its absolute entries in the three coordinates. If one
entry has sign opposite the other two, its contribution to
$d$ is the smaller of its weighted magnitude and the sum of
the other two weighted magnitudes. Equal signs give zero.
Ignoring repeated permutations and signs of zero, the three
sums in the order $3d_1^2-11d_1,3d_2-3d_2^2,6d_3$, divided
by $12$, are
\[
\begin{array}{c|rrrrrrrr}
 &110&111&210&211&220&221&310&311\\ \hline
 111&-4&-4&-8&-13&-5&-14&-8&-13\\
 211&0&-1&-2&-5&-3&-11&-2&-9\\
 221&4&5&10&18&8&25&10&19
\end{array}
\]
Axis vectors give zero. These are all the orbits up to squared
length $11$ with at least two nonzero coordinates. The column
sums vanish except at $311$, where the sum is $-3$. Restoring
the factor $12$ and subtracting the removals gives
$\Delta A_t=0$ for $0\le t\le10$ and $\Delta A_{11}=576n$.
At the common data value any estimate is at distance at least
$\|\Delta W\|_\infty/2=72n$ from one of the two weight vectors.
\end{proof}

The pair uses four of the six permitted families and varies with $n$.
The theorem concerns a uniform class of shapes. It leaves open a model
requiring a known dilation factor of an unknown lattice base polytope.

\section{Literature comparison}\label{sec:literature}
\paragraph{Projection bodies and distances.}
For a unit vector $u$, the support function $h_{\Pi P}(u)$ of the
projection body is the area of the orthogonal projection onto
$u^\perp$. The facets facing $u$ cover that projection once up to
sets of area zero. Summing their projected areas and extending
homogeneously gives, by Theorem~\ref{thm:leading},
\[
 \covol(L)\lambda_v(P)=h_{\Pi P}(v),\qquad
 \covol(L)\beta_t(P)=\sum_{v\in V_t}h_{\Pi P}(v).
\]
Aleksandrov's projection theorem determines an origin-symmetric
convex body from its brightness in every direction \cite{gardner2006}.
Here the summation removes directional information even before one
restricts the set of radii.

Patterson exhibited noncongruent periodic arrangements with
identical vector differences \cite[pp.~195--197]{patterson1944}. Homometric finite sets have
the same multiset of these differences.
Taking lengths gives equality of the distance multisets. In one
dimension the turnpike problem asks for a point set from these
unordered distances with multiplicities \cite{skiena1990}
\cite[pp.~597--598]{lemke2003}.
Here each positive distance contributes twice its unordered
multiplicity to the ordered count. We retain only selected distances
but may repeat the measurement at different dilations.

\paragraph{Harmonic theta series.}
By pairing antipodes, the normalized response on a nonempty shell is
\[
 \frac{M_t(n)}{|V_t|\sqrt t\,\|n\|}
 =\frac1{2|V_t|}\sum_{v\in V_t}
 \left|\frac{v}{\sqrt t}\cdot\frac n{\|n\|}\right|.
\]
This is a zonal sum. Expanding the absolute cosine in spherical
harmonics leads in degree $l$ to shell sums of homogeneous harmonic
polynomials divided by $t^{l/2}$, hence to coefficients of weighted
theta series. This is the framework of the sphere and ellipsoid
equidistribution results of Duke and Duke--Schulze-Pillot
\cite{duke1988,dukePillot1990}. In particular, take nonempty
shells $t=4^a u$ with $4\nmid u$. Their directions equidistribute
as $u\to\infty$ through $u\bmod8\in\{1,2,3,5,6\}$.
Indeed Lemma~\ref{lem:reduction} reduces their directions to the SC
sphere at $u$. The three-square form represents these
$u$ primitively \cite[Section~1]{aka2015}, so the corollary on
p.~56 of \cite{dukePillot1990} applies.
Increasing $a$ alone leaves the directions unchanged.
The coordinate along a fixed unit normal has uniform density $1/2$
on $[-1,1]$ for normalized spherical area. Thus the display tends to
\[
 \frac12\cdot\frac12\int_{-1}^1 |x|\,dx=\frac14
\]
independently of the normal. The common limit has rank one. Bounds on deviations
from it alone give no lower bound for the response of every signed
combination cancelling that limit. The cutoff proof instead isolates
a nonvanishing transverse level and controls the other levels.

\paragraph{Scope of the inverse results.}
Brion's theorem and short rational generating functions
\cite{brion1988,barvinokWoods2003} supply tools for counting lattice
points. Here the vertex expansion also specifies which coefficients
of the overlap counts remain fixed under simultaneous cuts.
The general separation argument uses a classical prime-representation
result \cite{zaman2017} to distinguish marked lattice planes.
The orthant cuts belong to the geometry of coconvex sets. Schneider's
existence and uniqueness theorems \cite[Theorems~2--3]{schneider2017}
address prescription of a surface-area measure in a cone. Here the task
requires rational pairs with prescribed differences, equal volumes and
matched lower coefficients. The local polynomial construction enforces
these conditions together.

\section{Conclusions and open problems}\label{sec:open}
In the opening example, one more distance distinguishes the
crystals, while no number of additional sizes can do so. The
row-space criterion makes this distinction exact for finite
measurement lists when the allowed families include $100$.
The construction behind it matches the edge and corner terms
that could otherwise disclose a missing area.

With a free choice of distances, every finite family list admits
a finite recovery scheme. What remains hidden is the arrangement
of the facets. In Theorem~\ref{thm:shape} even all distances at
all sizes leave two centrally symmetric crystals indistinguishable,
yet one directed count separates them. This suggests two questions.
How far can we relax the assumptions on the crystals and measurements?
How much of the cost of recovery comes from counting the unknowns alone?

\subsection{Changing the geometric or experimental hypotheses}
\begin{enumerate}
\item Determine whether the exact row-space criterion extends to
dictionaries omitting $100$, and characterize infinite agreement sets
beyond the example in Remark~\ref{rem:finiteT}.
\item Determine single-size minimax rates for BCC and FCC and for growing
shell ranges. The SC witness separates at shell $11$, leaving open
whether other pairs persist beyond it.
\item Determine the sharp dependence of the constant term in
Theorem~\ref{thm:twosizes} on normal length and shell index. Bound the
effect of departures from a common base shape.
\end{enumerate}

\subsection{Is the counting bound asymptotically sharp?}
Exact equality fails in each lattice. The six-family FCC case
of Theorem~\ref{thm:recovery} already requires 22 instead of 14.
Section~\ref{subsec:small} gives all exceptions through $R=36$.
The cluster in Figure~\ref{fig:census} shows why a short initial
sample can understate the size and frequency of the delays. We conjecture that for each of SC, BCC and FCC,
with $\delta_L$ as in Theorem~\ref{thm:cutoff},
\[
 T_L(R)\sim B_L(|J(R)|)\sim
 \frac{\pi R^3}{36\zeta(3)\delta_L}\qquad(R\to\infty).
\]
Equivalently, only $o(|J(R)|)$ eligible rows should be redundant
before full rank. By Lemma~\ref{lem:normal-sum}, relations from sums
of two nonparallel normals fail by $4R^2$, well before the cubic
counting bound for large $R$. Theorem~\ref{thm:sparselists}
shows that every fixed number of families also separates
before the cubic scale. Thus any sequence of relations surviving
to that scale must involve a growing number of families.
Even the weaker full-list upper bound $R^{3+o(1)}$ remains open.

One possible approach is to combine the disjoint bases of
Corollary~\ref{cor:restricted}. Theorem~\ref{thm:mask-kernel}
identifies an obstacle. Even all small periods together can
lose almost a cubic number of independent directions if one
first truncates the denominators of the transverse levels.
The issue is how to use the high-denominator levels together.

\appendix
\section{Optimal shells for three to six families}\label{sec:low}

\begin{theorem}[Recovery and least largest shells]\label{thm:recovery}
Let $L$ be SC, BCC or FCC and let $P$ be a lattice polytope whose facet normals lie in
$J_k$, $3\le k\le6$. Take the set $T$ and the bound $H_0$ in the row of
Table~\ref{tab:recovery}.
\begin{enumerate}
\item (Deficits.) For any integer $H>H_0$ the second differences of $B_t$ at
$H,H+1,H+2$, $t\in T$, determine the family weights $W_j$ by inverting the displayed
integral matrix, whose determinant is listed.
\item (With site counts.) For the second set, the site counts at three consecutive
dilations $H,H+1,H+2$ with $H\ge1$ determine $c_2$, and together with the deficit
second differences at $H>H_0$ they determine all $W_j$.
\item (Necessity.) Every sufficient set, in either sense, contains a shell at least as
large as the largest shell of the listed set. The number of sufficient $k$-sets whose
largest shell is exactly that value is shown when it exceeds one.
\end{enumerate}
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:differences} and \eqref{eq:linear} the second differences equal
$2\covol(L)^{-1}\sum_jM_t(n_j)W_j$ for every $H>\max_tH_t$. The listed $H_0$ is
$\max_{t\in T}\max_{v\in V_t}H_{\mathcal N}(v)$ with $\mathcal N$ the union of the declared
families, so $H_0\ge H_t$ for every admissible $P$ by Theorem~\ref{thm:polynomial}. Since
$\mathcal N$ is $O_h$-invariant and $\det(gn_k,(gn_k\cdot gv)_+)_k=\pm\det(n_k,(n_k\cdot v)_+)_k$,
$H_{\mathcal N}$ is constant on each signed-permutation orbit. We maximize over
all sorted absolute representatives of every shell, including both $(3,0,0)$ and
$(2,2,1)$ at SC shell $9$. Appendix~\ref{sec:computations} derives
these maxima by reducing to cross products of a single orbit.

\paragraph{Six nested matrices.}
For each lattice, read the six indices in the $k=6$ row in
increasing order, first without and then with the site row.
In each case the four matrices in the table are the leading
principal blocks of this one matrix. Use the rows of
Table~\ref{tab:rows}, doubling the SC row of index $t$ at BCC
index $4t$ and using $g$ for row zero. To see the determinants
directly, eliminate the first column by
\[
 b_{ij}\longmapsto b_{ij}-b_{i1}b_{1j}/b_{11}\qquad (i,j>1)
\]
and repeat on the smaller block. The successive pivots are
\[
\begin{array}{c|rrrrrr|rrrrrr}
 &\multicolumn{6}{c|}{\text{deficits}}&\multicolumn{6}{c}{\text{with sites}}\\
\mathrm{SC}&1&-2&6&-2&8&-4&1&1&-2&6&-8/3&2\\
\mathrm{BCC}&4&2&-6&-4&4&-8&1&-4&4&6&-8/3&1\\
\mathrm{FCC}&4&1&12&-2&-8&-4&1&2&4&2&4&8
\end{array}
\]
The product of the first $k$ pivots is the stated nonzero
determinant. This gives (1). For (2) use \eqref{eq:site-three}
and pair the doubled site row $g$ with $2\covol(L)c_2$.

\paragraph{Why no earlier set works.}
In each prefix ending at the last chosen index the only
additional nonempty shells, apart from the exception below,
are doubles of earlier rows. They come from $1,2$ in SC,
$3,4$ in BCC and $2,4$ in FCC, by multiplying the index by
four whenever the new index lies in the prefix.
Omitting the last chosen row thus leaves rank $k-1$.
Each earlier doubled row gives two choices for the same
one-dimensional space. Multiplying these numbers of choices
gives the superscripts, except for the following case.

For FCC with six deficit rows, write the rows at $14,18,20$
in the basis of rows at $2,4,6,10,12,22$. Their coordinates
are the rows of
\[
 \left(\begin{array}{rrrrr|r}
 1&-4&5/2&1&-1/2&0\\
 2&0&1/2&1&1/2&0\\
 0&-4&0&2&0&0
 \end{array}\right).
\]
The zero last column proves necessity of shell $22$. To
count the bases containing it, choose a subset $I$ of the
three extra rows to replace a subset $J$ of the first five
basis rows. Expansion along the unchanged rows requires
precisely that the minor on $I,J$ be nonzero. Its weight is
$2^{|\{1,2\}\setminus J|}$, since shells $8,16$ may replace
$2,4$. Summing these weights for $|J|=|I|$ gives
\[
\begin{array}{c|rrrrrrrr}
 I&\varnothing&1&2&3&12&13&23&123\\ \hline
 \text{weight sum}&4&16&14&6&25&17&17&15 .
\end{array}
\]
For example, the last extra row can replace column $2$ or
$4$, of weights $2$ and $4$. The eight sums total $114$,
completing (3).
\end{proof}

\begin{table}[t]
\centering\small
\begin{tabular}{ll|lrr|lrr}
 & & \multicolumn{3}{c|}{deficits only} & \multicolumn{3}{c}{with site counts}\\
lattice & $k$ & least set & $\det$ & $H_0$ & least set & $\det$ & $H_0$\\
\hline
SC & 3 & $\{1,2,3\}$ & -12 & 12 & $\{0,1,2\}$ & -2 & 8\\
SC & 4 & $\{1,2,3,5\}$$^{(2)}$ & 24 & 52 & $\{0,1,2,3\}$ & -12 & 36\\
SC & 5 & $\{1,2,3,5,6\}$$^{(2)}$ & 192 & 84 & $\{0,1,2,3,5\}$$^{(2)}$ & 32 & 76\\
SC & 6 & $\{1,2,3,5,6,9\}$$^{(4)}$ & -768 & 243 & $\{0,1,2,3,5,6\}$$^{(2)}$ & 64 & 192\\
\hline
BCC & 3 & $\{3,4,8\}$ & -48 & 16 & $\{0,3,4\}$ & -16 & 16\\
BCC & 4 & $\{3,4,8,11\}$ & 192 & 76 & $\{0,3,4,8\}$ & -96 & 64\\
BCC & 5 & $\{3,4,8,11,19\}$$^{(4)}$ & 768 & 144 & $\{0,3,4,8,11\}$ & 256 & 112\\
BCC & 6 & $\{3,4,8,11,19,20\}$$^{(4)}$ & -6144 & 360 & $\{0,3,4,8,11,19\}$$^{(4)}$ & 256 & 351\\
\hline
FCC & 3 & $\{2,4,6\}$ & 48 & 16 & $\{0,2,4\}$ & 8 & 16\\
FCC & 4 & $\{2,4,6,10\}$$^{(2)}$ & -96 & 75 & $\{0,2,4,6\}$ & 16 & 56\\
FCC & 5 & $\{2,4,6,10,12\}$$^{(2)}$ & 768 & 120 & $\{0,2,4,6,10\}$$^{(2)}$ & 64 & 110\\
FCC & 6 & $\{2,4,6,10,12,22\}$$^{(114)}$ & -3072 & 378 & $\{0,2,4,6,10,12\}$$^{(2)}$ & 512 & 270\\
\hline
\end{tabular}
\caption{Sufficient shell sets with the least possible largest shell, the determinant of
the integral matrix (the site row is scaled to $(g_j)$), and the uniform threshold
$H_0$ of Theorem~\ref{thm:recovery}; dilations $H>H_0$ are in the polynomial range for every
admissible lattice polytope. A superscript gives the number of sufficient sets with the
same largest shell.}
\label{tab:recovery}
\end{table}

\begin{remark}
The uniform threshold can exceed the threshold of a particular
crystal by an arbitrary factor. For example, on an SC box of
integer sides $a_i$, opposite supports give
$H_*(P,v)=\max_i |v_i|/a_i$. Dilating the box drives this
quantity to zero while the uniform bound stays fixed.
\end{remark}

\section{Directions invisible to flat shells}\label{sec:invisible}
An infinite set of shell indices can still miss a fixed
combination of weights. The simplest example is visible directly
in the displacement vectors. If one coordinate vanishes, the orbit
sums in six families reduce to three functions of two variables.
The following theorem also gives a converse for the first three
families.

\begin{theorem}[Zero-coordinate shells]\label{thm:zero}
Call a shell \emph{flat} if each of its vectors has a zero coordinate.
\begin{enumerate}
\item For every shell of SC, BCC or FCC,
$\delta_t:=3M_t(n_{100})-3M_t(n_{110})+M_t(n_{111})\ge0$, with equality if and only if the
shell is flat.
\item For $v=(a,b,0)$ with $a\ge b\ge0$ and each of the six families,
$\Phi_n(v)/4=\alpha_na+\beta_nb+\gamma_n\max(a,2b)$ with
$(\alpha,\beta,\gamma)=(2,2,0),(4,2,0),(6,0,0),(5,3,1),(6,0,2),(8,0,2)$ for
$100,110,111,210,211,221$. Hence the rows of all flat shells span a space of dimension
at most three.
\item The rows of all flat shells annihilate $(3,-3,1)$ on $J_3$, and on $J_6$ the space
of Table~\ref{tab:kernels}. With the site row added the invisible space on $J_6$ is
two-dimensional in each lattice, also listed there.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) By Lemma~\ref{lem:reduction} it suffices to treat simple-cubic shells and their doubles.
Let $v$ have sorted absolute values $a\ge b\ge c\ge0$. By Lemma~\ref{lem:orbit},
$\Phi_{100}(v)=8(a+b+c)$, $\Phi_{110}(v)=8(2a+b)$ and
$\Phi_{111}(v)=12\max(a+b+c,2a)$, so
\[
3\Phi_{100}-3\Phi_{110}+\Phi_{111}=
\begin{cases}24c,& a\ge b+c,\\ 12(b+3c-a),& a<b+c.\end{cases}
\]
Both expressions are nonnegative. The first vanishes exactly when $c=0$; in the second
case $c>0$ (otherwise $a<b$), so $b+3c-a>b+c-a>0$. Summing over $V_t$ and dividing by
$48$ gives the claim.

(2) For $c=0$, $\Phi_n(v)=4\sum_{i\ne k}\max(a n_i',b n_k')$ over ordered pairs of
distinct positions of the entries $n'$ of $n$, because the maximum in Lemma~\ref{lem:orbit}
is attained by the second term when one product vanishes. Each maximum is one of
$0,a,b,2a,2b,\max(a,2b)$, giving the listed coefficients.

(3) By (2) and Lemma~\ref{lem:orbit}, the row of a flat shell is
$\frac1{12}\sum_{v\in V_t}(a_v\alpha+b_v\beta+m_v\gamma)$, where $(a_v,b_v,0)$ are the sorted
absolute values and $m_v=\max(a_v,2b_v)$; so it lies in the span of the three vectors
$\alpha,\beta,\gamma\in\R^{J}$ and is orthogonal to the kernel $K_J$ of the matrix with these
rows. On $J_3$, $\gamma=0$ and $K_{J_3}$ is spanned by $(3,-3,1)$.
For the reverse inclusion use the three flat shells with SC indices
$1,2,5$. Their sole sorted representatives are $(1,0,0),(1,1,0)$
and $(2,1,0)$. Apart from nonzero factors, their coefficients
in the order $\alpha,\beta,\gamma$ form the matrix
\[
 \begin{pmatrix}1&0&1\\1&1&2\\2&1&2\end{pmatrix}
 \quad\text{of determinant }-1.
\]
At indices $4,8,20$ the same rows occur doubled in all three
lattices. Thus the whole class has kernel $K_J$.
On $J_6$ the columns $100,110,210$ of the coefficient matrix
are independent. Solving for these three coordinates gives the
first basis in Table~\ref{tab:kernels}. The site row on that basis
is $(1,2,2)$ in SC, $(-2,2,0)$ in BCC and $(2,2,2)$ in FCC.
Its kernel gives the corresponding second basis.
\end{proof}

\begin{table}[t]
\centering\small\setlength{\tabcolsep}{2pt}
\begin{tabular}{lll}
lattice & deficits only & with site counts\\
\hline
SC & $(3,-3,1,0,0,0), (4,-1,0,-2,1,0), (5,-2,0,-2,0,1)$ & $(2,-5,2,2,-1,0), (1,-4,2,2,0,-1)$\\
BCC & $(3,-3,1,0,0,0), (4,-1,0,-2,1,0), (5,-2,0,-2,0,1)$ & $(7,-4,1,-2,1,0), (5,-2,0,-2,0,1)$\\
FCC & $(3,-3,1,0,0,0), (4,-1,0,-2,1,0), (5,-2,0,-2,0,1)$ & $(1,2,-1,-2,1,0), (2,1,-1,-2,0,1)$\\
\end{tabular}
\caption{Bases of the area combinations $(W_{100},\dots,W_{221})$ annihilated by every
flat shell (deficits only) and, in addition, by the site coefficient $c_2$, for the six
families.}
\label{tab:kernels}
\end{table}

\begin{remark}[Nothing else is invisible]
By Theorem~\ref{thm:angular}, for each of the three lattices and each finite list some finite
shell set has full rank. So every nonzero combination of family weights is seen by some
shell, and at leading order the only area data invisible to all radial shells together
are redistributions of area among the facets of one family
(Section~\ref{sec:cubic}). Invisibility is a property of restricted classes of shells,
such as the flat class studied here.
\end{remark}

In particular, the infinitely many flat shells $t=1,2,4,5,8,10,13,16,\ldots$ of SC never
recover three families from deficits alone, and the FCC shells $2,4,8,10$ are all flat:
a sufficient FCC set restricted to $t\le10$ needs shell $6$ or the site count. For six families, every
sufficient set contains a shell with a vector all of whose coordinates are nonzero.

\section{Explicit ambiguity pairs}\label{sec:pairs}
\subsection{Agreement of surface terms and agreement of counts}
A singular response matrix is an algebraic statement. To make it geometric we exhibit
pairs of lattice crystals that the measurements cannot distinguish.

\begin{definition}
Let $\mathcal R$ be a set of rows (response rows $M_t$, and possibly the site row). Two
lattice polytopes $P,P'$ with facet normals in $J$ form a \emph{leading-order ambiguity}
for $\mathcal R$ if $\vol(P)=\vol(P')$, $r\cdot W(P)=r\cdot W(P')$ for every
$r\in\mathcal R$, and $W(P)\ne W(P')$.
\end{definition}

By \eqref{eq:linear}, Theorem~\ref{thm:polynomial} and Proposition~\ref{prop:site}, an ambiguity for the
shells $T$ and the site row has the same volume coefficient, the same surface
coefficient $c_2$ and the same $\beta_t$, $t\in T$. Hence the site counts and the ordered
shell counts of $X_H$ and $X'_H$ agree up to $O(H)$ at every dilation, the second
differences used in Theorem~\ref{thm:recovery} coincide exactly beyond the polynomial range, and
the family weights differ: no procedure that reads these leading coefficients can
separate the two crystals. Without the site row the same holds for the deficits, while
$c_2$ may differ.

\begin{theorem}[Flat shells and site counts]\label{thm:parallelepipeds}
In $\Z^3$ let $P$ be the lattice parallelepiped spanned by $(1,0,0)$, $(1,0,1)$, $(1,2,0)$
and $P'=UP$ with the unimodular shear $U(x,y,z)=(x-z,y+z,z)$, spanned by $(1,0,0)$,
$(0,1,1)$, $(1,2,0)$. Then $\vol P=\vol P'=2$,
\[
(W_{100},W_{110},W_{111},W_{210},W_{211},W_{221})(P)=(6,0,0,0,0,2),\qquad
W(P')=(4,2,0,0,2,0),
\]
and for every $H\ge1$: $|X_H|=|X'_H|$, $A_1(H)=A'_1(H)$, and every flat shell has the
same leading coefficient $\beta_t$ for both crystals. The scaled pair $2P,2P'$ has the
same properties in the FCC lattice: with $X_H=2HP\cap\mathrm{FCC}$ and
$X'_H=2HP'\cap\mathrm{FCC}$, for every $H\ge1$ $|X_H|=|X'_H|=(2H+1)(4H^2+2H+1)$, the nearest-neighbour counts agree,
$A_2(H)=A'_2(H)=96H^3$, and every flat FCC shell has the same $\beta_t$.
\end{theorem}

\begin{proof}
The facet normals are the primitive cross products of the generators: for $P$,
$(0,1,0)$ and $(0,0,1)$ with lattice areas $1$ and $2$, and $(2,-1,-2)$ with lattice area
$1$; for $P'$, $(0,1,-1)$, $(0,0,1)$ and $(2,-1,1)$ with lattice areas $1,2,1$. Each
facet pair contributes twice its lattice area, which gives the weights, and
$\vol P=|\det|=2$. The difference $W(P)-W(P')=(2,-2,0,0,-2,2)$ equals
$2\,(2,-5,2,2,-1,0)-2\,(1,-4,2,2,0,-1)$, which lies in the space of
Table~\ref{tab:kernels} for SC and is annihilated by the FCC site row $(1,1,2,1,1,1)$; by
Theorem~\ref{thm:zero} every flat shell has equal $\beta_t$. Since $U$ is unimodular, $X'_H=UX_H$
and the site counts agree. For shell $1$, the shear fixes the
first two coordinate vectors and transports the third back to
$(1,-1,1)$. Write $M$ for the generator matrix of $P$. In
coordinates $x=Mt$ the SC lattice has $t_2\in\Z$, with $t_1,t_3$
either both integral or both half-odd-integral. The two
displacements in these coordinates are $(-1,1,0)$ and
$(1/2,1,-1/2)$. In the first case the two classes contribute
$H(H+1)$ and $(H-1)H$ choices of $(t_1,t_3)$ in the overlap
of the boxes. In the second they contribute $H^2$ each.
There are $H$ choices of $t_2$ in either case. Thus both
overlaps contain $2H^3$ sites, proving equality for shell $1$.

\emph{FCC.} The vertices of $2P,2P'$ lie in $2\Z^3\subset\mathrm{FCC}$. The shear $U$
preserves $x_1+x_2+x_3$, so it maps FCC onto itself and $X'_H=UX_H$; hence the site counts
agree. The flat shells are covered by the kernel computation above. For the shell $t=2$,
$UX_H\cap(UX_H-v)=U(X_H\cap(X_H-U^{-1}v))$ gives $A'_2(H)=\sum_{v\in V_2}N_{U^{-1}v}(H)$,
with $N$ computed for $X_H$. The sets $V_2$ and $U^{-1}V_2$ share
$(\pm1,\pm1,0)$, $\pm(0,1,-1)$ and $\pm(1,0,1)$; the rest are $\pm(1,0,-1)$, $\pm(0,1,1)$ in
$V_2$ and $\pm(2,-1,1)$, $\pm(1,-2,1)$ in $U^{-1}V_2$. Since $N_v=N_{-v}$, it suffices to
show $N_v(H)=2H(4H^2-2H)$ for $v=(1,0,-1),(0,1,1),(2,-1,1),(1,-2,1)$. Write $x=Mt$ with
$M$ the matrix of the generators of $P$, so $x=(t_1+t_2+t_3,\,2t_3,\,t_2)$ and
$2HP=M[0,2H]^3$. Then $x\in\mathrm{FCC}$ if and only if $t_2\in\Z$ and
$(t_1,t_3)=(p-y/2,\,y/2)$ with $p,y\in\Z$, $p\equiv y\pmod2$, because
$x_1+x_2+x_3=t_1+3t_3+2t_2$. With $w=M^{-1}v$, the set $X_H\cap(X_H-v)$ is the set of these
points with $t_i\in[\max(0,-w_i),\,2H-\max(0,w_i)]$. The four vectors have
$w=(2,-1,0)$, $(-\tfrac32,1,\tfrac12)$, $(\tfrac32,1,-\tfrac12)$, $(1,1,-1)$, so the $t_2$-range
always contains $2H$ integers, and the number of admissible $(p,y)$ is $4H^2-2H$ in each
case. For $w=(2,\cdot,0)$, for example, $t_1\in[0,2H-2]$ and $y\in[0,4H]$; for $y=2k$ the
even $p\in[k,k+2H-2]$ number $H$ or $H-1$ as $k$ is even or odd, and for $y=2k+1$ the odd
$p\in[k+1,k+2H-2]$ number $H-1$; the total is $(H+1)H+H(H-1)+2H(H-1)=4H^2-2H$. For
$w=(1,\cdot,-1)$, $t_1\in[0,2H-1]$ and $y\in[2,4H]$: $y=2k$ ($1\le k\le2H$) gives $H$ even
$p$, and $y=2k+1$ ($1\le k\le2H-1$) gives $H$ or $H-1$ odd $p\in[k+1,k+2H-1]$ as $k$ is even
or odd; the total is $2H^2+(H-1)H+H(H-1)$. For $w=(\tfrac32,\cdot,-\tfrac12)$,
$t_1\in[0,2H-\tfrac32]$ and $y\in[1,4H]$: $y=2k$ ($1\le k\le2H$) gives $H$ or $H-1$ even
$p\in[k,k+2H-2]$, and $y=2k+1$ ($0\le k\le2H-1$) gives $H$ or $H-1$ odd $p\in[k+1,k+2H-1]$,
as $k$ is even or odd; the total is $2(2H^2-H)$. For $v=(0,1,1)$ use $-v$, whose
$(w_1,w_3)=(\tfrac32,-\tfrac12)$ is the previous case. The same
count for the shared vectors can be written with
$t_1,t_3\in r+2\Z$ for $r=0,1/2,1,3/2$. In the full box this gives
$(H+1)^2+3H^2$ choices for the two coordinates. In the overlaps
the four displacements $(1,1,0),(1,-1,0),(0,1,-1),(1,0,1)$
give, respectively,
\[
 4H^2(2H+1),\quad (4H^2-2H)(2H+1),\quad
 8H^3,\quad 2H(4H^2+2H+1).
\]
Adding the two remaining overlaps and doubling for opposite
displacements gives $A_2(H)=96H^3$.
\end{proof}

\subsection{Pairs agreeing on several shells}

A change of coordinates reduces an overlap of parallelepipeds
to three interval counts on each coset of a lattice. This
leads to a criterion for agreement valid down to the first
dilation. We develop it in the proof and explain afterwards
why the cancellation identities used there are complete.

\begin{theorem}[Exact ambiguities on several shells]\label{thm:exact}
For each row of Table~\ref{tab:exact}, the two lattice parallelepipeds have vertices in the
stated lattice, equal
volume and different family weights, and for every dilation $H\ge1$ they have the same
site count and the same ordered pair counts $A_t(H)$ at every listed shell $t$.
\end{theorem}

\begin{proof}
Let $G$ have the three generators as columns. Membership in
$L$ follows from the coordinate parities. The volume is
$|\det G|$, and each pair of opposite faces contributes twice
the gcd of the coordinates of the corresponding cross product
to the family of its primitive part. These formulas give the
two weight vectors in each row of \cref{tab:exact} and the common
index $D=|\det G|/\covol(L)$ in Table~\ref{tab:cancel}.

\paragraph{Counting intervals.}
In generator coordinates the crystal lies in $[0,H]^3$.
Choose the representatives
\[
 \mathcal R=G^{-1}L\cap[0,1)^3,\qquad |\mathcal R|=D.
\]
For a displacement $v$ write $w=G^{-1}v$. In a class
$r+\Z^3$, both endpoints lie in the box exactly when
$(-w_s)_+\le r_s+z_s\le H-(w_s)_+$ for $s=1,2,3$.
Consequently
\[
 N_v(H)=\sum_{r\in\mathcal R}\prod_{s=1}^3 X_{\ell_s},
 \qquad X_i=(H+1-i)_+,\qquad
 \ell_s=\lceil r_s+(w_s)_+\rceil+
         \lceil(-w_s)_+-r_s\rceil .
\]
This also gives the site count at $v=0$. The only changes
in feasibility of a continuous box vertex are at $H=|w_s|$,
since the only unused inequality in coordinate $s$ is the
opposite support. Hence the column $h$ is obtained by rounding
up the largest $\|G^{-1}v\|_\infty$ over the two boxes and the
listed displacements.

\paragraph{Cancelling adjacent terms.}
Sort the three losses as $i\ge j\ge k$. Their product of
interval counts is
\[
 X_i^3+(2i-j-k)X_i^2+(i-j)(i-k)X_i.
\]
Indeed, if $X_i>0$ the two smaller losses add $i-j$ and
$i-k$ to the first length, and otherwise both expressions vanish.
For integers $A,B$ put $F(x)=x(x-1)(Ax+B)$. The identity
\[
 \mathcal D_i(A,B):=F(X_i)-F(X_{i+1}+1)=0
\]
holds at every integer dilation. For $X_i>0$ the arguments
agree, while at the endpoint $F(0)=F(1)=0$.

Table~\ref{tab:cancel} gives the expansion of the first
box's count minus the second's as a sum of these identities,
taking one of $v,-v$ for each nonzero displacement.
To obtain the entries, take fractional parts of integer
combinations of the columns of $G^{-1}B_L$, where the columns of
$B_L$ are a basis of $L$. Coefficients from $0$ to $D-1$ suffice
since the quotient $G^{-1}L/\Z^3$ has order $D$. Keep each
representative just once.
One can use the standard basis in SC, $(2,0,0),(0,2,0),(1,1,1)$
in BCC and $(1,1,0),(0,1,1),(0,0,2)$ in FCC.
For each shell take one vector of each opposite pair, or
just the zero vector for the site count. For each such vector
and each residue add the triples
$(1,2i-j-k,(i-j)(i-k))$ at index $i$ with the respective signs
of the two boxes. Starting at the smallest index, each nonzero
triple has the form
\[
 (A,B-A,-B).
\]
Strike it out and add $(A,2A+B,A+B)$ at the next index.
This subtracts precisely $\mathcal D_i(A,B)$.
All remaining triples vanish, including those for $v=0$.

For example, in row nine the two residue sets are both
$\{0,(0,0,1/2)\}$. For the three positive coordinate
displacements of length two the losses, written in decreasing
order, are
\[
\begin{array}{c|ccc}
 &2e_1&2e_2&2e_3\\ \hline
 P&110,210&110,111&100,110\\
 P'&110,110&110,110&110,111
\end{array}
\]
up to the choice of order within each cell. The difference is
$X_1 X_0^2-2X_1^2 X_0+X_2 X_1 X_0=\mathcal D_1(-1,-1)$.
Thus even at small sizes the counts agree.
\end{proof}

\paragraph{Why the adjacent identities suffice.}
More generally, any two lattice parallelepipeds give a
difference of the form $\sum_{i=0}^m P_i(X_i)$ on a fixed
shell, where each $P_i$ has degree at most three and vanishes
at zero. This sum vanishes at every integer $H\ge0$ if and
only if it is a linear combination of the adjacent identities
above. Indeed, after eliminating the terms of index less than
$i$, set $H=i$. All higher terms vanish and $X_i=1$, so
$P_i(1)=0$. Hence $P_i(x)=x(x-1)(Ax+B)$, and subtraction of
$\mathcal D_i(A,B)$ eliminates this term without changing
any earlier index. At the last index the remaining polynomial
vanishes at all positive integers and is identically zero.
This proves necessity, and sufficiency follows from the
identity itself. Including $H=0$ costs nothing, since every
crystal then consists of one site.

\begin{table}[t]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rllllr@{}}\toprule
Row & Lattice & Generators & Weights & Shells & $h$\\\midrule
1 & SC & $(0,0,3), (0,3,-3), (1,-2,1)$ & $(18,0,6,6,0,0)$ & $\{1,2,4,8,16\}$ & 4\\
 & & $(0,0,3), (0,3,-3), (1,-1,-1)$ & $(18,6,0,0,6,0)$ & & \\
\addlinespace[3pt]
2 & SC & $(0,0,2), (0,1,-2), (2,-2,2)$ & $(4,8,0,0,4,0)$ & $\{1,3,4,12,16\}$ & 4\\
 & & $(0,0,2), (1,-2,-2), (2,-2,-2)$ & $(0,12,0,4,0,0)$ & & \\
\addlinespace[3pt]
3 & SC & $(0,1,-1), (2,-2,0), (4,2,0)$ & $(24,0,4,0,0,4)$ & $\{1,4,5,16,20\}$ & 4\\
 & & $(0,2,-4), (0,2,2), (1,-1,1)$ & $(24,0,0,0,8,0)$ & & \\
\addlinespace[3pt]
4 & SC & $(0,0,4), (0,1,-1), (4,0,-4)$ & $(40,0,8,0,0,0)$ & $\{1,4,6,11,16\}$ & 4\\
 & & $(0,0,4), (0,4,-4), (1,-1,1)$ & $(32,16,0,0,0,0)$ & & \\
\addlinespace[3pt]
5 & SC & $(0,0,2), (0,2,-1), (4,-2,-3)$ & $(8,0,0,8,0,8)$ & $\{1,2,3\}$ & 2\\
 & & $(1,-3,-2), (1,1,2), (2,-2,-4)$ & $(0,0,8,16,0,0)$ & & \\
\addlinespace[3pt]
6 & BCC & $(0,0,4), (2,-2,-4), (2,2,0)$ & $(0,32,16,0,0,0)$ & $\{3,4\}$ & 1\\
 & & $(1,-3,-1), (1,1,-1), (2,2,6)$ & $(0,24,0,0,16,0)$ & & \\
\addlinespace[3pt]
7 & BCC & $(0,2,-2), (0,4,4), (4,-4,4)$ & $(32,16,0,0,32,0)$ & $\{3,8\}$ & 2\\
 & & $(0,4,-4), (4,-6,2), (4,-4,4)$ & $(0,32,32,0,16,0)$ & & \\
\addlinespace[3pt]
8 & BCC & $(0,0,2), (0,2,-4), (2,-2,6)$ & $(8,8,0,0,8,0)$ & $\{3,12\}$ & 4\\
 & & $(1,-5,-3), (1,-1,-1), (2,-6,-2)$ & $(0,8,0,0,12,0)$ & & \\
\addlinespace[3pt]
9 & BCC & $(0,0,2), (0,2,-2), (2,-2,2)$ & $(8,16,0,0,0,0)$ & $\{4,16\}$ & 2\\
 & & $(1,-1,-1), (1,-1,1), (2,2,-2)$ & $(0,20,0,0,0,0)$ & & \\
\addlinespace[3pt]
10 & FCC & $(0,0,2), (2,-4,0), (5,-5,0)$ & $(20,20,0,8,0,0)$ & $\{2,8,12\}$ & 2\\
 & & $(0,2,-4), (0,5,-5), (2,-2,2)$ & $(20,20,0,0,8,0)$ & & \\
\addlinespace[3pt]
11 & FCC & $(0,0,2), (0,1,-1), (2,-2,-2)$ & $(4,8,0,0,4,0)$ & $\{4,12,16\}$ & 4\\
 & & $(0,0,2), (1,-2,-1), (2,-2,-2)$ & $(0,12,0,4,0,0)$ & & \\
\addlinespace[3pt]
12 & FCC & $(0,1,-1), (0,2,-4), (4,-2,0)$ & $(4,0,0,0,16,4)$ & $\{2,4\}$ & 4\\
 & & $(0,1,-1), (2,-6,2), (2,2,-2)$ & $(0,4,0,0,20,0)$ & & \\
\bottomrule\end{tabular}
\caption{Pairs of lattice parallelepipeds (generators listed) with identical complete
counts at the listed shells and identical site counts at every dilation; $h$ bounds the
exact critical values. Weights are ordered $100,110,111,210,211,221$.
Each pair lists $P$ above $P'$.}
\label{tab:exact}
\end{table}

\begin{table}[t]
\centering\small
\begin{tabular}{rcl}
Row & $D$ & Shell $t$ and triples $(i,A,B)$\\
\hline
1 & 9 & $ 2\colon (1,-2,0)\qquad 8\colon (2,6,4) $\\
2 & 4 & $ 3\colon (2,-2,-2)\qquad 12\colon (4,-2,-5) $\\
3 & 12 & $ 5\colon (1,2,0)\qquad 20\colon (2,-3,-2) $\\
4 & 16 & $ 6\colon (1,-1,0)\qquad 11\colon (1,4,0) $\\
5 & 16 & $ 1\colon (1,-4,-2)\qquad 2\colon (1,-2,0) $\\
6 & 8 & $ 3\colon (1,0,1)\qquad 4\colon (1,-2,-2) $\\
7 & 16 & $ 3\colon (1,4,0)\qquad 8\colon (1,0,-1) $\\
8 & 2 & $ 3\colon (1,1,1)\qquad 12\colon (2,1,2) $\\
9 & 2 & $ 4\colon (1,-1,-1)\qquad 16\colon (2,-1,-2) $\\
10 & 10 & $ 2\colon (1,2,0)\qquad 8\colon (1,1,0)\qquad 12\colon (1,1,1),(2,2,2) $\\
11 & 2 & $ 12\colon (4,-1,-2) $\\
12 & 4 & $ \varnothing $\\
\end{tabular}
\caption{Cancellation in Table~\ref{tab:exact}. For shell $t$ each
triple $(i,A,B)$ denotes $\mathcal D_i(A,B)$. An omitted shell has
zero difference already after grouping by largest loss.}
\label{tab:cancel}
\end{table}

In particular the examples give agreement on initial segments.
In SC the first three shells
$\{1,2,3\}$, in FCC the first two shells $\{2,4\}$ and in BCC the first two shells
$\{3,4\}$ are agreement sets.

Theorem~\ref{thm:exact} gives radial analogues of the homometric lattice-convex pairs of
Averkov and Langfeld \cite{averkovLangfeld2016}, holding at every dilation simultaneously
on the specified finite sets of shells. By Theorem~\ref{thm:recovery} no agreement set can
contain a set of shells that is sufficient for the families present in the pair.

In SC, shell $3$ separates the sheared pair of
Theorem~\ref{thm:parallelepipeds}. Its row has scalar product
$4$ with the weight difference. Table~\ref{tab:ambiguities} gives
further examples at the level of the surface coefficients.
Appendix~\ref{sec:computations} gives their generators and cuts
and derives the volume and area formulas.

The kind column uses Z for a zonotope given by segment generators,
P for the special case of a parallelepiped with three independent
generators, and C for a box with corner or edge cuts.

\begin{table}[t]
\centering\scriptsize
\begin{tabular}{llllrll}
kind & lattice & $k$ & data & vol & $W(P)$ & $W(P')$\\
\hline
Z & SC & 3 & flat & 16 & $(18,6,6)$ & $(24,0,8)$\\
Z & SC & 6 & flat, site & 2 & $(4,2,0,0,2,0)$ & $(6,0,0,0,0,2)$\\
Z & BCC & 3 & flat & 128 & $(72,24,24)$ & $(96,0,32)$\\
Z & BCC & 6 & flat, site & 80 & $(56,32,0,16,0,0)$ & $(96,16,0,0,0,8)$\\
Z & FCC & 3 & flat & 128 & $(72,24,24)$ & $(96,0,32)$\\
Z & FCC & 6 & flat, site & 16 & $(16,8,0,0,8,0)$ & $(24,0,0,0,0,8)$\\
Z & SC & 3 & $t<3$ & 16 & $(18,6,6)$ & $(24,0,8)$\\
Z & SC & 3 & $t<2$, site & 2 & $(4,4,2)$ & $(6,0,4)$\\
Z & SC & 4 & $t<5$ & 2 & $(2,4,0,2)$ & $(4,6,0,0)$\\
C & SC & 4 & $t<3$, site & 1107 & $(495,72,9,0)$ & $(531,0,27,18)$\\
C & SC & 5 & $t<6$ & 2710 & $(1034,30,6,30,0)$ & $(1046,36,2,18,6)$\\
C & SC & 5 & $t<5$, site & 10306/3 & $(2663/2,17,17/2,34,0)$ & $(2679/2,13,1/2,26,12)$\\
Z & SC & 6 & $t<9$ & 50 & $(44,4,0,0,0,12)$ & $(44,4,4,0,12,0)$\\
Z & SC & 6 & $t<6$, site & 152 & $(50,4,8,12,12,12)$ & $(58,8,0,4,0,28)$\\
Z & BCC & 3 & $t<8$ & 32 & $(32,8,16)$ & $(32,32,0)$\\
Z & BCC & 3 & $t<4$, site & 32 & $(32,8,16)$ & $(64,0,0)$\\
Z & BCC & 4 & $t<11$ & 16 & $(8,16,0,8)$ & $(16,24,0,0)$\\
C & BCC & 4 & $t<8$, site & 19872 & $(4080,72,0,144)$ & $(4224,0,144,0)$\\
C & BCC & 5 & $t<19$ & 22400/3 & $(1872,0,16,144,0)$ & $(1896,0,0,120,24)$\\
C & BCC & 5 & $t<11$, site & 20792/3 & $(1860,88,16,44,0)$ & $(1868,72,0,36,24)$\\
Z & FCC & 3 & $t<6$ & 128 & $(72,24,24)$ & $(96,0,32)$\\
Z & FCC & 3 & $t<4$, site & 80 & $(56,32,16)$ & $(104,16,0)$\\
C & FCC & 4 & $t<10$ & 5724 & $(1738,0,30,36)$ & $(1738,72,18,0)$\\
C & FCC & 4 & $t<6$, site & 17488/3 & $(1440,160,8,80)$ & $(1472,0,40,144)$\\
P & FCC & 5 & $t<12$ & 144 & $(0,0,48,48,24)$ & $(0,72,16,0,48)$\\
C & FCC & 5 & $t<10$, site & 14576 & $(3136,0,72,128,0)$ & $(3136,224,8,0,32)$\\
Z & FCC & 6 & $t<22$ & 400 & $(176,16,0,0,0,48)$ & $(176,16,16,0,48,0)$\\
P & FCC & 6 & $t<12$, site & 288 & $(0,0,48,96,0,48)$ & $(0,144,0,0,96,0)$\\
\end{tabular}
\caption{Leading-order ambiguities. Flat rows cover all flat shells
(deficits alone for $k=3$, with sites for $k=6$). Rows marked
$t<t_0$ cover every shell below the cutoff in Table~\ref{tab:recovery}.
The search found small pairs for 22 of the 24 necessity cases.
For BCC with six families, the search found no pair in the ranges
tested, either with or without the site row.
Corollary~\ref{cor:geometric-necessity} covers both cases.
Volumes are in coordinate units after doubling the BCC and FCC
pairs to obtain lattice vertices.}
\label{tab:ambiguities}
\end{table}

\subsection{Prescribing a difference of six family weights}
The following formulas give the weights of the cut boxes used
in the examples and in Theorem~\ref{thm:minimax}.

\begin{lemma}[Cuts of a box]\label{lem:cuts}
Let $B$ be an axis-parallel box with side lengths $s_i$.
In inward coordinates at the chosen corner or edge, retain
$n\cdot x\ge k$ with $k>0$ and $n$ a primitive nonnegative
integer vector in family $j$. Assume $k/n_i\le s_i$ in each
direction with $n_i>0$.
A \emph{corner cut} with $n_1,n_2,n_3>0$ removes the tetrahedron
with legs $k/n_1,k/n_2,k/n_3$ along the three edges at that vertex; it changes the
family weights by $\frac{k^2}{2n_1n_2n_3}\bigl(e_j-(n_1+n_2+n_3)e_{100}\bigr)$
and the volume by $-k^3/(6n_1n_2n_3)$. An \emph{edge cut} with
$n_1,n_2>0$, $n_3=0$ along an edge of length $\ell=s_3$ removes a triangular prism and
changes the weights by $\frac{k\ell}{n_1n_2}\bigl(e_j-(n_1+n_2)e_{100}\bigr)-\frac{k^2}{n_1n_2}e_{100}$
and the volume by $-k^2\ell/(2n_1n_2)$. Cuts whose closed removed regions are disjoint act
additively.
\end{lemma}

\begin{proof}
At the vertex the cut plane meets the edge in direction $e_i$ at distance $k/n_i$. Each of
the three box faces at the vertex loses a right triangle with legs $k/n_i,k/n_l$, of area
$k^2/(2n_in_l)$; their sum is $k^2(n_1+n_2+n_3)/(2n_1n_2n_3)$. The removed tetrahedron has
zero total vector area, so the new facet, with area $A$ and unit normal $n/\|n\|$, satisfies
$An_i/\|n\|=k^2/(2n_ln_m)$ for each $i$, that is $A/\|n\|=k^2/(2n_1n_2n_3)$. The volume of
the tetrahedron is $k^3/(6n_1n_2n_3)$. For an edge cut the cross-section is a right triangle
with legs $k/n_1,k/n_2$: the two long faces lose strips of widths $k/n_2$ and $k/n_1$, the
two end faces lose triangles of area $k^2/(2n_1n_2)$, and the same closure argument gives
the new facet weight $k\ell/(n_1n_2)$. Disjoint removals change disjoint parts of the
boundary.
\end{proof}

\begin{theorem}[Every area direction is realizable]\label{thm:realize}
Let $L$ be SC, BCC or FCC, let $J$ be a set of the six families containing $100$, and let
$c\in\Q^J$ be nonzero. There are lattice polytopes $P,P'$ with vertices in $L$ and facet
normals in $J$ such that $\vol P=\vol P'$ and $W(P)-W(P')=\lambda c$ for some $\lambda>0$.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:allorder-all} to $J$ and $c$ and retain
only the volume and weight conclusions.
\end{proof}

\begin{corollary}[Rank deficiency is geometric]\label{cor:geometric-necessity}
For each of our three lattices, $J\subseteq J_6$ containing $100$ and set of rows (shells, with or without
the site row), each nonzero rational kernel vector of the selected response matrix is realized by a
leading-order ambiguity. In particular part~(3) of Theorem~\ref{thm:recovery} holds
geometrically in all $24$ cases, and the invisible spaces of Theorem~\ref{thm:zero} are
realized by lattice crystals.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:realize} to the kernel vector.
Equal volume and equal row values give a leading-order ambiguity.
For the $24$ prefixes, deleting the last row of the invertible
system in Theorem~\ref{thm:recovery} leaves a one-dimensional
kernel, since all other earlier rows lie in the remaining span.
For flat shells take any nonzero rational combination of the
appropriate basis in Table~\ref{tab:kernels}.
\end{proof}

Rationality of the direction is essential in general. Triangulating
each facet shows
that its weight is half-integral, since each triangle's cross product
is an integral multiple of its primitive normal. A real kernel of dimension
at least two also contains rays with no nonzero rational point.

\section{Two finite constructions for the low-index families}\label{sec:computations}
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Notation for the finite constructions\\\midrule
$N,H_N(v)$ & Oriented normals and determinant threshold\\
$C,E$ & Cross products from $N$ and then from $C$\\
$h_A,x^\downarrow$ & Support function and sorted absolute coordinates\\
$g_i,k$ & Segment generators and number of allowed families\\
\bottomrule
\end{tabular}
\end{center}

The short lists in Appendix~\ref{sec:low} admit two useful
simplifications. A symmetry argument reduces the threshold
in Theorem~\ref{thm:recovery} to a few scalar products.
Small zonotopes and cut boxes give explicit examples of
the ambiguities predicted by the rank calculation.

\subsection{The uniform threshold as a support function}

For a vector $x$ write $x^\downarrow$ for its decreasing
absolute coordinates. For a finite set $A$ write
$h_A(v)=\max_{x\in A} x\cdot v$. If $A$ is invariant under
signed permutations, the rearrangement inequality gives
\[
 h_A(v)=\max_{x\in A} x^\downarrow\cdot v^\downarrow .
\]
In this maximum we may delete a triple whenever another has
all three partial sums at least as large. Indeed the scalar
product is the sum of those partial sums multiplied by the
successive differences of $v^\downarrow$, with a zero appended.

Let $N$ be the set of normals in the first $k$ families and put
\[
 C=\{a\times b:a,b\in N\},\qquad
 E=\{p\times q:p,q\in C\},\qquad
 d=\max_{a\in N,\,p\in C}|a\cdot p|.
\]
All three sets have signed permutation symmetry. We claim that
\[
 \boxed{H_N(v)=\max\{d\,h_N(v),h_E(v)\}.}
\]
To see this, group the four rows in the defining determinant
according to the sign of their product with $v$. With zero or
four positive rows the last column is redundant. With one positive
row, expand in the last column. With three, first subtract the
column of scalar products. Both give the first bound. With two
positive rows $a,b$ and two other rows $c,f$, expansion gives
\[
 \big|((a\cdot v)b-(b\cdot v)a)\cdot(c\times f)\big|
 =|v\cdot((a\times b)\times(c\times f))|.
\]
Conversely, flip the individual signs to give the positive and
negative groups in either expansion. A zero scalar product may
be assigned to either group. The absolute value of the expanded
expression is unchanged by these flips. If two resulting rows
coincide the value is zero, so every strictly positive maximum
uses distinct rows. This proves the claim.

The following rule evaluates both support functions. For $k=3,4,5,6$
the last representative $u$ dominates every preceding representative
in the partial-sum order. Consequently $N$ has the same support
function as the orbit of $u$. In maximizing an absolute multilinear
form over several choices from $N$ we may replace each choice
in turn by an element of this orbit, holding the others fixed.
The same reasoning applies to $C$. Thus only two successive
cross products of short lists are needed.

For clarity, let $P(x,y)$ be the set of undominated decreasing
absolute triples from $x\times gy$ for signed permutations $g$.
With $x=(a,b,c)$ fixed and $(r,s,t)$ a permutation of $y$,
the candidates are the decreasing rearrangements of
\[
 |b\eta t-c\epsilon s|,\quad |cr-a\eta t|,\quad
 |a\epsilon s-br|,\qquad \epsilon,\eta\in\{1,-1\}.
\]
An overall sign is immaterial. Applying this formula first to
$u,u$ gives
\[
\begin{array}{c|c|l|r}
 k&u&P(u,u)&d\\ \hline
 3&111&220&4\\
 4&210&500,\ 422&10\\
 5&211&531&14\\
 6&221&663,\ 840&27
\end{array}
\]
Here a three-digit word denotes a triple and $d$ is the largest
dot product with $u$ in its row. For example, for $210$ the
possible cross products after sorting are $000,221,300,400,421,
422,500$, of which just $422,500$ survive.
Applying the same formula once more gives
\[
\begin{array}{cc|l}
 x&y&P(x,y)\\ \hline
 220&220&(8,0,0),(4,4,4)\\
 500&500&(25,0,0)\\
 500&422&(20,10,0)\\
 422&422&(20,12,4)\\
 531&531&(34,8,2),(28,16,4),(28,14,14),(26,18,12),(24,18,18)\\
 663&663&(72,36,0),(54,54,27)\\
 663&840&(72,24,12),(60,48,24)\\
 840&840&(80,0,0),(64,32,32)
\end{array}
\]
In particular $H_N(v)$ is the largest scalar product of
$v^\downarrow$ with $du$ or a triple in the rows indexed by
$x,y\in P(u,u)$. Taking the largest such value over the selected
shells gives the two threshold columns of Table~\ref{tab:recovery}.
For example, for the six-family BCC design without sites, the
shell at $20$ has representative $(4,2,0)$. Its product with
$(72,36,0)$ is $360$. All earlier selected representatives
give at most $351$, attained at $(3,3,1)$ against $27u$.

\subsection{Explicit crystals with prescribed ambiguities}

Table~\ref{tab:construction} gives the construction behind each
row of Table~\ref{tab:ambiguities}. In a row of type Z or P
take the Minkowski sum of the segments $[0,g_i]$ for the
displayed vectors. Type P has three independent generators.
Before the common dilation indicated in the caption, the volume
and weights are
\[
 \vol P=\sum_{i<j<k}|\det(g_i,g_j,g_k)|,\qquad
 W_f=2\sum_{\substack{i<j\\g_i\times g_j\ \text{in family }f}}
           \gcd(g_i\times g_j),
\]
where the gcd is taken over the three coordinates and zero
cross products are omitted. Indeed, adding a segment increases
volume by its length times the area of the orthogonal projection
of the previous sum. The two-dimensional version gives the area
of a sum of segments as the sum of absolute pair determinants.
Together they give the volume formula. For a fixed outer normal,
the exposed face is a translate of the sum of the segments
perpendicular to that normal. Applying the area formula there
and counting both faces gives the second identity.

For type C begin with the indicated box. Use different vertical
edges for the cuts with a zero last coordinate, then place the
remaining cuts at distinct corners off these edges. In inward
coordinates the listed digits give the coefficients in the
order shown. Each depth is divisible by every nonzero coefficient
and is less than half the smallest side. Thus the vertices are
integral, the cuts are disjoint, and the changes in
Lemma~\ref{lem:cuts} add. The common dilation by two for BCC
and FCC takes the vertices into the required lattice.

These formulas give the volume and both weight columns of
Table~\ref{tab:ambiguities}. Pairing their difference with the
rows of Table~\ref{tab:rows}, or using Table~\ref{tab:kernels}
for the infinite flat class, gives zero on the indicated data.
For instance row ten starts with a box of sides $9,11,12$.
Three edge cuts of depth two remove volume $72$ and two corner
cuts of depth three remove $9$, leaving $1107$. The other box
loses $36+27$ from $1170$. The weight difference
$(-36,72,-18,-18)$ annihilates the site row and shells $1,2$.

\begin{table}[t]
\centering\scriptsize\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{rll}
Row & $P$ & $P'$\\
\hline
1 & $ 001\,01\bar{1}\,010\,1\bar{1}0\,10\bar{1}\,100 $ & $ 1\bar{1}0\,10\bar{1}\,200\,101\,110 $\\
2 & $ 001\,02\bar{1}\,1\bar{1}0 $ & $ 010\,012\,110 $\\
3 & $ 001\,01\bar{1}\,010\,1\bar{1}0\,10\bar{1}\,100 $ & $ 1\bar{1}0\,10\bar{1}\,200\,101\,110 $\\
4 & $ 001\,01\bar{2}\,02\bar{2}\,200 $ & $ 002\,020\,021\,101 $\\
5 & $ 001\,01\bar{1}\,010\,1\bar{1}0\,10\bar{1}\,100 $ & $ 1\bar{1}0\,10\bar{1}\,200\,101\,110 $\\
6 & $ 001\,02\bar{1}\,1\bar{1}0 $ & $ 010\,012\,110 $\\
7 & $ 001\,01\bar{1}\,010\,1\bar{1}0\,10\bar{1}\,100 $ & $ 1\bar{1}0\,10\bar{1}\,200\,101\,110 $\\
8 & $ 002\,01\bar{1}\,1\bar{1}0 $ & $ 100\,101\,220 $\\
9 & $ 001\,011\,2\bar{1}\bar{1} $ & $ 010\,200\,111 $\\
10 & $ (9,11,12)\colon 110_{2},110_{2},110_{2},111_{3},111_{3} $ & $ (10,13,9)\colon 210_{4},111_{3},111_{3},111_{3},111_{3},111_{3},111_{3} $\\
11 & $ (11,17,15)\colon 110_{2},210_{4},111_{1},111_{1},111_{1},111_{3} $ & $ (11,14,18)\colon 110_{2},210_{2},111_{2},211_{2},211_{2},211_{4} $\\
12 & $ (9,23,17)\colon 110_{1},210_{4},111_{2},111_{2},111_{3} $ & $ (10,27,13)\colon 110_{1},210_{4},111_{1},211_{4},211_{4},211_{4} $\\
13 & $ 001\,02\bar{4}\,010\,012\,1\bar{1}0\,110 $ & $ 01\bar{2}\,010\,011\,024\,10\bar{1}\,101 $\\
14 & $ 002\,01\bar{1}\,010\,011\,2\bar{4}0\,20\bar{2}\,120 $ & $ 010\,021\,20\bar{2}\,200\,202\,240 $\\
15 & $ 001\,01\bar{1}\,011\,1\bar{1}0 $ & $ 010\,022\,200 $\\
16 & $ 001\,01\bar{1}\,011\,1\bar{1}0 $ & $ 001\,020\,200 $\\
17 & $ 001\,011\,2\bar{1}\bar{1} $ & $ 010\,200\,111 $\\
18 & $ (15,19,9)\colon 110_{1},110_{1},210_{4},210_{4} $ & $ (10,12,21)\colon 111_{3},111_{3},111_{3},111_{3},111_{3},111_{3},111_{3},111_{3} $\\
19 & $ (9,9,12)\colon 210_{2},210_{2},210_{2},111_{2},111_{2} $ & $ (9,11,10)\colon 210_{2},210_{4},211_{2},211_{2},211_{4} $\\
20 & $ (9,9,11)\colon 110_{1},110_{1},210_{2},111_{2},111_{2} $ & $ (10,10,9)\colon 110_{2},210_{2},211_{2},211_{2},211_{4} $\\
21 & $ 001\,01\bar{1}\,010\,1\bar{1}0\,10\bar{1}\,100 $ & $ 1\bar{1}0\,10\bar{1}\,200\,101\,110 $\\
22 & $ 002\,01\bar{1}\,010\,2\bar{2}0 $ & $ 001\,010\,10\bar{1}\,200\,101 $\\
23 & $ (9,9,9)\colon 210_{2},111_{1},111_{1},111_{1},111_{2},111_{2},111_{2} $ & $ (9,9,9)\colon 110_{1},110_{1},111_{3} $\\
24 & $ (9,9,10)\colon 110_{2},110_{2},210_{4},111_{2} $ & $ (9,10,9)\colon 210_{4},210_{4},111_{1},111_{1},111_{3},111_{3} $\\
25 & $ 03\bar{3}\,1\bar{4}2\,2\bar{2}4 $ & $ 02\bar{2}\,1\bar{2}1\,333 $\\
26 & $ (9,13,16)\colon 210_{2},210_{2},111_{3},111_{3},111_{3},111_{3} $ & $ (9,15,14)\colon 110_{2},110_{2},111_{2},211_{4},211_{4} $\\
27 & $ 001\,02\bar{4}\,010\,012\,1\bar{1}0\,110 $ & $ 01\bar{2}\,010\,011\,024\,10\bar{1}\,101 $\\
28 & $ 03\bar{3}\,2\bar{4}2\,44\bar{2} $ & $ 02\bar{4}\,3\bar{3}3\,33\bar{3} $\\
\end{tabular}
\caption{Defining data in the order of Table~\ref{tab:ambiguities}.
Each group of three digits is a generator, with a bar indicating
a negative coordinate. A parenthesized triple instead gives box
dimensions, followed by cut normals with the depths as subscripts.
Dilate both bodies by two for BCC and FCC.}
\label{tab:construction}
\end{table}

\section{Near-quadratic separation for sparse lists}\label{sec:sparselists}

Write $D_{L,k}(R)$ for the largest, over lists of $k$ distinct
families in $J(R)$, of the first squared radius at which the deficit
rows have rank $k$. We take $R$ large enough for these lists to exist.
We call a squared length repeated if it occurs at least twice in the list.

\begin{theorem}[Several repeated lengths]\label{thm:sparselists}
Fix an integer $r\ge1$ and $0<\varepsilon\le1$. In each cubic lattice
a list in $J(R)$ with at most $r$ distinct repeated squared lengths
and at most $R^{\varepsilon/(64(r+2))}$ columns has full rank by
squared radius $O_{r,\varepsilon}(R^{2+\varepsilon})$.
In particular for every fixed $k\ge3$,
\[
 R^2\ll_k D_{L,k}(R)\ll_{k,\varepsilon}R^{2+\varepsilon}.
\]
\end{theorem}

The zero transverse level detects the sums of coefficients within
each squared length. Once these sums vanish, only repeated lengths
remain. Their grids need not have common spacing $R^{-2}$.
We use the exact inverse Laplace transform. On a short interval
there is at most one new analytic term per grid. A polynomial in
an exponential variable can test the signs of the resulting pieces
using only real Gaussian parameters.

\subsection{The exact Laplace density}
\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:sparselists}]
By Lemma~\ref{lem:reduction} it suffices to prove the upper bound
for SC. Set
\[
 \beta=\varepsilon/2,\quad \delta=\frac{\beta}{32(r+2)},\quad
 Y=R^{2+\beta},\quad T=\lceil R^{2+\varepsilon}\rceil,\quad
 L_0=R^{\beta/2}.
\]
In this section all thresholds on $R$ may depend on $r,\varepsilon$.
Suppose the first $T$ rows on $k\le R^\delta$ columns have a
nonzero kernel. A maximal nonsingular minor and one additional
column give by cofactors a nonzero integer kernel vector $c$ with
\[
 \log(2+\mathcal H)\ll k\log R,\qquad \mathcal H=\|c\|_\infty .
\]
Indeed the entries are $O(R(1+T)^2)$, and the independent rows span
all the rows. Rank zero would allow a coordinate vector.
Write $b(q,d)$ as in Lemma~\ref{lem:angular}, and let $q_0$ be the
first occupied level. By Lemma~\ref{lem:firstq} we have $0\le q_0<1$.
Every contributing $q$ is a multiple of $1/m_n$ and $q+d^2$ is integral.

With $z=\pi^2/s$ and $I_s(d)=\int_0^\infty x e^{-sx^2}
\cos(2\pi dx)\,dx$, Poisson summation gives
\[
 F(z)=\frac{s^2}{\pi}\sum_{t>T}e^{-st}\sum_n c_nM_t(n)
     =\sum_{q,d} b(q,d)e^{-zq}sI_s(d).
\]
Since $T\le Y^2$, the maximum-modulus comparison preceding
\eqref{eq:smallband} gives
\begin{equation}\label{eq:sparseupper}
 \sup_{1\le v\le2} |e^{q_0Yv} F(Yv)/v|
 \le\mathcal H R^{O(1)}\exp(-\pi^2T/(2Y)).
\end{equation}
Specifically, on $\operatorname{Re}z=1$ the radial series after
multiplication by $e^{q_0z+Ts}$ costs $\mathcal H R^{O(1)}$
since $\operatorname{Re}s\gg R^{-20}$ for $|z|\le R^{10}$.
On $|z|=R^{10}$ with $\operatorname{Re}z\ge1$ the angular series
after the same multiplication has that bound by the two integrations
by parts there and $T|s|\ll1$. This argument works for the present
choice of $Y$ independently of the separation of levels.

For $A>0$ define on $x\ge0$
\[
 h_A(x)=\tfrac12\left(1-{\bf1}_{x<A}(1-x/A)^{-1/2}\right)
\]
where the second term is taken as zero at and beyond $A$.
Set $h_0(x)=1/2$ and extend all these functions by zero to $x<0$.
Then for $v>0$,
\[
 \frac{sI_s(d)}{v}=\int_0^\infty e^{-vx} h_{Yd^2}(x)\,dx,
 \qquad s=\pi^2/(Yv).
\]
Indeed for $d>0$ integration by parts gives
\[
 sI_s(d)=\tfrac12-zd^2\int_0^1e^{-zd^2(1-u^2)}\,du .
\]
For example, the sine integral $J(b)=\int_0^\infty e^{-sx^2}
\sin(bx)\,dx$ solves $2sJ'(b)+bJ(b)=1$ with $J(0)=0$.
Solving this at $b=2\pi d$ gives the formula, and the substitution
$x=Yd^2(1-u^2)$ gives the density. The case $d=0$ is direct.

Put $x_q=Y(q-q_0)$ and
\[
 f(x)=\sum_{q\ge q_0,d} b(q,d)h_{Yd^2}(x-x_q).
\]
We have
\begin{equation}\label{eq:sparsedensity}
 \int_0^\infty e^{-vx}f(x)\,dx=e^{q_0Yv}F(Yv)/v\quad(1\le v\le2),
 \qquad
 \int_0^\infty e^{-x/2}|f(x)|\,dx\ll k\mathcal H R^3 .
\end{equation}
For absolute convergence, $\int_0^\infty e^{-x/2}|h_A(x)|\,dx
\ll (1+A)^{-1}$ by using $O(x/A)$ up to $A/2$ and integrating
the square-root singularity above it. For $q\ge q_0$ the shift
costs $e^{-x_q/2}\ll e^{-q/2}$. On each plane $n\cdot v'=j$
the translated transverse points are separated by at least one.
Thus the sum of $e^{-q/2}$ there is bounded absolutely by packing.
Sum over $j\in\Z$ using $d^2=j^2/m_n$ and the weight $\sqrt{m_n}$.
This proves the stated bound even with absolute values inside
the sum, after grouping the exactly zero earlier levels away.

\paragraph{Analytic pieces.}
Every $q$ with $0\le x_q\le L_0$ satisfies $q<1$, since
$1-q_0\ge R^{-2}$. In this window each squared length contributes
at most one level. A term with $d>0$ has its first singularity at
\[
 x_q+Yd^2=Y(q+d^2-q_0)\ge R^\beta .
\]
On each open interval between the $x_q$ in $[0,L_0]$, retain the
terms already started, dropping their left cutoffs and continuing
the square roots from the real interval. The resulting analytic
function on $|x|\le R^\beta/4$ is bounded by
\[
 M=\exp(R^{2\delta}).
\]
Indeed $Yd^2\ge R^\beta$ and
$|(x-x_q)/(Yd^2)|\le1/2$ there for large $R$. The active terms
with $d>0$ are bounded by $O(R^\beta/(Yd^2))$ before their
multiplicities. The same plane count, now on $q<1$, gives a
polynomial times $\mathcal H$ and normal convergence. The
$d=0$ terms are constant on the active side. The chosen $M$
absorbs these factors. This estimate does not depend on cancellations
in the individual pieces.

\subsection{A first piece of detectable size}

First suppose some length sum $C_m=\sum_{m_n=m}c_n$ is nonzero.
The positive axial entries at level zero come from multiples of
primitive normals. At $d=\sqrt m$ for the least $m$ with $C_m\ne0$
their sum is $2\sqrt m C_m$. Thus $q_0=0$, and the whole interval
$(0,L_0)$ is a single piece. If all $C_m$ vanish, the zero level
is empty, every singleton coefficient vanishes, and at most $r$
lengths remain. Then $0<q_0<1$ and $d=0$ is impossible there.
In either case there are at most $r$ pieces. Distinct levels differ
by at least $R^{-4}$ by their denominators. In particular
\[
 I=[R^{-3},2R^{-3}]
\]
is inside the first piece.

Let $F_0$ be the analytic continuation of this piece, with Taylor
coefficients $p_j$ at zero. For $j\ge1$ we have
\[
 p_j=-\frac{\binom{2j}{j}}{2\cdot4^jY^j}
              \sum_{d>0} b(q_0,d)d^{-2j}.
\]
We show that for $u=(3r+6)\delta$,
\begin{equation}\label{eq:sparsefirst}
 \text{some }1\le j\le R^{u-\delta}
 \quad\text{satisfies}\quad |p_j|\ge\exp(-R^{u-\delta}).
\end{equation}

\paragraph{Zero level.}
At $q_0=0$ the coefficient sum is
\[
 2\zeta(2j)\sum_m (C_m/\sqrt m)(1/m)^{j-1}.
\]
Take $1\le j\le b$ where $b\le k$ is the number of nonzero
$C_m$. Each Lagrange basis polynomial on the nodes $1/m$
has coefficient sum in absolute value at most $(2R^4)^{b-1}$
by their spacing. Some $|C_m|/\sqrt m\ge R^{-1}$, so some
moment has modulus at least $\exp(-O(k\log R))$.
The remaining coefficient factors cost at most the same order
in the logarithm, proving \eqref{eq:sparsefirst}.

\paragraph{Axial progressions at a positive level.}
For a single normal $n=(a,b,c')$, set $m=\|n\|^2$,
$A=a^2+b^2$ and $K=mq_0$. An occupied level gives a positive
integer $K<m$. Each $w=n\times v'$ has norm squared $K$ and
$w\cdot n=0$. Consequently
\[
 Aa^2K=(Aw_2+bc'w_3)^2+m(aw_3)^2 .
\]
The two numbers on the right before squaring determine $w$.
There are $R^{o(1)}$ possibilities uniformly, as follows.
Write $m=\ell s^2$ with $\ell$ squarefree and absorb $s$ into
the second coordinate. In $X^2+\ell Z^2=C\le R^6$ divide out
the common gcd, whose square divides $C$. For primitive solutions
of norm $C'$ the coordinate $Z$ is a unit modulo $C'$.
The slope $X/Z$ solves $a'^2\equiv-\ell\bmod C'$.
There are at most $4\cdot2^{\omega(C')}$ roots by prime powers.
At primes dividing $\ell$ only exponent one is possible,
and at unit right sides the usual difference of squares gives
at most two roots at odd prime powers and four at powers of two.
For fixed slope the determinant of two solutions is divisible
by $C'$ and has modulus at most $C'/\sqrt\ell$. They are
parallel or, when $\ell=1$, possibly perpendicular. This gives
at most four solutions per slope, including the trivial modulus.
The divisor bound proves the assertion.

Equal cross products differ in their preimages by multiples of $n$.
Thus the signed axial count at $q_0$ from each normal lies on
$R^{o(1)}$ translates of $\sqrt m\,\Z$. On the real line let
$B(d)$ be the sum of these signed-coordinate counts weighted by
$2c_n\sqrt m$ (use $n\cdot v'=d\sqrt m$). It equals $b(q_0,d)$
for $d>0$, by central symmetry. Group by period, writing
$B=\sum_i B_i$ with at most $r$ distinct periods $P_i=\sqrt{m_i}$.
There are at most $A_0=R^{2\delta}$ translates in total. Nonzero
values on the positive half-line have modulus at least one, since
all contributing $\sqrt{m_i}$ are integer multiples of the same
square root of a squarefree integer.

\paragraph{Counting distances after cancellation.}
Let $d_*>0$ be the first positive point with $B(d_*)\ne0$.
It exists by local finiteness and occupation at $q_0$.
We have
\[
 R^{-1}\le d_*\le\sum_i P_i\le rR .
\]
Indeed, with $\tau_p B(x)=B(x+p)$ the product
$\prod_i(1-\tau_{P_i})$ annihilates $B$. Vanishing on
$(0,\sum_i P_i]$ would propagate to the whole positive half-line.
Solve for the term at the largest shift, advancing by the smallest
period each time. The lower bound follows from the integer axial
numerator.

We need a bound on the number of surviving points up to $2d_*$
even when several periods are much shorter than $d_*$. Put
$G=R^{3\delta}$. One of the $r+1$ intervals
\[
 [d_*/G^{j+1},d_*/G^j),\qquad 0\le j\le r,
\]
contains no period. For such a $j$ write $B=B_s+B_l$ according
as the periods lie below or above this gap. The long progressions
meet $(0,d_*)$ in at most $2A_0G^j$ points in total.

We claim that $B_s$ vanishes on the whole positive half-line.
If there are short periods, let $P_s$ denote their sum, so
$P_s\le r d_*/G^{j+1}$. Fix $0<x\le P_s$ and use the identity
\[
 \prod_{i\ {\rm short}} (1-\tau_{hP_i})B_s(x)=0
 \qquad(1\le h\le\lfloor G^{j+1}/(3r)\rfloor,\quad h\in\Z).
\]
Every nonempty subset of shifts evaluates $B_s$ at a point in
$(0,d_*)$ strictly increasing with $h$. At most
$2^r\cdot 2A_0G^j$ choices of $h$ hit any long progression in any
such evaluation. Since $G/A_0\to\infty$, some $h$ avoids all of
them. Then all shifted values of $B_s$ are zero, as $B$ vanishes
there. The identity gives $B_s(x)=0$. Propagation with $h=1$
proves the claim. It follows that
\[
 \mathcal D=\{0<d\le2d_*:B(d)\ne0\},\qquad
 b_*:=|\mathcal D|\le3A_0 G^r\le R^{(3r+3)\delta}.
\]

\paragraph{Recovering an inverse moment.}
For $d\in\mathcal D$ put $\lambda_d=d_*^2/d^2$.
These nodes lie in $[1/4,1]$ with spacing at least
$1/(16d_*^2)$ since $q_0+d^2$ is integral. Let $Q$ be the
Lagrange polynomial of degree $b_*-1$ selecting $\lambda_{d_*}=1$.
Its coefficient norm satisfies $\|Q\|_1\le\exp(O_r(b_*\log R))$.
For $J=\lceil C_r(b_*+k+1)\log R\rceil$ with $C_r$ large, use
$\lambda^J Q(\lambda)$, extending $\lambda_d=d_*^2/d^2$ to all
positive $d$. The tail has modulus at most
\[
 4^{1-J}\|Q\|_1\sum_{d>2d_*}|b(q_0,d)|\,d_*^2/d^2<1/2.
\]
Indeed the sum is $O_r(k\mathcal H R^5)$ by the plane count.
The selected value has modulus at least one, so
\[
 \max_{J\le j<J+b_*}
 \left|\sum_{d>0} b(q_0,d)\lambda_d^j\right|
 \ge (2\|Q\|_1)^{-1}.
\]
Undoing the scaling and inserting the Taylor factors costs
$O_r((b_*+k+1)(\log R)^2)$ in the logarithm since
$d_*\le rR$. This is $o(R^{u-\delta})$, proving
\eqref{eq:sparsefirst} also for $q_0>0$.

\subsection{Testing the signs on the short interval}

\paragraph{Size on a set of positive measure.}
On a subset of $I$ of measure at least $|I|/2$ we have
$|f(x)|\ge\exp(-R^u)$. Otherwise choose $N+1$ points of the
smaller-value set at pairwise distance at least $|I|/(4(N+1))$,
where $N=\lceil R^{u-\delta/2}\rceil$. Greedy deletion of
neighbourhoods of this radius suffices. Truncate $F_0$ at degree
$N$. By Cauchy's bound on the unit circle its error on $I$ is at
most $2M(2R^{-3})^{N+1}$. Interpolate the truncation in the variable
$R^3x\in[1,2]$. The sum of the coefficient norms of the Lagrange
polynomials is at most $\exp(O(N))$, since in increasing order
the denominator at node $i$, numbered from zero, is at least
$i!(N-i)!/(4(N+1))^N$ in modulus. Hence for $j\le R^{u-\delta}$
\[
 |p_j|\le R^{3j}e^{O(N)}
 \left(e^{-R^u}+2M(2R^{-3})^{N+1}\right)
 =o(e^{-R^{u-\delta}}),
\]
contradicting \eqref{eq:sparsefirst}.

\paragraph{Sign changes.}
For each of the at most $r$ pieces take the supremum of its
absolute value on its interval. One of the $r+1$ disjoint bands
\[
 [\exp(-R^{w+\delta}),\exp(-R^w)),\qquad
 w=u+i\delta,\quad i=0,\ldots,r,
\]
contains no supremum. Fix that $w$. Call pieces with supremum at
least $e^{-R^w}$ large. This includes the first piece. All others
have supremum below $e^{-R^{w+\delta}}$.

Each large piece has $O_{r,\varepsilon}(R^w/\log R)$ distinct
real zeros in its interval. Indeed divide its analytic continuation
by the product of the linear factors for these zeros. On the circle
of radius $R^\beta/8$ the quotient is bounded by
$M/(R^\beta/8-L_0)^a$ for $a$ zeros. Maximum modulus gives
\[
 e^{-R^w}\le M\left(\frac{L_0}{R^\beta/8-L_0}\right)^a.
\]
This proves the bound as $2\delta<w$ and $L_0=R^{\beta/2}$.

Place one root at each change of sign within large pieces. Between
consecutive large pieces place one more root if their facing signs
differ, at the common endpoint or in the intervening gap. For the
resulting $n=O_{r,\varepsilon}(R^w/\log R)$ roots $x_i$, set
$p=\max(1,n)$ and choose the overall sign in
\[
 P(y)=\pm\prod_{i=1}^n(y-e^{-x_i/p})
\]
so that $P(e^{-x/p})f(x)\ge0$ on all large pieces, ignoring
endpoints. We have $|P|\le1$ on $[0,1]$ and $\|P\|_1\le2^n$.

Discard intervals of radius $R^{-5}$ about the roots from the
large-value subset of $I$. At least $|I|/3$ remains, since
$w+\delta\le(4r+7)\delta<\beta/2$. There every factor has
modulus $\gg R^{-5}/p$ by monotonicity and the derivative on
the immediate $R^{-5}$ neighbourhood of $x$. Thus the product
has modulus at least $\exp(-O_{r,\varepsilon}(R^w))$. The other
large pieces cannot cancel this contribution. The small pieces
cost at most $\exp(-R^{w+\delta})$ in the integral weighted by
$e^{-x}$, and the part beyond $L_0$ costs
$O(k\mathcal H R^3 e^{-L_0/2})$ by \eqref{eq:sparsedensity}.
Consequently
\[
 \left|\int_0^\infty e^{-x}P(e^{-x/p}) f(x)\,dx\right|
 \ge \exp(-O_{r,\varepsilon}(R^w)).
\]
Expanding $P$ uses only the Laplace parameters $v=1+j/p\in[1,2]$.
By \eqref{eq:sparsedensity} and \eqref{eq:sparseupper} the same
integral has modulus at most
$2^n\mathcal H R^{O(1)}\exp(-\pi^2R^\beta/2)$, a contradiction.

This proves the upper bound for large $R$. Finite separation covers
bounded $R$ by enlarging the constant, and $M_{4t}^{L}=2M_t^{\rm SC}$
transfers the estimate to BCC and FCC. For fixed $k$ one may take
$r=\lfloor k/2\rfloor$. The cost of the empty period interval and
the separation of small pieces both depend on $r$. This argument
does not give a new bound for the full list $J(R)$.
\end{proof}

\subsection{Quadratic lower bounds from additive triples}

\begin{proposition}\label{prop:additivetriples}
For $a\ge1$ integral, the three columns $u,v,u+v$ first have
rank three at the indicated squared radius.
\[
\begin{array}{c|c|c|c}
 L&u&v&\text{first full rank}\\ \hline
 \mathrm{SC}&(1,0,0)&(a,1,0)&(a+1)^2+1\\
 \mathrm{BCC}&(1,1,0)&(a+1,a,0)&8a^2+16a+11\\
 \mathrm{FCC}&(1,1,1)&(a+1,a,a)&6a^2+10a+6
\end{array}
\]
\end{proposition}
\begin{proof}
All normals are primitive. Write $S$ for the sum of the three
coordinates. The SC rows at $1,2$ give $S$ and
$2S+2(b_1-b_3)$ for sorted coordinates $b_1\ge b_2\ge b_3$
with sum $S$. The ratio $(b_1-b_3)/S$ differs between $u$ and
$v$ in each row of the table. Thus these columns are independent
before the claimed cutoff, using shells $4,8$ in BCC and FCC.
The response of $u$ plus that of $v$ exceeds that of $u+v$
exactly when a displacement has strictly opposite dot product
signs. Reverse it if necessary so the first dot product is positive.

In SC a displacement $(x,y,z)$ must have $x\ge1$ and
$y\le-ax-1$. The minimum is attained at $(1,-a-1,0)$.
In BCC, $h=x+y$ is even and positive, and $x\le-ah-1$.
For given $h$ the boundary $x=-ah-1$ gives odd $x,y$ and
allows $z=1$. Decreasing $x$ by one increases $x^2+y^2$ by
more than the possible saving of one in $z^2$. Both magnitudes
at the boundary increase with $h$, so $h=2$ is optimal and gives
$(-2a-1,2a+3,1)$. In FCC use $h=x+y+z$ even and positive.
Again $x\le-ah-1$. At fixed $h,x$ the last two squares have
minimum $\lceil(h-x)^2/2\rceil$. The sum with $x^2$ is minimized
at $x=-ah-1$ and $h=2$, giving the last entry.
\end{proof}

Taking the largest $a$ with $\|u+v\|\le R$ gives lower bounds
$R^2-O(R)$, $4R^2-O(R)$ and $2R^2-O(R)$ respectively.
Indeed the successive squared lengths differ by $O(a)$ and their
leading coefficients in $a^2$ are $1,2,3$. Adjoining arbitrary
distinct columns preserves the obstruction, completing the proof
of Theorem~\ref{thm:sparselists}.

\section{Short lists on the boundary of the cubic chamber}\label{sec:edges}
The ordered chamber $a\ge b\ge c\ge0$, intersected with
$a+b+c=1$, is a triangle. On each edge the response reduces
to a function of one slope. We first give a quadratic bound
for four and five families, then construct six-family lists that require
substantially larger shells.

\subsection{The shortest rational slope}

\begin{theorem}\label{thm:farey}
For four distinct primitive families in $J(R)$ on any one indicated edge
the following are upper bounds for the full-rank cutoff.
\[
 \begin{array}{c|ccc}
 &{\rm SC}&{\rm BCC}&{\rm FCC}\\\hline
 c=0&R^2&4R^2&R^2+1\\
 b=c\text{ or }a=b&(R^2+1)/2&2R^2+2&2R^2+2
 \end{array}
\]
\end{theorem}
\begin{proof}
Write the normals as $(a,b,0)$, $(a,b,b)$ or $(a,a,b)$
respectively, $a\ge b\ge0$. The first two SC shells determine
the two coordinates linearly. Indeed, for a decreasing triple
the rows are its coordinate sum and twice that sum plus twice
the difference of the extreme coordinates. These shells are within
the bounds since four distinct slopes require some $a\ge3$.
For FCC on the planar edge with four families $R^2\ge5$,
so use shells two and four.
For the other centred cases transfer the SC result.

For surviving coefficients $c_i$ define $r_i=b_i/a_i$,
$\lambda_i=c_i a_i$, and
\[
 \psi(s)=\sum_i\lambda_i(r_i-s)_+,\qquad
 \sum_i\lambda_i=\sum_i\lambda_i r_i=0.
\]
Use the displacement coordinates $(P,Q)$ equal respectively to
$(z_1,z_2)$, $(z_1,z_2+z_3)$ or $(z_1+z_2,z_3)$.
Their signs may be flipped independently, preserving the shells
in the cases at hand. Averaging the absolute value gives
$\max(a_i|P|,b_i|Q|)$. The weighted sum is $|Q|\psi(|P|/|Q|)$,
interpreted as zero when $Q=0$. Thus every active slope has a
positive multiplicity in its shell, with the factor $1/2$ common
to all terms.

Drop zero coefficients and sort the remaining slopes. There are
at least three. The function $\psi$ vanishes outside the open interval
between extreme slopes. At the second slope its value is
$\lambda_1(r_2-r_1)\ne0$, and at the penultimate slope the
corresponding value from the right is also nonzero. Hence $\psi$
has at most one zero in the open interval.

For a primitive slope vector $f=(q,p)$, $0<p<q$, the least
squared costs in SC on the three edges are
\[
 q^2+p^2,\qquad
 p^2+\lceil q^2/2\rceil,\qquad
 q^2+\lceil p^2/2\rceil.
\]
Balance the two entries with prescribed sum in the last two cases.
On the planar FCC edge add $\mathbf1_{q+p\ {\rm odd}}$ to the first
cost. These costs strictly increase under strict componentwise
domination among positive vectors, including nonprimitive multiples.

In any open subinterval of $(0,1)$, allowing endpoints zero or
one, the first Stern--Brocot mediant $f_0=L+P$ inside it is
componentwise minimal. Indeed start with $(1,0),(1,1)$ and
replace the endpoint on the side of each excluded mediant.
The determinant stays one in absolute value. Every vector in
the interval is a positive integral combination of the endpoints.
The descent terminates since the sum of coefficients of a fixed
interior rational vector decreases at each replacement.
Thus all other vectors strictly dominate $f_0$.

Apply this to the support interval. If $\psi$ vanishes at $f_0$'s
slope, the two open intervals on either side have no interior
zeros. Their minimal vectors are
$f_l=A f_0+L$, $f_r=B f_0+P$, $A,B\ge1$, since on either
side the descent retains the endpoint $f_0$. For any of the forms
$Q(q,p)=a' q^2+b' p^2$ with weights $(1,1),(1,2),(2,1)$,
\[
 Q(f_l)-Q(f_r)=(A+B+1)
 \big((A-B-1)Q(f_0)+2\langle f_0,L\rangle_Q\big).
\]
The inner product lies strictly between zero and $Q(f_0)$.
A tie would make $2L-f_0$ orthogonal to $f_0$ for this form,
with absolute determinant two. But for $f_0=(q,p)$ any such
nonzero integral perpendicular has determinant at least
$Q(f_0)/\gcd(a'q,b'p)>2$, since $q\ge2$ and $p\ge1$.
Thus the gap is at least three, enough for either rounding
after halving or the FCC parity adjustment.

The least cost with $\psi\ne0$ therefore has a unique active slope,
so its shell cannot cancel. Using the second normal's slope
bounds that cost by the entries of the table.
\end{proof}

\subsection{Five families and the sign of the first shell}\label{sec:five-sign}

Keep the three choices of $(P,Q)$ in the preceding proof.
Index five normals on a common edge by $0,\ldots,4$ in strictly
increasing order of $r_i=b_i/a_i$. Put
\[
 R_*=\max_{1\le i\le3}\|n_i\|,\qquad
 d=\left\lceil\frac{1}{\min(r_2-r_1,r_3-r_2)}\right\rceil .
\]

\begin{theorem}\label{thm:five-edge}
For five families the following are upper bounds for the full-rank
cutoff, independently of the lengths of the two outer normals.
\[
\begin{array}{c|ccc}
 &{\rm SC}&{\rm BCC}&{\rm FCC}\\\hline
 c=0&R_*^2&4R_*^2&R_*^2+1\\
 b=c\text{ or }a=b&(R_*^2+1)/2&2R_*^2+2&2R_*^2+2
\end{array}
\]
\end{theorem}

\begin{proof}
Work first in SC or on the planar FCC edge.
Write $w_i=c_i a_i$ and $\psi(s)=\sum_i w_i(r_i-s)_+$.
Through any cutoff containing the two initial rows, the kernel
consists precisely of vectors satisfying the two moment equations
$\sum w_i=\sum w_i r_i=0$ and $\psi(s)=0$ at every sampled slope
with $Q\ne0$. To see this, the initial rows and sign average are
as in Theorem~\ref{thm:farey}. We prove the missing implication
from zero shell sums to zero individual samples.

First, whenever $l<s<t<u$ and $\psi(s)=\psi(t)=0$, we have
\[
 \psi(l)\psi(u)\ge0.
\]
Assume both endpoint values are nonzero. On $x\le r_2$ the moments
give $\psi(x)=w_0(x-r_0)_++w_1(x-r_1)_+$. For a function
$F(x)=A(x-a)_++B(x-b)_+$ with $a<b$, a zero at $s$ after
a nonzero value at $l$ forces $s>b$. For $x\ge b$,
\[
 (s-b)F(x)=A(b-a)(s-x).
\]
Thus $F(l)$ has the sign of $A$ and every value beyond $s$
has the opposite strict sign. On $x\ge r_2$ use the same argument
in reverse with $w_4(r_4-x)_++w_3(r_3-x)_+$.
Consequently $s<r_2<t$, since neither side can contain both zeros.
The value at $r_2$ has sign opposite to each endpoint, proving
the assertion even when some coefficients vanish.

Now consider the first shell with an active projected pair
$(q,p)=(|Q|,|P|)$, meaning $q>0$ and $\psi(p/q)\ne0$.
The moments imply $0<p<q$. No strictly smaller pair in the
coordinatewise order can be active, by strict increase of the
least costs. Any two distinct active pairs on that shell must
therefore be incomparable. Write them $(q,p),(x,y)$ with $q<x$
and $y<p$. Both $(q,y)$ and $(q-1,y)$ are strictly smaller than
$(q,p)$, and
\[
 y/x < y/q < y/(q-1) < p/q.
\]
The two middle values vanish. The sign assertion gives equal
strict signs at the two ends. All active terms therefore reinforce
one another, contradicting a zero shell sum. The reverse implication
follows by summation.

The three inner slopes themselves are sampled within the displayed
bounds by the least cost formulas. The initial rows also fit since
$0<b_1<a_1$ gives $R_*^2\ge5$. Vanishing at $r_1$ and $r_2$
forces $w_0=w_1=0$ from the left representation. Vanishing at
$r_3$ and $r_2$ forces $w_4=w_3=0$ from the right. The remaining
coefficient vanishes by the first moment equation.

Finally quadruple SC shell indices to
obtain the remaining centred cases.
\end{proof}

There is a second bound independent of all five lengths. If the
two inner gaps are at least $1/d$, then each of $[r_1,r_2]$ and
$[r_2,r_3]$ contains a sample of denominator $d$ and another of
denominator $d+1$. They are distinct since the denominators are
coprime and both intervals lie in $(0,1)$. Their costs are at most
$2(d+1)^2$ in SC and on the planar FCC edge, by $p<q\le d+1$.
Thus the affine function on each interval vanishes throughout it.
The same proof gives cutoff $8(d+1)^2$ by transfer elsewhere.

At five equally spaced knots from zero to one the weights
$(1,-3,4,-3,1)$ give two interior zeros at $3/8,5/8$.
At six equally spaced knots the weights $(1,-2,1,-1,2,-1)$
give zeros at $2/5,3/5$ between opposite signs at $1/5,4/5$.
Both examples satisfy the two moments. The latter refutes the
sign implication at six knots.

\subsection{How many rows can a planar sublist use?}

\begin{proposition}\label{prop:planar-budget}
Suppose a list contains $k$ planar columns $(a,b,0)$ and has full
column rank using all three lattices through squared radius $T$
and $r$ arbitrary additional real rows. Put $m=k-r$. If $m\ge2$, then
\[
 m\sqrt{\log m}\le KT,\qquad K=(2(\log 4+4)+1)e\sqrt{18}.
\]
\end{proposition}
\begin{proof}
Put $A(T)=1+\sum_{1\le n\le T}b(n)$, where $b(n)$ indicates even
valuations at all primes congruent to three modulo four. Define
\[
 P_d(a,b,0)=\sum_{x^2+y^2=d}(ax+by)_+ .
\]
The SC row is $\sum_{z^2\le t} P_{t-z^2}$. The FCC and BCC rows
are either zero or the whole SC row since $t\bmod4$ determines
the number of odd coordinates. If a prime congruent to three
modulo four divides a sum of two squares, it divides both entries
as $-1$ is a nonsquare. Iteration gives $b(d)=1$ for every
represented $d>0$.
A dependence on the selected columns extends by zero to the entire
list. Since $P_0=0$, the pooled shell rank on these columns is at
most $A(T)-1$. Hence $m\le A(T)-1\le T$.

For $s>1$ write
$F(s)=\sum_{n\ge1} b(n)n^{-s}$. With $\chi$ the nonprincipal
character modulo four, Euler factors give
\[
 F(s)^2=\zeta(s)L(s,\chi)(1-2^{-s})^{-1}
             \prod_{p\equiv3\bmod4}(1-p^{-2s})^{-1}.
\]
The alternating series gives $L(s,\chi)\le1$. For $1<s\le3$,
the integral test gives $\zeta(s)\le 3/(s-1)$ and
$\zeta(2s)\le\zeta(2)\le3$. Thus $F(s)^2\le18/(s-1)$.
Taking $s=1+1/\log T\le3$ gives
\[
 S_b(T):=\sum_{1\le n\le T} b(n)/n\le e F(s)\le e\sqrt{18\log T}.
\]
Writing $\log n$ as a sum over prime powers gives
\[
 \sum_{n\le T} b(n)\log n
 \le 2\sum_{j\le T} b(j)\sum_{p^\nu\le T/j,\ \nu\ge1}\log p
 \le 2(\log4+4)T S_b(T).
\]
Indeed, for $p\equiv3\bmod4$ remove only even powers and count
their weights twice. For other primes remove all positive powers.
The last inequality uses Chebyshev's bound
$\sum_{p^\nu\le x,\ \nu\ge1}\log p\le(\log4+4)x$.
Indeed the prime powers in $(j,2j]$ contribute at most
$\log\binom{2j}{j}\le j\log4$ by the factorial valuation formula.
Summing up to the next power of two gives at most $2x\log4$.
Since $\log T\le\log n+T/n$, summation gives
$(A(T)-1)\log T\le(2(\log4+4)+1)T S_b(T)$.
Dividing by $\sqrt{\log T}$ proves the result by $2\le m\le A(T)-1\le T$.
\end{proof}

With one additional row and $k\ge4$ this gives
$k\sqrt{\log k}\le 4KT$ since $k\le2m$ and $k\le m^2$.
In particular no constant times $R^2+k$ suffices for arbitrary
$k$-family lists, even with one extra row. Take the planar families
from coprime pairs in $[1,\lfloor R/2\rfloor]^2$ and sort each pair.
There are $k\asymp R^2$ such families since the fraction of pairs
with a common divisor is at most $\sum_{j\ge2}j^{-2}<1$ and sorting
loses at most a factor two. Their cutoff is at least of order
$R^2\sqrt{\log R}$. Any fixed positive fraction of this list
gives the same obstruction.

\subsection{Planar ranks and disjoint six-column circuits}

For a planar vector $n$ append a zero coordinate and write $M(n)=(M_t(n))_{t\ge1}$.
Let $\mathcal D(X)$ be the set of positive integers at most
$X$ represented by two coprime squares (that is, sums of
squares of two relatively prime integers, allowing zero).
On the full planar edge $(a,b,0)$ of $J(R)$ the SC rank
through $T\le R^2$ equals $|\mathcal D(T)|$. The BCC rank
in the same range equals
\[
 \left|\mathcal D(T/4)\ \cup\
      \{d\in\mathcal D(T-1):2\mid d\}\right|.
\]
Indeed on all primitive unoriented planar rays through length
$R$ the matrix $|\det(n,z)|$ is invertible. A null combination
vanishes at all break rays, hence on the sectors between them
by linearity and evenness. Each gradient jump then forces
its own coefficient to vanish. Rotating the argument by a
right angle and restricting to invariants under signed
permutations preserves invertibility. Thus the disjoint
orbit sums at distinct primitive projected norms are
independent. In SC each such row first enters at its own
norm with nonzero coefficient, and all later contributions
from multiples and vertical lifts are scalar copies. In
BCC the even displacements give the SC rows at quadrupled
cost. Odd displacements have odd projected coordinates, so
their primitive norm is even, and each such row first
enters at cost $d+1$ by taking last coordinate $\pm1$.
This proves the formulas by triangular elimination.

\begin{theorem}[Many disjoint delayed circuits]\label{thm:six-delays}
For each fixed $\epsilon>0$ and all sufficiently large $R$
there are $\gg_\epsilon R^2$ mutually disjoint sets of six
planar families in $J(R)$ whose full-rank cutoffs exceed
$(4-\epsilon)R^2$ in SC and FCC and $(9-\epsilon)R^2$ in
BCC. Immediately before full rank the kernel has dimension
one and its generator has six nonzero coordinates. These
conclusions also hold with the site row.
\end{theorem}
\begin{proof}
Choose $0<\eta<\min(1/100,\epsilon/200)$.
Take primitive planar $u$ of mixed parity in a fixed closed
sector strictly inside $0<b<a$, of positive angle, with
$\eta R\le\|u\|\le1.1\eta R$. There are $\gg_\eta R^2$
choices by M\"obius inversion on odd divisors in one mixed
parity class (area times $\prod_{p>2}(1-p^{-2})/4$ with
$O(R\log R)$ boundary error). Choose $n$ with
$\det(u,n)=1$, both coordinates odd, $u\cdot n>0$, and
\[
          (1-5\eta)R\le\|n\|\le(1-2\eta)R .
\]
Indeed the determinant equation fixes the coordinate
opposite the odd entry of $u$ modulo two. Adding $u$
toggles the other coordinate, and the resulting step $2u$
changes the length by at most $2.2\eta R$ on the increasing
branch starting at a vector of length at most $2\|u\|+1$.
Choose one $n$ per $u$. Each triple $n,n+u,n-u$ consists
of primitive ordered interior planar directions, since the
angle between $u,n$ tends uniformly to zero. A common member
$w$ of two triples would give two solutions to
$\det(u,w)=1$ differing by less than $\|w\|$, hence identical.

Pair triples with equal $m=\|n\|^2$, discarding at most
one per norm. There are $o(R^2)$ possible norms since
no prime $3\bmod4$ divides a primitive sum of two squares.
Indeed exclude any finite set of these primes by the
Chinese remainder theorem and then enlarge it, using the
divergence of their reciprocal sum. To see the divergence,
divide the Euler product for $\zeta(s)$ by the product for
the nonprincipal character modulo four. As $s\downarrow1$
the denominator tends to $\pi/4$ by the alternating series,
whereas the logarithm of the ratio is
$2\sum_{p\equiv3\bmod4}p^{-s}+O(1)$.

For each triple put $L=n\cdot u$, $U=\|u\|^2$ and
$\Delta_u^2 M(n)=M(n+u)+M(n-u)-2M(n)$. Rotate the projected displacement
by a right angle and write it as $x=an+bu$ with integral
$a,b$, orienting the opposite pair so $a\ge0$. The pair
contributes $2(a-|b|)_+$ to $\Delta_u^2 M(n)$ by the determinant
equation. Central terms $b=0$ agree for both triples,
including all lifts by parity. For $b\ne0$, $|b|<a$,
the squared projected cost $a^2m+2abL+b^2U$ increases
with $b$ since $L>U$. At $b=1-a$ it increases with $a$
since $m>2L$. Thus the first off-center costs are
\[
 4m-4L+U\quad(\mathrm{SC}),\qquad
 4m-4L+U+1\quad(\mathrm{FCC}),\qquad
 9m-12L+4U+1\quad(\mathrm{BCC}).
\]
Indeed FCC needs an odd last coordinate at $(2,-1)$,
and BCC forces even $b$, first allowing $(3,-2)$ with
odd last coordinate. In both cases the next projected cost
differs by more than one for large $R$. These bounds
exceed the claimed thresholds by the choice of $\eta$,
using $L\le1.1\eta R^2$. The costs strictly decrease in
$L$ in this range since $U=(L^2+1)/m$. Equal $L$ would
give identical Gram matrices of unimodular bases, related
by a signed permutation, impossible for distinct ordered
centers. Thus the difference breaks at the lesser cost.

To check the last kernel, the two triples have angular
width $O(R^{-2})$ and their centers are separated by at
least $1/R$ by equal lengths and integrality. The hinge
function in Theorem~\ref{thm:farey} is affine in the gap.
This gap contains two slopes of length at most $4\eta R$.
At the lower center take two successive $n-ku$ with
longitudinal projection onto $u/\|u\|$ between $\eta R$
and $3.5\eta R$. Their angles exceed that of $n-u$
by the determinant sign, yet differ from the center by
only $O_\eta(R^{-2})$. No interior slope of either triple
has such short length since the center and each neighbor
form a unimodular pair. If the hinge is nonzero on the
gap, it has at most one zero there. The shortest-slope
argument of Theorem~\ref{thm:farey} applied to the gap
gives a unique shortest nonzero slope, contradicting
the SC equations through $(4\eta R)^2$ (use quadrupled
indices for both centered lattices). The two initial
coordinate moments are available in this range.
Hence the hinge vanishes throughout the gap. Its two
affine coefficients force the vector moments separately
on each triple, leaving only $\Delta_u^2 M(n)$ for each. The central
shell at $m$ in SC and FCC or $m+1$ in BCC forces their
difference. Finally the two centers have the same parity
pattern and all four neighbors have mixed parity, so the
site row kills the difference as well.
\end{proof}

\section{Recovery on one arithmetic progression}
\label{sec:one-progression}
Selecting shells periodically puts a periodic weight on the
dual points in the Poisson formula. We first show that this
weight preserves a marked coefficient and bound the first
transverse level at which a signal occurs. Applying the moment
argument of Section~\ref{sec:cutoff} with the longer periods
gives the first bound below. A shorter sampling interval gives
the second, which is stronger on the full ball. Throughout
this appendix $e(x)=\exp(2\pi i x)$.

\begin{theorem}[Uniform progression cutoff]\label{thm:progression-cut}
Let $P$ be odd and squarefree, $1\le P\le R$, and fix any
residue $a\bmod P$. Put $Q=P/\gcd(P,a)$. In any of the three lattices restrict the
deficit rows to $t\equiv a\bmod P$. With the notation of
Theorem~\ref{thm:cutoff}, positive nullity $r$ through $T$
on $p$ columns implies
\[
 T\ll_\varepsilon R^\varepsilon\min\left\{
 P^3\Lambda(P\kappa_1+p/r),\
 P^2\sqrt Q\,R^4(\sqrt Q\,R^2+p/r)\right\}.
\]
On $J(R)$ the selected class therefore spans through squared radius
$O_\varepsilon(P^2\sqrt Q\,R^{7+\varepsilon})$. The factor is $P^2$
for the zero class and at most $P^{5/2}$ uniformly.
\end{theorem}

\begin{proof}
The proof has two common steps and two choices of sampling length.
First we must show that a prescribed residue class leaves some
angular coefficient visible. Then we bound the cost of reaching a
level carrying such a coefficient. Only after these steps do the
two estimates diverge. In the first we allow every axial period
to grow by $P$. In the second we restrict the indices on each
progression before interpolating.

\paragraph{The mask and an isolated coefficient.}
It suffices to work in SC. By Lemma~\ref{lem:reduction}, quadrupling
shell indices transfers the SC result for class $4^{-1}a$ to class
$a$ in both centred lattices, preserving $Q$ since $P$ is odd. Let
\[
 f(k)=P^{-3}\sum_{\substack{z\bmod P\\z\cdot z=a\bmod P}}
             e(-k\cdot z/P).
\]
The masked Poisson sum uses dual points $k/P$ with weights
$f(k)$, by the finite Fourier expansion and evenness.
Index $q,d$ by the integral $k$ as in Lemma~\ref{lem:angular},
and denote by $b_f(q,d)$ the same weighted sum with each
point counted with factor $f(k)$.

At an odd prime $l\mid P$ the local factor for nonzero
$k\bmod l$ depends only on $k^2=k\cdot k$ modulo $l$.
Indeed insert the additive character for the norm constraint.
The zero multiplier gives zero, and completing the square
for every other multiplier proves the assertion, including
the unit scaling of the character in the Chinese remainder
theorem. With $\chi$ the quadratic character, this factor
is nonzero in the following cases, with equalities in the prime field:
\[
 a=0,\ k^2\ne0,\qquad\text{or}\qquad
 a\ne0,\quad k^2\in\{0\}\cup a(\mathbb F_l^\times)^2 .
\]
To see this, vanishing would force all counts by $k\cdot z$
to be equal by the prime cyclotomic polynomial. The total is
$l^2+l\chi(-a)$, while the zero slice for $k^2\ne0$ has
$l-\chi(-k^2)$ points for $a\ne0$ and
$l+(l-1)\chi(-k^2)$ for $a=0$. These counts follow by
diagonalizing the binary restriction, of determinant $k^2$
up to squares, and summing square roots using
$\sum_x\chi(x^2-c)=-1$ for $c\ne0$ (factor the difference
of squares). Summing the binary count for $z_1^2+z_2^2=a-z_3^2$
gives the ternary total. For isotropic nonzero $k$ the
restriction has rank one, so for $a\ne0$ the slice has
zero or $2l$ points.

For a nonzero real relation vector take the marked pair
of Theorem~\ref{thm:angular} at a maximal supported $m$,
choosing its determinant $\delta$ coprime to $P$. Replace $k$
by $k+sn$. Its squared norm as a polynomial of $s$ is
linear surjective modulo $l$ if $l\mid m$ since
$m k^2-(n\cdot k)^2=\delta$ is a unit. Otherwise it takes
$(l+1)/2$ values. Thus it meets the indicated nonvanishing
set even for $l=3$. Choose $s$ simultaneously by the
Chinese remainder theorem and make $n\cdot(k+sn)>0$.
Isolation still holds. Every contributing point has the
same norm and is nonzero modulo every $l\mid P$ by the
determinant. The common nonzero factor therefore preserves
this multiplicity.

\paragraph{A polynomial bound on the first level.}
We detail why the mask does not introduce a dependence on
the common multiple of the normal lengths. For an integral
lattice $L$ write $D_L=L^*/L$ and use the unitary matrices
\[
 F_L(x,y)=|D_L|^{-1/2}e(x\cdot y),\qquad
 B_L(x,x)=e(\|x\|^2)
\]
with $B_L$ diagonal. Put $L_0=P\Z^3$, $A=P\Z n$,
$K=P K_n$, $L=A\oplus K\subset L_0$. Regard $f$ as a
vector on $D_{L_0}$ by extending by zero off integral
classes. For any vector $v$ on this group form the matrix
$C_v$ on $D_A\times D_K$ by pulling back along
$L_0^*/L\to D_{L_0}$ and putting zero elsewhere. Then
\[
 F_A C_v F_K=C_{F_{L_0}v},\qquad
 B_A C_v B_K=C_{B_{L_0}v}.
\]
Indeed summing a character over $L_0/L$ gives zero off
$L_0^*/L$ and its order on that subgroup, precisely
the ratio of the square roots of the discriminant orders.
The second identity follows by orthogonality of the summands.

Contract with the column $\theta_K$ of planar coset theta
series with exponent $\pi i\tau\|x\|^2$. As in
Lemma~\ref{lem:firstq}, under the weight-one actions of
$S,T^2$ the vector $C_v\theta_K$ becomes respectively
\[
 -i F_A^{-1} C_{F_{L_0}v}\theta_K,\qquad
 B_A^{-1} C_{B_{L_0}v}\theta_K .
\]
In the square class of the chosen maximal length use
the common length parameter $M_0$ of that lemma.
Apply its maps $V$ from order $P^2m$ to $P^2M_0$ and
sum with weights $c_n\sqrt m$, calling the result $\Psi_v$.
These maps intertwine the inverse axial matrices by the
same geometric sum and diagonal calculation. For $v=f$
the component at $j\bmod P^2M_0$, $j>0$, has coefficient
$b_f(q,j/(P\sqrt{M_0}))/2$ at exponent $q$. Indeed the
axial label before lifting is $P n\cdot k\bmod P^2m$,
and translation by $Pn$ preserves the mask. Only this
square class contributes at that positive distance. Thus
$\Psi_f$ is nonzero.

The projective orbit of $f$ under $F_{L_0},B_{L_0}$ has
size at most $P^{84}$. On $(\Z/P^2\Z)^3$ the three basic
translations and three character multiplications generate,
with scalar $P^2$-th roots, a group of order at most $P^{14}$.
Fourier transformation interchanges translations and
characters up to inversion. The diagonal quadratic phase
conjugates a translation to itself times a character and
a scalar in this group by expanding the square. Conjugation
on the six generators determines a unitary up to scalar,
since a commuting matrix is diagonal and translation invariant.
There are at most $(P^{14})^6$ choices for the six images.
This proves the bound, also for the trivial modulus. Crucially
the group acts on the mask space for $L_0$, which is the same
for every normal. No factor involving $M_0$ enters the orbit size.

Take the tensor product of $\Psi_v$ over unit representatives
of this orbit. Each is nonzero by the transformation laws
and invertibility, and the product norm transforms with
weight the orbit size $s_0$ under $\langle S,T^2\rangle$.
All components have nonnegative exponents. Taking the three
translates $I,T,TS$ as in Lemma~\ref{lem:firstq} gives
weight $3s_0$ with invariant normalized norm. The third
translate is bounded at infinity by the same planar Gaussian
estimate. If $q_*$ is the first exponent of $\Psi_f$, the
first two translates together decay as $O(e^{-2\pi q_* y})$
for bounded real part. Comparing heights $y$ and $y/2$
at the normalized maximum as in that lemma gives
$q_*\le3s_0\log 2/(\pi\sqrt3)$, trivially also when $q_*=0$.
Thus the least occupied level $q_0$ is at most $P^{84}$.

\paragraph{Quantitative return.}
We give the parameter changes in the proof of
Theorem~\ref{thm:cutoff}. Take a nonzero integral kernel
vector of height $\mathcal H$. Every occupied level has
a positive axial weight. Indeed if the weight at zero is
nonzero, some square class contributes there. Its signed
axial distribution repeats at a common positive multiple
of the periods $P\sqrt m$ within this class, and different
classes cannot meet there. Evenness then gives the claim.
At positive $d$ all contributing points have the same
integer norm square $t=q+d^2$ and all lengths have the
same squarefree part. For $l\mid P$, $l\nmid t$, slicing
at $k\cdot z=v$ gives $l-\chi(-t)+l\chi(-t)\mathbf1_{v^2=at}$
points. The local factor is therefore
\[
 l^{-2}\chi(-t)\sum_{v^2=at\bmod l}e(-u_l v/l)
\]
for a unit $u_l$. It is common to all points. When nonzero
its modulus is at least $l^{-3}$, since two roots give
twice a cosine at distance at least $\pi/(2l)$ from a zero
in the angular variable. For $l\mid t$ the local factors
are rational multiples of $l^{-3}$ with integral numerators,
since multiplication of $k$ by any unit preserves the
factor and realizes every cyclotomic conjugation. Factoring
out the common terms before summation now gives
\[
 b_\infty(q_0)=\sup_d |b_f(q_0,d)|
       \ge P^{-3}.
\]
For $q$ of denominator $D$, put $K' =P\kappa_D$.
Lemma~\ref{lem:localmoment} holds with $K'$ in place of
$\kappa_D$. Indeed the progression periods $r'$ there
become $Pr'$ by translation by $Pn$. The sums of the
frequency counts grow by at most $P$, root spacings
are at least $(PR)^{-2}$ and the largest interpolation
node is at most $16P^2R^4$. The supported $d^2$ grid is
unchanged. Thus the node count is $K'R^{o(1)}$, the
coefficient cost is $\exp(K'R^{o(1)})$ and using four
times the frequency count on each progression preserves
the factor sixteen in the omitted tail. The same proof
works for the masked weights.

\paragraph{Returning to shell indices.}
Two factors of $P$ enter when passing from an integral dual
vector to the point $k/P$. Both its squared transverse distance
and its squared axial distance are divided by $P^2$. In contrast,
the spacing argument compares the original rational levels $q$.
It is useful to keep these scales separate.
Take $\alpha=\min(1/8,\varepsilon/4)$,
$Y=P\Lambda R^\alpha$, initially $T\le P^2Y^2$.
Use $s=\pi^2/(P^2 z)$ in the normalized masked transform
$s^2/\pi$ times the radial sum. Its dual expansion is
\[
 \sum_q e^{-qz}\sum_d b_f(q,d)(P^2s)I_{P^2s}(d)
\]
by scaling $I_s(d/P)$. In the maximum modulus step use
$\operatorname{Re}z\ge(1+q_0)^{-1}$ and $|z|\le R^{100}$,
multiplying by $\exp(q_0z+Ts)$. On the straight boundary
the first exponential has modulus at most $e$, and
$\operatorname{Re}s$ is bounded below by an inverse polynomial.
On the circular boundary $T|s|=O(1)$ and the dual sum
after removing the first exponential costs only
$\mathcal H R^{O(1)}$. Indeed the integration by parts
bound of the main proof has polynomial factors and the
level sum now has decay $e^{-(q-q_0)/(1+q_0)}$, still
summable with polynomial cost since $q_0\le R^{84}$.
To see the uniformity, group the levels in intervals of length
$1+q_0$ starting at $q_0$. Interval $j$, starting with $j=0$,
contains $O((1+q_0)R^4)$ levels, with multiplicity bounded by
$\mathcal H R^{O(1)}(1+q_0)^{3/2}(j+2)^{3/2}$ at each axial
distance since $|f|\le1$. After the axial sum the only series
left is dominated by $\sum_{j\ge0}(j+2)^{3/2}e^{-j}$.
At $z=Y(1+iw)$, $-1\le w\le1$, truncate at $q_0+1$.
The resulting band has modulus at most
\[
 \mathcal H R^{O(1)}\exp(-Yq_0-T/(P^2Y)),
\]
since $T/(P^2Y)\le Y$.

Choose the maximizing $e^{-Yq}b_\infty(q)$ in this band and use
$\nu=\lceil K'R^{\alpha/2}\rceil$. The amplitude proof
uses $P^2s=\pi^2/z$ and $\nu D/Y\ll R^{-\alpha/2}$.
The integration by parts estimate for any other level
uses $Y|q-q'|\ge K'R^\alpha$ since the denominators are
unchanged. The number of levels remains polynomial, so
the diagonal comparison of the main proof, now using
the norm bound at $q_0$, gives
\[
 T/(P^2Y)\ll \log(2R\mathcal H)+P\kappa_1R^{\alpha/2}.
\]
The same integer box argument gives $\log\mathcal H\ll
(p/r)\log R$ since the ceiling is polynomial. The resulting
bound is $o(P^2Y^2)$ by $p\le O(\Lambda)$ and
$\kappa_1\le\Lambda$. This removes the ceiling and proves
the first estimate for large $R$. For bounded $R$ only finitely
many masks and lists occur, and the isolated coefficient
and angular extraction of Lemma~\ref{lem:angular} give
finite separation for each.

\paragraph{A shorter sampling interval for the second estimate.}
We prove the axial moment lemma with cost
$K''=\sqrt Q\,R^2/D$ in place of $K'$. Use the notation of
Lemma~\ref{lem:localmoment}, writing $q=A/D$ and $F$ for
the squarefree factor called $f$ there. On a progression
$j=j_0+Dl$, $1\le j_0\le D$, the integer
$t(l)=(A+Fj^2)/D$ is a quadratic polynomial in $l$.
Partition by $S=\gcd(t(l),P)$ and the root $l_0\bmod S$,
$0\le l_0<S$, writing $l=l_0+Sn$. There are at most
$2^{\omega(S)}\gcd(S,F)$ roots, since for an odd prime
not dividing $F$ either the quadratic or the linear
coefficient is a unit (use $(j_0,D)=1$ when $D>1$).

On this subprogression retain in the weight only the local
factors for primes dividing $S$. The result $W(n)$ is a
sum of periodic functions of periods at most
$B=\lfloor R/\sqrt{DF}\rfloor$, since shifting $n$ by
the old period translates the point by $S$ times its normal.
At each prime $p_0\mid L=P/S$ impose the indicator $A_{p_0}$
of $t(l)\ne0\bmod p_0$ and $at(l)$ a square, allowing
zero as a square. On the accepted indices the actual
weight is $W(n)$ times a common scalar of modulus between
$P^{-3}$ and one. Values outside this mask are set to
zero in this piece, with the other gcd classes treated
separately. Discard empty masks.

Each nonempty local indicator has density bounded below by
an absolute positive constant. Its Fourier coefficients, normalized
by $1/p_0$, satisfy for $h\ne0\bmod p_0$
\[
 |\widehat A_{p_0}(h)|\ll
 \begin{cases}
 p_0^{-1}&p_0\mid a,\\
 p_0^{-1/2}&p_0\nmid a .
 \end{cases}
\]
Indeed write $\ell=p_0$. If $\ell\mid a$, only the at most two
roots of $t$ are deleted. Otherwise the indicator is
$(\mathbf1_{t\ne0}+\chi(a)\chi(t))/2$, with $\chi$ the quadratic
character modulo $\ell$. Constant and repeated-root polynomials
give constant indicators away from at most one point. For a linear
polynomial the character sum has mean zero and the nonzero
frequencies give quadratic Gauss sums of modulus $\sqrt\ell$
before normalization, by squaring and using orthogonality.

In the remaining case write $t(l_0+Sn)=A'(n+s)^2+C'$ with
$A'C'\ne0$ in the prime field. The character sum at frequency zero is
$-\chi(A')$, proving the density bound by nonemptiness for the
small primes. For $h\ne0$ shift $x=n+s$, which changes only the
phase. Replace $\chi(A'x^2+C')$ by the number of solutions to
$y^2=A'x^2+C'$ minus one. Write $e_\ell(v)=e(v/\ell)$.
Insert additive orthogonality with multiplier $u$ on $A'x^2+C'-y^2$
and complete squares in $x,y$. The zero multiplier vanishes.
If $G=\sum_x e_\ell(x^2)$, then $\overline G=\chi(-1)G$
and $|G|^2=\ell$ by the invertible change to $x-y,x+y$.
Thus the product of the two Gauss factors divided by $\ell$ is
$\chi(-A')G^2/\ell=\chi(A')$. This gives
\[
 \sum_{x\in\mathbb F_\ell}\chi(A'x^2+C')e_\ell(-hx)
 =\chi(A')\sum_{u\in\mathbb F_\ell^\times}
 e_\ell\bigl(C'u-h^2/(4A'u)\bigr).
\]
Both $C'$ and $-h^2/(4A')$ are units and $\ell$ is odd. Weil's
bound for Kloosterman sums \cite[Theorem~1]{harcos2015} gives
modulus at most $2\sqrt\ell$, proving the estimate.

Here is the sampling argument, including frequencies whose
denominators share factors with $L$. Expand $W$ in rational
frequencies of reduced denominator $b\le B$. For each
$p_0\mid L$ separate the $p_0$-primary component of each
frequency modulo one, holding the other components fixed.
Leave the constant in this variable alone. On terms of
primary order at least $p_0^2$ multiply by $A_{p_0}$,
which preserves that order. For the part $V$ of exact
order $p_0$ replace it by
$A_{p_0}(V-\mu)+\mu$, where $\mu$ is its mean on accepted
residues. The first term has mean zero and the second
drops this prime. These linear operations act on separate
variables, never increase denominators and preserve accepted
values. Group the resulting terms as $W_E$ by $E=(b,L)$.
Then $W_E$ is supported on the accepted residues for all
primes dividing $E$.

Write $A_J=\prod_{p_0\mid J} A_{p_0}$ for $J\mid L$.
In the squared norm of $\sum_E W_E$ on the accepted
indices, the pair $E,E'$ needs only the factor $A_J$ with
$J=L/\operatorname{lcm}(E,E')$. All frequencies in both
parts have denominators prime to $J$. The constant
Fourier term of $A_J$ contributes on the diagonal at
least $N R^{-o(1)}$ per unit coefficient square on $N$
consecutive indices. For the error group its frequencies
by reduced denominator $d\mid J$, including $d=1$ but
excluding the true diagonal. By the Chinese remainder theorem
only primes dividing $d$ contribute nonconstant local factors.
Precisely those among them dividing $Q$ require the square-root
estimate. Thus each coefficient is bounded by
$R^{o(1)}\sqrt{\gcd(d,Q)}/d$, absorbing a constant per prime.
For fixed input frequency $\lambda$, the shifted frequencies
$\lambda'+h/d$ are all distinct modulo one for reduced
$h/d$ at fixed $d$, since $d$ is coprime to both original
denominators. They are separated from one another and
from $\lambda$ by at least $1/(dB^2)$. Ordering by distance
from $\lambda$ and summing the geometric series bounds gives
$O(dB^2\log(2dB))$ before the coefficient factor. The same
argument works with the two inputs interchanged. Both absolute
row and column sums of the error are therefore bounded by
$R^{o(1)}B^2\sqrt{\gcd(L,Q)}$, including the divisor choices.
This bounds the operator norm as well. Consequently for any fixed
$\rho>0$ the first
\[
             N=\left\lceil R^\rho B^2\sqrt{\gcd(L,Q)}\right\rceil
\]
indices give a lower squared norm bound of $NR^{-o(1)}$
times the sum of coefficient squares. By Cauchy--Schwarz
on the at most $B^2$ frequencies, and the common scalar
bound, the supremum of the actual masked sequence on
this piece is at most a polynomial in $R$ times the
maximum on its first $N$ indices.

Use the first $4N$ indices per piece as interpolation nodes,
retaining only the accepted indices. The total count is
at most
\[
 R^{\rho+o(1)}\frac{R^2}{D}
 \sum_{S\mid P}\sqrt{\gcd(P/S,Q)}
 \sum_{F\le R^2/D}\frac{\gcd(S,F)}F
 \le R^{\rho+o(1)}K'',
\]
since $\gcd(P/S,Q)\le Q$ and the inner sum is at most
$\tau(S)(1+2\log R)$ by summing over divisors.
This includes the $R^{o(1)}$
choices of $j_0$. On each piece the first $N$ values of
$x=Fj^2/D$ are at most $FDS^2 N^2$, and after $4N$ they
exceed sixteen times that bound. Thus the omitted-tail
proof of Lemma~\ref{lem:localmoment} applies with
$\rho=\eta/8$, $J=\lceil K'' R^{\eta/2}\rceil$ there.
All nodes are polynomially bounded with spacing at least
one, the interpolation cost is $\exp(K''R^{\rho+o(1)})$,
and the factor $16^{-J}$ absorbs this cost and the
polynomial supremum loss.

Finally take $Y=\sqrt Q\,R^{4+\alpha}$ and
$\nu=\lceil K''R^{\alpha/2}\rceil$ in the Gaussian comparison.
Now $Y|q-q'|\ge Y/(DR^2)=K''R^\alpha$ and
$\nu D/Y\ll R^{-2-\alpha/2}$. The comparison gives
$T/(P^2Y)\ll\log(2R\mathcal H)+\sqrt Q\,R^{2+\alpha/2}$.
Under the temporary ceiling $T\le P^2Y^2$ the box argument
gives $\log\mathcal H\ll(p/r)\log R$. The right side is $o(Y)$
even at $Q=1$ since $p\ll R^3$. Thus positive nullity at
$\lfloor P^2Y^2\rfloor$ is impossible for sufficiently large $R$.
For bounded $R$ the first estimate suffices.
This proves the second estimate and hence the theorem.
\end{proof}

\section{The angular information retained by periodic shell weights}\label{sec:mask-information}
Appendix~\ref{sec:one-progression} used every transverse
denominator. We now ask what happens if one combines many
periods but discards the large denominators in each transform.
The answer depends on the different ways of embedding the
same plane lattice in $\Z^3$. All statements in this appendix
concern auxiliary angular rows in SC. Continue to write $e(x)=\exp(2\pi i x)$.
\subsection{The sign action}
Use all primitive families at a fixed squared length $m$.
Let $P(m)$ be the set of odd primes dividing $m$, and put
$G_m=\{\pm1\}^{P(m)}$. Identify this group with roots of unity
$u^2=1\bmod m$ by using one sign at each full odd prime power
$p^e\Vert m$. The factor at two is trivial since $4\nmid m$.
For $m=1$ all residue groups here are trivial.

To define the action, write $K=n^\perp\cap\Z^3$ and choose $v$ pairing to one
with $n$. Then $\beta=v-n/m$ generates $K^*/K$ since it has
order $m$ by primitivity and this quotient has order $m$.
Its squared norm is $-1/m$ modulo one. Replace $\Z^3$ by
\[
           (K\oplus\Z n)+\Z(u\beta+n/m).
\]
The new generator has integral squared length since
$u^2\equiv1\bmod m$, pairs integrally with $K\oplus\Z n$,
and has order $m$ modulo that sublattice of covolume $m$.
Thus the new lattice is integral of covolume one and isometric
to $\Z^3$. Indeed in dimensions three and two a ball of radius
just below $\sqrt2$ has volume greater than two to the dimension.
By Minkowski's convex body theorem there is a unit vector,
which splits off orthogonally by integrality. Repeat in the
orthogonal complement. The vector
$n$ is primitive there, and the perpendicular plane lattice is
still $K$. Its new generator class is $u\beta$. The construction
does not depend on the lift, the sign of the original normal,
or the identification with the cubic lattice. Indeed changing
the normal sign negates both terms of the extra generator, and
integral orthogonal maps are signed permutations. The construction
composes by multiplication, with the simultaneous minus sign
acting trivially. All normals with isometric $K$ form one orbit,
since the two generator classes must differ by such a unit by
their norms.

Write $U_u$ for this permutation on coefficient vectors. For
$J\subseteq P(m)$ let $V_{m,J}$ be the simultaneous eigenspace
with character $\chi_J(u)=\prod_{p\in J}u_p$. These spaces give
an orthogonal decomposition by commuting involutions. Odd $|J|$
gives zero. On each orbit a character occurs once if trivial on
the stabilizer and otherwise is absent, by transporting one value
around the orbit.

For the vector $\theta_m$ of Lemma~\ref{lem:firstq} we have
$\theta_{m,h}(U_u c)=\theta_{m,uh}(c)$ by projection of
the plane at offset $h$ onto $K+h u\beta$ in the new
embedding. In particular a flip at $l^e\Vert m$ fixes
every offset divisible by $l^e$, so these components vanish
on $V_{m,J}$ whenever $l\in J$.

\subsection{Exactly which denominators can periodic masks replace?}

\begin{theorem}[Joint angular kernel]\label{thm:mask-kernel}
Let $\mathcal P$ be any nonempty collection of odd positive
periods, and $D\ge1$. For each $P\in\mathcal P$ use all
periodic scalar weights on the SC shell index modulo $P$.
In their Poisson transforms keep all angular rows indexed
by the integral dual vector $k$ with
$\operatorname{den}(q)\le D$, at all axial distances and
transverse levels. On $J(R)$ the joint kernel is exactly
the sum of the spaces $V_{m,J}$ satisfying
\[
       \prod_{\substack{l\in J,\ l\Vert m\\ l\nmid P}}l>D
                 \qquad\text{for every }P\in\mathcal P .
\]
Here the product is over odd primes and $\operatorname{den}$
denotes reduced denominator. The transverse coordinate of
the actual dual vector $k/P$ is $q/P^2$.
For every fixed $\epsilon>0$ and sufficiently large $R$
the same kernel is obtained already with
$q\le P^2R^{2+\epsilon}$ and $0<d\le PR^2$ at period $P$.
\end{theorem}
\begin{proof}
\textit{Removing the mask.}
We first identify the ordinary rows obtained by varying the masks.
The denominator condition then excludes some sign characters.
To prove that these are the only losses, we isolate the largest
remaining squared length by its axial frequencies and recover a
nonzero coefficient there by Fourier inversion.

Work initially with all levels and axial distances. Use $(q,d)$
for the pair attached to $k$ and $(q',d')$ for the pair after
dividing $k$ by a common factor.
First the observed span is exactly that of ordinary $b(q,d)$
with $\operatorname{den}(P^2q)\le D$ for some allowed $P$.
The constant mask at period $P$ picks out $P\mid k$,
giving every such row. Conversely decompose a mask into
additive characters. A character of reduced denominator
$s\mid P$ has Fourier support on $k=(P/s)v$ by translation
in the primal variables. Completing three squares modulo
the odd $s$ gives a scalar depending only on $\|v\|^2$
and the character. This norm is fixed at an angular pair,
so the row is proportional to the ordinary row at
$(q',d')=(q/(P/s)^2,d/(P/s))$.
Since $P^2q'=s^2q$, its denominator divides that of $q$.
Conversely a constant mask reaches an ordinary pair $(q',d')$
at integral indices $(P^2q',Pd')$. This explains the two factors
of $P$ in the level window and the single factor in the axial window. Complex characters here amount
to taking real and imaginary parts.

\paragraph{Which characters are invisible?}
At offset $h$ on length $m$, the selection condition is
$\operatorname{den}(P^2 h^2/m)\le D$. For a character $J$
the observable offsets must also satisfy $l^e\nmid h$
for each $l\in J$, $l^e\Vert m$, by the flip just described.
Among such offsets the
minimum denominator is the displayed product. Indeed take
valuation $e-1$ on $J$ and $e$ at every other prime of $m$.
Thus the indicated spaces are invisible even with length
labels.

\paragraph{Separating the largest remaining length.}
For the converse use just the constant masks in the stated
window. Subtract all invisible components from a kernel
vector and suppose something remains. Choose maximal supported
$m=\ell r^2$ with $\ell$ squarefree and a nonzero character
component $J$ there. Put
\[
 G=\prod_{p\in J,\ p\Vert m}p,\qquad
 h_*=\ell r/G,\quad L=Gr,\quad h_*L=m .
\]
Choose a period with $G/(G,P)\le D$. For ordinary axial
distances $d=j\sqrt\ell/G$, $j\ge1$, every contributing
level has $\operatorname{den}(P^2q)=
\operatorname{den}(P^2d^2)\le G/(G,P)$. At fixed
$q\le R^{2+\epsilon}$ the combined multiplicity divided
by two as a function of $j$ is the sum, over supported
$m'=\ell r'^2$, of the corresponding theta coefficients
at offset $\ell r'j/G$ weighted by $\sqrt{m'}$.
These sequences have periods $Gr'$. The first
$G\sum_{r'\le r}r'$ indices have $d\le R^2$.
Indeed $j\sqrt\ell/G\le\sqrt\ell\,r(r+1)/2\le m$ in this range.
A sequence of period $Gr'$ uses at most $Gr'$ roots of unity.
After merging coincident roots, the number of consecutive zero
values therefore covers all distinct frequencies. Their Vandermonde
matrix is invertible, so each frequency coefficient vanishes.
A frequency of exact order $L$ requires $L\mid Gr'$, hence $r\mid r'$.
By maximality only $r'=r$ can supply it.

\paragraph{From a finite window to all exponents.}
Thus on the theta vector $\theta_m$ the projection onto
indices $h_*j$ and primitive frequencies in $j\bmod L$
vanishes through $R^{2+\epsilon}$. This is the intersection
of the eigenvalue-one space of $\mathsf{T}(0,L)$ and the primitive
$L$-th root eigenspaces of $\mathsf{T}(h_*,0)$, where on indices modulo
$m$ we define
\[
 (\mathsf{T}(x,y)v)_j=e((yj+xy/2)/m)v_{j+x}.
\]
The two operators commute since $h_*L=m$. Conjugation by
$F_m$ and $B_m$ of Lemma~\ref{lem:firstq}, in the convention
$V^{-1}\mathsf{T} V$, acts by unimodular substitutions on $(x,y)$.
Indeed the Fourier transform interchanges translation and
modulation up to a sign. Since the phase of $B_m$ is
$e(-j^2/m)$, expanding the square gives
$B_m^{-1}\mathsf{T}(x,y)B_m=\mathsf{T}(x,y-2x)$.
The conjugate projectors for the first condition are indexed
by primitive pairs modulo $2h_*$ up to unit multiplication,
and for the second by such pairs modulo $2L$. Indeed the
conjugations act by unimodular substitutions and
$\mathsf{T}(x,y)^b=\mathsf{T}(bx,by)$, with unit powers preserving the
specified eigenvalues as sets. Primitive pairs modulo $s$
have free unit action and give $s\prod_{p\mid s}(1+1/p)$
classes by counting prime by prime. Thus the joint projector
has at most $m^{1+o(1)}$ conjugates, since the two counts
multiply to at most $(2h_*)^{1+o(1)}(2L)^{1+o(1)}$
and $h_*L=m$. If the projection is
nonzero as a function, every conjugate projection of $\theta_m$
is nonzero by the transformation laws. Tensor all these
projected vectors. The generators permute them up to unitaries,
and the original factor alone supplies decay
$O(\exp(-\pi R^{2+\epsilon}y))$ at infinity. As in
Lemma~\ref{lem:firstq}, tensor with the translates by $T,TS$
and compare heights $y,y/2$ at the normalized maximum.
This would require
$e^{\pi R^{2+\epsilon}\sqrt3}\le 2^{O(m^{1+o(1)})}$.
Hence the projection vanishes identically.

\paragraph{Returning to a marked exponent.}
Apply inversion to this identity. Fourier orthogonality in
$j\bmod L$ yields $\sum_{k\equiv a\bmod L}\theta_{m,k}=0$
for every unit $a\bmod L$, summing over $k\bmod m$.
These equations are invariant under the local signs, so
also hold on the $J$ component. Take the marked exponent
of a family with nonzero coefficient in that component
as in Theorem~\ref{thm:angular}. It is $A/m$ with
$(A,m)=1$ and occurs at a unit index $k$. The coefficient
there is nonzero by Lemma~\ref{lem:extension}. All possible
indices satisfy $k^2\equiv-A\bmod m$, so they differ only
by local signs. Among indices congruent to $k\bmod L$ these
signs must be positive at every prime in $J$, since each
divides $L$. Thus all contributing coefficients agree,
contradicting the zero sum. This proves the finite converse
even across length blocks.
\end{proof}

\paragraph{A common obstruction for all small periods.}
For some absolute $c>0$, even all odd periods having only
prime factors below $cR^2$ leave joint nullity at least
$R^{3-o(1)}$ at $D=cR^2$. Indeed take primes
$cR^2<l<R^2/6$ and $m=6l$. There are $\gg R^2/\log R$
such primes for sufficiently small $c$ by the Chebyshev
bounds. At each such $m\equiv2\bmod4$ there are
$R^{1-o(1)}$ or more families by the primitive representation
bound following Theorem A.2 in Zhang's appendix
to \cite[p.~17]{aka2015}. This bound is ineffective.
All but $m^{o(1)}$ families belong to two-element orbits.
Indeed if an additional sign fixes the family, $K$ has
an isometry beyond $\pm I$ by its induced action on $K^*/K$.
In a reduced basis with Gram entries $2|B|\le A\le C$
(diagonal $A,C$), this requires $B=0$, $2|B|=A$ or
$A=C$. Otherwise completing the square shows the shortest
vector is unique up to sign, and a reflection fixing it
requires $2B/A$ integral. In the three exceptional cases
$AC-B^2=m$ has $O(\tau(4m))$ possibilities by factoring
$m$, $4m=A(4C-A)$ or $m=(A-B)(A+B)$ respectively.
Each plane gives at most two families by the sign action.
Thus on each two-element orbit the difference
has character $\{3,l\}$, invisible by the theorem. On
the other hand period $l$ alone reduces the required cap
on this block to at most three. This obstruction concerns
truncation of dual denominators, not recovery using complete
progression data.

\section{Plane coordinates for delayed responses and matrix products}
\label{sec:short-plane-transform}
For a full ball there is a way to put the nonsmoothness in two
variables while retaining the shell index exactly. We change
columns before grouping lattice points. The resulting functions
are linear on planar cones and have an integer inverse at their
vertices. This representation lets us prescribe finite delays
and compute matrix products without constructing a dense array.

\begin{theorem}[Integral cone coordinates]\label{thm:cone-coordinates}
On $J(R)$ keep the axis column $100$. For every other ordered
representative $n$ one can choose nonzero nonnegative integral
parents $u,v$ with
\[
 n=u+v,\quad h=u\times v\ \text{primitive},\qquad
 m=\|h\|^2\le 2\|n\|/\sqrt3 .
\]
Both parents are primitive and strictly shorter. Replace column
$n$ by the nonnegative column
\[
                  D_t(n)=M_t(u)+M_t(v)-M_t(n)
\]
using parent families, including both copies if they coincide.
This is unimodular on every full ball, with maximum absolute
column sum at most three and inverse column sums in absolute
value at most $2\sqrt3 R$. It works for all three lattices
and every row selection.

Fix one sign for each $h$, interchanging the parents when needed.
On the plane lattice
$K_h=h^\perp\cap\Z^3$ define
\[
    B_n(ju+iv)=\min(j,i)_+,\qquad
    F_h=\sum_{n\ {\rm assigned\ to}\ h} c_n B_n .
\]
Here the positive part is taken after the minimum. The new
coefficients other than the axis satisfy the exact identities
\[
 \sum_{n\ne100}c_nD_t(n)=2\sum_h\sum_{z\in V_t} F_h(h\times z),
 \qquad
 c_n=F_h(n)-F_h(u)-F_h(v).
\]
In SC the three arguments on the right can each be lifted to a
displacement of squared norm at most $\|n\|^2$. The plane and
argument labels are auxiliary and are not given by a shell sum.
\end{theorem}
\begin{proof}
Put $N=\|n\|\ge\sqrt2$. Take a shortest nonzero vector $h$ in
$K_n$, with a fixed rule for ties. A reduced basis of this
lattice has area $N$ and angle with sine at least $\sqrt3/2$,
so $m\le2N/\sqrt3<N^2$. Complete $n$ to a basis of $K_h$,
possible by primitivity. By orienting and translating the second
vector we obtain $u$ with $u\times n=h$ and
$0\le n\cdot u<N^2$. Then $u$ is within distance
$\sqrt m/N<1$ of the segment from zero to $n$, at its orthogonal
projection. By integrality each coordinate lies between zero and
the corresponding coordinate of $n$. Thus $v=n-u$ also has
nonnegative coordinates. Both vectors are nonzero and strictly
shorter, and $u,v$ form a basis since their cross product is $h$.
Recursive substitution now gives an integral triangular inverse.
The tree for a column has exactly $\|n\|_1$ axis leaves by
additivity of the coordinate sum and $\|n\|_1-1$ internal nodes.
This proves the inverse bound even after sorting the parents.

For each opposite displacement pair, the triangle defect vanishes
unless the two dot products have strictly opposite signs. Orient
a contributing pair so $u\cdot z=i>0$, $v\cdot z=-j<0$.
Its defect is $2\min(i,j)$ and $h\times z=ju+iv$. This gives
the first identity. In the interior of this cone every integral
point has $i,j\ge1$, so by nonnegativity its shortest point is
uniquely $n$. The only rays of change of linear formula of $B_n$
are those through $u,n,v$. Another function on this plane
indexed by a shorter normal has no such ray inside this cone,
hence is linear on the closed cone. One indexed by a longer
normal, or a different normal of equal length, vanishes at all
three arguments by the same shortest point property in its
own cone. The value of $B_n$ at the three arguments is $1,0,0$.
This proves the second identity.

The map $z\mapsto h\times z$ carries $\Z^3$ onto $K_h$.
Indeed for $w\in K_h$ choose integral $x$ with $h\cdot x=1$
and take $z=w\times x$. All lifts differ by multiples of $h$.
The shortest has squared norm at most
$\|w\|^2/m+m/4$. For $\|w\|\le N$ this is at most $N^2+1/4$
since $1\le m\le2N$ and $N^2/m+m/4$ is decreasing there.
Round down.
\end{proof}

\subsection{Finite delays on the actual column space}
Theorem~\ref{thm:progression-cut} concerns eventual recovery.
Here we construct responses supported only on multiples
of a prescribed modulus over a finite interval. Write $M(n)$
for the sequence $(M_t(n))_{t\ge1}$, identified with its
generating series in $X$.

\begin{proposition}[Localizing a marked ray]
Let $h,z$ be integral with $n=h\times z$ primitive and
$\|h\|<\|n\|$. Choose $u\times n=h$, $0\le u\cdot n<\|n\|^2$
and $v=n-u$. For an integer $c\ge1$ put
\[
 L_c(h,z)=M(u+cn)+M(v+cn)-(2c+1)M(n)
\]
in SC, with signed permutations understood. Through
$T\le c^2\|n\|^2/\|h\|^2$ its series agrees with
\[
 2\sum_{g\ge1,k\in\Z}gX^{\|kh+gz\|^2}.
\]
\end{proposition}
\begin{proof}
Since $n=h\times z$ is primitive, so is $h$. The parents
exist by the basis argument of Theorem~\ref{thm:cone-coordinates},
which here uses only $\|h\|<\|n\|$.
After signed permutations they are coordinatewise between
zero and $n$ by the strict distance bound. Both shifted
parents are primitive by crossing with $n$. Orient a
contributing opposite displacement pair so the shifted
parents have positive and negative dot products respectively.
Write the unshifted products as $i,-j$. Then $i,j$ are
positive and $\min(i,j)>c|i-j|$ if they differ. In that
case the cross product of $h$ with the displacement is
$ju+iv$, of norm strictly greater than $c\|n\|$,
impossible in this window. For $i=j=g>0$ the pair
contributes $2g$ and the lifts are exactly $kh+gz$.
\end{proof}

\begin{proposition}[Delay supported on multiples of a prescribed modulus]
Fix odd squarefree $P>1$. For arbitrarily large $b$ there
is a combination of actual SC columns of length $O_P(\sqrt b)$
whose first nonzero shell is $bP^2$, with value
$2\mu(P)P\varphi(P)$. By increasing the length allowance
to $O_P(\sqrt{T})$ for any $T\ge bP^2$, one can keep this
first value and arrange that every nonzero shell through $T$
is divisible by $P$.
\end{proposition}
\begin{proof}
Choose primitive $h=(1,A,B)$ with $P\mid m=\|h\|^2$,
possible by the Chinese remainder theorem since squares and
minus one minus squares each occupy more than half of each
prime field. Choose a basis $u,v$ of $K_h$ and $z=u+Nv$
such that $w=h\times z$ is primitive. Indeed for each prime
dividing $m$ avoid the at most one residue of $N$ for which
$z$ is proportional to $h$, using $u\times v=\pm h$.
For other primes proportionality is impossible since
$z\perp h$ and $z$ is primitive. At each odd prime dividing
$P$ the radical of $h^\perp$ is the line of $h$, with
nondegenerate one-dimensional quotient. Thus $b=\|z\|^2$
is coprime to $P$. Take $b>mP^2$ arbitrarily large.

For each $d\mid P$ and $0\le r<d$ we need a primitive
embedding of the pair $dh,z+rh$ with its Gram matrix
unchanged. For each prime $l\mid d$, the plane perpendicular
to $z+rh$ modulo $l$ is nondegenerate and contains the
isotropic line of $h$. Choose $t_l$ on the other isotropic
line, so $t_l\cdot h\ne0\bmod l$ (subtract a multiple
of $h$ from a vector pairing to one to make it isotropic).
Lift to norm divisible by $l^2$ by adding $l$ times a
vector with prescribed dot product, and arrange $t_l=0$
modulo the other primes dividing $d$. Set
\[
 K=\{x\in\Z^3:t_l\cdot x=0\bmod l\ (l\mid d)\},
 \qquad \mathcal L=K+\sum_{l\mid d}\Z t_l/l
\]
where the indices in both expressions are prime. This lattice
is integral by the congruences, and
$[\Z^3:K]=[\mathcal L:K]=d$, with
$\mathcal L\cap\Z^3=K$ by distinct denominators. It is
isometric to SC. Indeed in dimensions three and two a ball
of radius just below $\sqrt2$ has volume greater than two
to the dimension, so Minkowski's theorem gives a unit vector
in an integral unimodular lattice. Split off that vector
orthogonally and repeat.

Both vectors of the pair belong to $K$. Their cross product
$dw$ is primitive in $\mathcal L$. For $l\mid d$,
$w$ modulo $l$ is a nonzero multiple of $h$ by perpendicularity
to $h,z$, so $(d/l)w\notin K$. For other primes use
$d\mathcal L\subset\Z^3$ and primitivity of $w$.
Transport the pair isometrically to SC. The ratio of squared
cross product length to squared first length is $b$.
Thus localization with $c=\lceil\sqrt{T/b}\rceil$ gives
twice the series of
\[
         m(da+rg)^2+bg^2,\qquad a\in\Z,\quad g\ge1,
\]
with weight $g$, using lengths at most
$(c+1)P\sqrt{mb}$. Sum with coefficient $\mu(d)$ over
these pairs. For each $g$ with $l\nmid g$ for some prime
$l\mid P$, pair $d$ and $ld$ for $l\nmid d$. For each
integer $k=da+rg$, the congruence $k\equiv rg\bmod d$
has exactly one lift of $r$ modulo $ld$ satisfying it
modulo $ld$. All such terms cancel. The remaining $g$
are multiples of $P$, so the norm is divisible by $P$
and at least $bP^2$. At equality $g=P,k=0$ every residue
contributes, giving $2P\sum_{d\mid P}\mu(d)d
=2\mu(P)P\varphi(P)$.
\end{proof}

\subsection{Computing the matrix and transpose products}\label{subsec:batched}

The raw matrix $A$ and its transpose admit the same short
plane organization without the parent change. Assign each
normal $n$ to a shortest primitive $h\perp n$, including the
axis, and use the lift $z$ of $w$ minimizing $\|z\|$.
Store the sum of $c_n(n\cdot z)_+$ over the assigned normals
and over all such $w$ at fixed
\[
           (m,\ell,t_0)=(\|h\|^2,|h\cdot z|,\|z\|^2).
\]
There is one lift per $w$ in this step, breaking ties arbitrarily.
As $n\perp h$, the weight is independent of the lift. For
each $(m,\ell)$ convolve the resulting array in $t_0$ with
$\sum_{k\in\Z}X^{mk^2+2\ell k}$, then add. This counts both
minimizers when $2\ell=m$. Central symmetry gives the required
half absolute sum. FCC keeps even rows and BCC keeps rows
divisible by four or congruent to three modulo eight, by
squares modulo four and eight.

For a list of distinct families the work outside convolution is
$O((R^3+R^2T)\log(2RT))$ elementary arithmetic and comparison
steps. Indeed, planar bases follow from B\'ezout and nearest
integer reduction. After reducing the longer vector against
the shorter $u$, a new shorter vector $v$ either has squared
length at most $\|u\|^2/2$ or the next reduction cannot
shorten below $\|v\|$, since $2|u\cdot v|\le\|u\|^2$.
This gives logarithmically many reductions from polynomial
initial sizes. Sort the normals within each plane on the line
$n_1=1$ after rescaling. Positivity is an interval there,
so a binary search and vector prefix sums evaluate its weight.
In a reduced basis $u,v$ of $K_h$ the coordinate bounds for
$\|w\|^2\le mT$ are $2\sqrt{mT}/(\sqrt3\|u\|)$ and the
analogous bound with $v$, by the angle bound. Their rectangle
contains $O(\sqrt m\,T)$ candidates since the area of the
basis is $\sqrt m$. There are $O(R^{3/2})$ possible $h$
and $m=O(R)$. Transposition reverses the arrays before and
after convolution and replaces each interval query by adding
a weighted lift to an interval via its two endpoints.

There are $O(R^2)$ convolutions of length $T+1$. Over a field
supporting a power-of-two transform of length between $2T+1$
and $4T+2$, these fit the same operation bound by radix two
evaluation and inversion. At cubic cutoff this costs
$O(R^5\log R)$ operations versus order $R^6$ dense entries.
The integer implementation instead packs positive and negative
parts separately, with base exceeding the maximum absolute
input times the kernel mass. Thus no carries mix coefficients.
This is an exact product algorithm, without a rank guarantee.

\section{Stability of Gaussian measurements}\label{sec:gaussian-stability}

The proof of Theorem~\ref{thm:cutoff} detects a nonzero transform.
How small can that signal be if the shell coefficients are unknown?
We study the linear map on coefficient space. The binary inputs
below need not be facet weights of individual crystals.

We now allow every positive real scale. We can subtract a long
initial segment of exact shell data, reset the origin of the
exponential there and still obtain exponential instability.
We include all orders of differentiation in the natural Cauchy
normalization. Put $p=|J(R)|$ and write
$A_t^L(c)=\sum_n c_n M_t^L(n)$. For an integer $U\ge0$ define
\[
 G^L_{a,b}(s;c)=\sum_{t>U}A_t^L(c)e(at/b)\exp(-s(t-U)),
 \qquad e(y)=\exp(2\pi i y).
\]
Here $a$ is any integer and $b$ is a positive integer.

\begin{theorem}[Uniform Gaussian obstruction]\label{thm:all-scales}
There are absolute constants $\rho>0$ and $C_0>0$ with the
following properties for sufficiently large $R$. Take
$0\le U\le \rho p/\log R$. Specify finitely many triples
$(b,K,N)$ of positive integers with $N\ge C_0\log R$.
For $x=\operatorname{Re}s>0$, require simultaneously
\begin{equation}\label{eq:sector-jets}
 \frac{(x/4)^j}{j!}\left|\partial_s^j G^L_{a,b}(s;c)\right|
 \le e^{-N}\qquad
 (|\operatorname{Im}s|\le Kx,\ j\ge0,\ a\in\mathbb Z)
\end{equation}
in each of the three lattices.
\begin{enumerate}
\item If $\sum bKN^2\le\rho p/\log R$, there are
$\exp(\Omega(p))$ binary vectors supported on $R/2<\|n\|\le R$
such that every pairwise difference $c$ of distinct vectors has
$\gg p$ nonzero coordinates, satisfies \eqref{eq:sector-jets},
has zero coefficient sum at each squared normal length and
annihilates all shell rows through $U$ in all three lattices.
For each fixed $\epsilon>0$ and each lattice, some shell through
$R^{6+\epsilon}$ distinguishes the pair for all sufficiently large $R$.
\item If $\sum bKN\le\rho p/\log R$, there is a real subspace
of dimension at least $p/2$ annihilating the same exact rows on which
every Euclidean unit vector satisfies \eqref{eq:sector-jets}.
\end{enumerate}
In both cases one may also prescribe at most $p/\log^2 R$
additional integer rows with entries bounded by a fixed power of $R$
to be killed exactly.
\end{theorem}
\begin{proof}
The constraints have three roles. Exact shell values remove
the initial segment. Sums over each normal length remove the
dual terms at transverse level zero, which would otherwise
survive at arbitrarily small real parts. On the remaining
scales we approximate the probes using finitely many rows.
Counting these rows gives the real dimension bound. Counting
the possible rounded values on them gives the binary bound.

\paragraph{Reduction to values.}
Constants in this proof are independent of the collection of triples.
In both budgets $b,K,N\le R^3$ for large $R$.
It suffices to treat the series without differentiation for
$|\operatorname{Im}s|\le2Kx$.
Indeed a circle of radius $x/4$ stays in that larger sector,
so Cauchy's inequality gives every stated bound.

Impose one zero sum for each squared normal length $m\le R^2$.
These $O(R^2)$ constraints cost $o(p)$ dimensions and at most
$O(R^2\log p)=o(p)$ in logarithmic record size on binary vectors.
The additional prescribed rows also have these costs. Recording
all three exact prefixes costs at most $O(U\log R)$ in logarithmic
size by the polynomial shell bounds. We consider vectors killing
these rows with $\|c\|_\infty\le1$.

\paragraph{Small real parts.}
When $0<x<R^{-24}$ we may restore the missing prefix since it
vanishes, at the cost of the exterior factor $e^{xU}\le2$.
The BCC and FCC masks depend only on $t$ modulo four, so finite
Fourier expansion reduces the sum to SC twists of reduced
denominator $b'\le4b$. For a reduced twist $a'/b'$ the
finite Fourier expansion and Poisson summation as in
Theorem~\ref{thm:progression-cut} give frequencies $k/b'$ with weights
\[
 (b')^{-3}\sum_{v\bmod b'}e((a'\|v\|^2-k\cdot v)/b').
\]
They have modulus at most one and depend only on $\|k\|^2$.
Indeed, split off the odd part by the Chinese remainder theorem
and complete the square there. On a factor two the sum vanishes
unless all coordinates are odd, equivalent to $\|k\|^2\equiv3\bmod8$.
On a factor $2^j$ with $j\ge2$, translating one variable by
$2^{j-1}$ forces all coordinates of $k$ even, equivalent to
$4\mid\|k\|^2$. Then complete the square using $k/2$ and the
inverse of the odd multiplier. The unit factors from splitting
the character preserve these tests.

For $q_n(k)=0$ primitivity gives $k=ln$ with $l\in\mathbb Z$.
The weight and the axial transform then depend only on $l,m$,
so the imposed sums cancel this entire contribution. Otherwise
$q_n(k)=\|n\times k\|^2/m\ge R^{-2}$. Splitting the transverse
Gaussian in halves gives the bound
\[
 R^{O(1)}x^{-O(1)}
 \exp\left(-\frac{\pi^2 R^{-2}x}{2(b')^2|s|^2}\right).
\]
For uniformity as $x$ tends to zero, the remaining Gaussian
has decay coefficient $\gg 1/(b^2K^2x)\gg1$.
At fixed axial integer the projected points are unit separated,
so the remaining transverse sum is bounded. For axial integer $h=n\cdot k\ne0$
the integration by parts bound in the proof of
Theorem~\ref{thm:cutoff} bounds $|sI_s(|h|/(b'\sqrt m))|$
by $O(|s|(1+K)^2(b')^2m/h^2)$, summable over $h$.
At zero it is $1/2$. All remaining factors are polynomial in
$R,1/x$. The exponent in absolute value is $\gg R^{-14}/x$. This absorbs both
the prefactor and $N\le R^3$, uniformly down to $x=0$ from above.

\paragraph{One finite set of features for all other scales.}
For $x\ge R^{-24}$ truncate $u=t-U$ at $R^{30}$.
The discarded tail is at most $\exp(-R^5)$ by the polynomial
shell bound and geometric summation. Partition $1\le u\le R^{30}$
into dyadic intervals $[u_0,2u_0)$, subdividing each into $32K$
equal parts. For a part with centre $y$ put $w=u_0/(16K)$.
On $|z-y|\le w$ we have $\operatorname{Re}(sz)\ge0$ since
$|s|\le3Kx$. On the part, $|(u-y)/w|\le1/4$.
Thus $\exp(-su)$ has a polynomial approximation in $(u-y)/w$
of degree $8N-1$ with coefficients of modulus at most one
and error at most $2\cdot4^{-8N}$. This follows by the Cauchy
coefficient bound on the disk of radius $w$.

For each lattice, part, residue $v\bmod b$ and $0\le l<8N$ take
the real feature row
\[
 F(n)=\sum_{\substack{u\ {\rm in\ part}\\1\le u\le R^{30}\\
                     U+u\equiv v\bmod b}}
          M_{U+u}^L(n)\left(\frac{u-y}{w}\right)^l .
\]
The $O(\log R)$ dyadic intervals give $32K$ parts each,
with $b$ residues and $8N$ powers in each of three lattices.
Thus there are $O(bKN\log R)$ rows per triple, uniformly in
$s$ and $a$. Each entry is polynomially bounded since the
power has modulus at most one, $t\le U+R^{30}$ and there
are at most $R^{30}$ summands, and the same features serve every numerator
$a$ by multiplying coefficients by $e(av/b)$. In particular the
choice of $s$ changes only the Taylor coefficients multiplying
these rows. There is no discretization of the complex sector.
For each probe,
the sum of approximation errors against $c$ is bounded by
$R^{O(1)}4^{-8N}$, which is at most $e^{-2N}$ for large $C_0$.
This step also works for any finite weight holomorphic and bounded
by one on the indicated local disks, using its values on each part.

\paragraph{Integer inputs.}
On each binary vector record the exact constraints above and the
dot products with the entrywise rounded rows $\lfloor e^{4N}F\rfloor$.
Each rounded row costs $O(N+\log R)=O(N)$ in logarithmic record
size. The total cost is
\[
 o(p)+O(U\log R)+O\left(\log R\sum bKN^2\right).
\]
For small enough $\rho$ this is less than one quarter of the
logarithm of the number of binary vectors on the long list, which
has size $m_*=(7/8+o(1))p$ by the ball count. One fibre therefore
contains at least $2^{3m_*/4}$ vectors. Greedily deleting Hamming
balls of radius $\lfloor m_*/8\rfloor$, of size at most
$(m_*+1)(8e)^{m_*/8}$, retains exponentially many mutually
separated vectors. Each difference pairs with a feature row to
within $p e^{-4N}$ of zero. Summing over the polynomially many
features for its triple and adding the two tail errors gives
\eqref{eq:sector-jets}. The height-one detection bound
\eqref{eq:heightcut} gives the distinguishing shell in each lattice.

\paragraph{Real inputs.}
Impose the unrounded feature rows exactly on the full ball. Their
total number is $O(\log R\sum bKN)$. For small enough $\rho$ the
common kernel with the exact constraints has dimension at least
$p/2$. Only the approximation and truncation errors remain.
\end{proof}

For $b=K=1$, the binary differences have signal at most
$\exp(-c\sqrt{p/\log R})$ and the real subspace has signal at
most $\exp(-cp/\log R)$, by the respective choices of $N$.
In particular, on that subspace any signed combination of the
normalized probes with total absolute coefficient mass $W$ has
operator norm at most $W\exp(-cp/\log R)$. This applies also to
integration against a finite complex measure of total variation $W$.
A lower bound by an inverse polynomial requires exponential cost.
The choice of probes may depend on the input since the estimate
is simultaneous. The series still determines every shell by
analytic uniqueness. The theorem concerns stable recovery and
does not establish an exact rank delay beyond the prescribed prefix.

Call the complex linear functional $(x/4)^j\partial_s^jG^L_{a,b}/j!$
a normalized probe. Its aperture is the allowed ratio
$|\operatorname{Im}s|/\operatorname{Re}s$.

\begin{corollary}[Aperture cost for synthesizing actual shell rows]
\label{cor:aperture}
For an aperture $K>0$, fix $0<\gamma\le1$ and $D>0$. Use $U=0$, $b=1$ and the
normalized probes of \eqref{eq:sector-jets} in all three lattices.
Suppose at least $\gamma p$ independent raw shell rows through
$T\le R^D$ can each be represented exactly by integrating these
probes on $|\operatorname{Im}s|\le K\operatorname{Re}s$
against a complex measure of total variation at most $R^D$.
Then $K\gg_{\gamma,D}p/\log^2 R$.

For the variant where the probes themselves are truncated at
$T\le C p$, the necessary aperture improves to
$K\gg_{\gamma,D,C}p/\log R$. Conversely, aperture $\pi T/\log R$
suffices to synthesize every row through $T$ at cost at most $R$,
for either choice of probes.
\end{corollary}
\begin{proof}
Take $N=\lceil C_1\log R\rceil$ with $C_1$ sufficiently large in
terms of $D$ and the preceding theorem. Replace $K$ by its ceiling,
at least one. For the infinite series the real construction has
codimension at most $\gamma p/2$ if $KN\log R\le c_\gamma p$,
by decreasing the budget constant. For the truncated series
impose all three sets of raw rows through $\lfloor\gamma p/24\rfloor$
exactly. Only $O_{\gamma,C}(1)$ dyadic intervals remain. The same
disk approximation works for every $x>0$ without either tail
estimate. Thus codimension at most $\gamma p/2$ follows already
from $KN\le c_{\gamma,C}p$. In both cases the probes are bounded
by $e^{-N}$ on unit vectors of this subspace.

Let $B$ consist of $m\ge\gamma p$ independent synthesized rows.
Then $\det(BB^{\mathsf T})\ge1$ by integrality. By the min--max
principle at least $m/2$ of the $m$ singular values are at most
$\sqrt m R^D e^{-N}$, whereas every singular value is at most
$R^{O_D(1)}$ by the entry bounds. Taking $C_1$ large makes their
product less than one, a contradiction in the indicated budgets.
This proves both lower bounds without assuming that any particular
prefix has high rank.

Finally take $x=(\log R)/T$ and integrate the zeroth probe at
$s=x+iy$, $-\pi\le y\le\pi$, against
$e^{xt+iyt}\,dy/(2\pi)$. Fourier orthogonality extracts precisely
row $t$, and $e^{xt}\le R$. This recovers the raw observations.
It makes no assertion about the conditioning of their inverse.
\end{proof}

\FloatBarrier
\section*{Declarations}
\addcontentsline{toc}{section}{Declarations}

\subsection*{Use of artificial intelligence}
During preparation of this work, the author used OpenAI ChatGPT
and Codex to assist with mathematical exploration, manuscript
revision, verification code, and checks of numerical results and
references. After using these tools, the author reviewed and edited
the content as needed and takes full responsibility for the content
of the publication.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
Extract \texttt{verification.tar.gz}. The README gives the scope of
the eight certificates. In \texttt{verification/main/}, run
the following command to replay them and compare the printed
SHA-256 digest with the one below.
\begin{center}
\texttt{uv run -{}-frozen -{}-no-dev verify-shells}\\
{\small\texttt{76df2701943010b24489fb8223955edd122af61ea0052fd6bd1ac98d6add049d}}
\end{center}

\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plainurl}
\bibliography{references}

@article{baranyKantor1999,
  author = {B{\'a}r{\'a}ny, Imre and Kantor, Jean-Michel},
  title = {Universal counting of lattice points in polytopes},
  journal = {Publ. Inst. Math. (Beograd) (N.S.)},
  volume = {66(80)},
  year = {1999},
  pages = {16--22},
  eprint = {math/9905109},
  archivePrefix = {arXiv}
}

@article{ciccariello2021,
  author = {Ciccariello, Salvino},
  title = {Algebraic approximations of a polyhedron correlation function stemming from its chord-length distribution},
  journal = {Acta Cryst. A},
  volume = {77},
  number = {1},
  year = {2021},
  pages = {75--80},
  doi = {10.1107/S2053273320014229},
  eprint = {2012.01154},
  archivePrefix = {arXiv}
}

@article{mallowsClark1970,
  author = {Mallows, C. L. and Clark, J. M. C.},
  title = {Linear-intercept distributions do not characterize plane sets},
  journal = {J. Appl. Probab.},
  volume = {7},
  number = {1},
  year = {1970},
  pages = {240--244},
  doi = {10.2307/3212164}
}

@article{mallowsClark1971,
  author = {Mallows, C. L. and Clark, J. M. C.},
  title = {Corrections to ``{Linear-intercept} distributions do not characterize plane sets''},
  journal = {J. Appl. Probab.},
  volume = {8},
  number = {1},
  year = {1971},
  pages = {208--209},
  doi = {10.2307/3211851}
}

@article{garciaPelayo2016,
  author = {Garc{\'i}a-Pelayo, Ricardo},
  title = {Pairs of subsets of regular polyhedra with the same distribution of distance},
  journal = {Appl. Math. Sci.},
  volume = {10},
  number = {26},
  year = {2016},
  pages = {1285--1297},
  doi = {10.12988/ams.2016.6396}
}

@misc{harcos2015,
  author = {Harcos, Gergely},
  title = {Weil's bound for {Kloosterman} sums},
  year = {2015},
  howpublished = {\url{https://users.renyi.hu/~gharcos/weil.pdf}}
}

@book{matheron1975,
  author = {Matheron, Georges},
  title = {Random Sets and Integral Geometry},
  publisher = {Wiley},
  address = {New York},
  year = {1975}
}

@book{gardner2006,
  author = {Gardner, Richard J.},
  title = {Geometric Tomography},
  edition = {2},
  series = {Encyclopedia of Mathematics and its Applications},
  volume = {58},
  publisher = {Cambridge University Press},
  year = {2006}
}

@article{averkovBianchi2009,
  author = {Averkov, Gennadiy and Bianchi, Gabriele},
  title = {Confirmation of {M}atheron's conjecture on the covariogram of a planar convex body},
  journal = {J. Eur. Math. Soc.},
  volume = {11},
  year = {2009},
  pages = {1187--1202},
  eprint = {0711.0572},
  archivePrefix = {arXiv}
}

@article{bianchi2009,
  author = {Bianchi, Gabriele},
  title = {The covariogram determines three-dimensional convex polytopes},
  journal = {Adv. Math.},
  volume = {220},
  year = {2009},
  pages = {1771--1808},
  doi = {10.1016/j.aim.2008.11.011},
  eprint = {0805.1605},
  archivePrefix = {arXiv}
}

@article{gardnerGronchiZong2005,
  author = {Gardner, Richard J. and Gronchi, Paolo and Zong, Chuanming},
  title = {Sums, projections, and sections of lattice sets, and the discrete covariogram},
  journal = {Discrete Comput. Geom.},
  volume = {34},
  year = {2005},
  pages = {391--409},
  doi = {10.1007/s00454-005-1169-z}
}

@article{averkovLangfeld2012,
  author = {Averkov, Gennadiy and Langfeld, Barbara},
  title = {On the reconstruction of planar lattice-convex sets from the covariogram},
  journal = {Discrete Comput. Geom.},
  year = {2012},
  doi = {10.1007/s00454-012-9416-6},
  eprint = {1011.5530},
  archivePrefix = {arXiv}
}

@article{averkovLangfeld2016,
  author = {Averkov, Gennadiy and Langfeld, Barbara},
  title = {Homometry and direct-sum decompositions of lattice-convex sets},
  journal = {Discrete Comput. Geom.},
  year = {2016},
  doi = {10.1007/s00454-016-9786-2},
  eprint = {1412.7676},
  archivePrefix = {arXiv}
}

@article{delNinPetrache2021,
  author = {Del Nin, Giacomo and Petrache, Mircea},
  title = {Continuum limits of discrete isoperimetric problems and {W}ulff shapes in lattices and quasicrystal tilings},
  journal = {Calculus of Variations and Partial Differential Equations},
  volume = {61},
  pages = {226},
  year = {2022},
  doi = {10.1007/s00526-022-02318-0}
}

@article{brion1988,
  author = {Brion, Michel},
  title = {Points entiers dans les poly\`edres convexes},
  journal = {Ann. Sci. \'Ec. Norm. Sup\'er. (4)},
  volume = {21},
  number = {4},
  year = {1988},
  pages = {653--663},
  doi = {10.24033/asens.1572}
}

@article{barvinokWoods2003,
  author = {Barvinok, Alexander and Woods, Kevin},
  title = {Short rational generating functions for lattice point problems},
  journal = {J. Amer. Math. Soc.},
  volume = {16},
  year = {2003},
  pages = {957--979},
  eprint = {math/0211146},
  archivePrefix = {arXiv}
}

@article{macdonald1971,
  author = {Macdonald, Ian G.},
  title = {Polynomials associated with finite cell-complexes},
  journal = {J. London Math. Soc. (2)},
  volume = {4},
  year = {1971},
  pages = {181--192},
  doi = {10.1112/jlms/s2-4.1.181}
}

@book{beckRobins2015,
  author = {Beck, Matthias and Robins, Sinai},
  title = {Computing the Continuous Discretely},
  edition = {2},
  series = {Undergraduate Texts in Mathematics},
  publisher = {Springer},
  year = {2015}
}

@book{schneider2014,
  author = {Schneider, Rolf},
  title = {Convex Bodies: The {B}runn--{M}inkowski Theory},
  edition = {2},
  series = {Encyclopedia of Mathematics and its Applications},
  volume = {151},
  publisher = {Cambridge University Press},
  year = {2014}
}

@article{kodama2006,
  author = {Kodama, Katsuaki and Iikubo, Satoshi and Taguchi, Tomitsugu and Shamoto, Shin-ichi},
  title = {Finite size effects of nanoparticles on the atomic pair distribution functions},
  journal = {Acta Cryst. A},
  volume = {62},
  year = {2006},
  pages = {444--453},
  doi = {10.1107/S0108767306034635},
  eprint = {cond-mat/0511246},
  archivePrefix = {arXiv}
}

@article{gelisioScardi2016,
  author = {Gelisio, Luca and Scardi, Paolo},
  title = {100 years of {D}ebye's scattering equation},
  journal = {Acta Cryst. A},
  volume = {72},
  year = {2016},
  pages = {608--620},
  doi = {10.1107/S2053273316014881}
}

@article{cervellino2010,
  author = {Cervellino, Antonio and Giannini, Cinzia and Guagliardi, Antonietta},
  title = {{DEBUSSY}: a {D}ebye user system for nanocrystalline materials},
  journal = {J. Appl. Cryst.},
  volume = {43},
  year = {2010},
  pages = {1543--1547},
  doi = {10.1107/S0021889810041889}
}

@inproceedings{glasnerFrenkel2007,
  author = {Glasner, Dana and Frenkel, Anatoly I.},
  title = {Geometrical characteristics of regular polyhedra: application to {EXAFS} studies of nanoclusters},
  booktitle = {X-Ray Absorption Fine Structure -- XAFS13},
  series = {AIP Conf. Proc.},
  volume = {882},
  year = {2007},
  publisher = {American Institute of Physics}
}

@article{jentys1999,
  author = {Jentys, Andreas},
  title = {Estimation of mean size and shape of small metal particles by {EXAFS}},
  journal = {Phys. Chem. Chem. Phys.},
  volume = {1},
  year = {1999},
  pages = {4059--4063},
  doi = {10.1039/A904654B}
}

@article{zaman2017,
  author = {Zaman, Asif},
  title = {Primes represented by positive definite binary quadratic forms},
  journal = {The Quarterly Journal of Mathematics},
  volume = {69},
  number = {4},
  pages = {1353--1386},
  year = {2018},
  doi = {10.1093/qmath/hay028}
}

@article{rosakis2014,
  author = {Rosakis, Phoebus},
  title = {Continuum surface energy from a lattice model},
  journal = {Networks and Heterogeneous Media},
  volume = {9},
  year = {2014},
  pages = {453--476},
  doi = {10.3934/nhm.2014.9.453}
}

@misc{schneider2017,
  author = {Schneider, Rolf},
  title = {A {Brunn--Minkowski} theory for coconvex sets of finite volume},
  year = {2017},
  eprint = {1706.03573}, archivePrefix = {arXiv}
}

@article{duke1988,
 author={Duke, William},
 title={Hyperbolic distribution problems and half-integral weight {Maass} forms},
 journal={Inventiones Mathematicae}, volume={92}, pages={73--90}, year={1988}
}

@article{dukePillot1990,
 author={Duke, William and Schulze-Pillot, Rainer},
 title={Representation of integers by positive ternary quadratic forms and equidistribution of lattice points on ellipsoids},
 journal={Inventiones Mathematicae}, volume={99}, pages={49--57}, year={1990}
}

@article{patterson1944,
 author={Patterson, A. L.}, title={Ambiguities in the {X}-Ray Analysis of Crystal Structures},
 journal={Physical Review}, volume={65}, pages={195--201}, year={1944},
 doi={10.1103/PhysRev.65.195}
}

@inproceedings{skiena1990,
 author={Skiena, Steven and Smith, Warren D. and Lemke, Paul},
 title={Reconstructing Sets from Interpoint Distances (Extended Abstract)},
 booktitle={Proceedings of the Sixth Annual Symposium on Computational Geometry},
 pages={332--339}, publisher={ACM}, year={1990}, doi={10.1145/98524.98598}
}

@incollection{lemke2003,
 author={Lemke, Paul and Skiena, Steven S. and Smith, Warren D.},
 title={Reconstructing Sets from Interpoint Distances},
 booktitle={Discrete and Computational Geometry}, pages={597--631},
 publisher={Springer}, year={2003}, doi={10.1007/978-3-642-55566-4_27}
}

@misc{aka2015,
 author={Aka, Menny and Einsiedler, Manfred and Shapira, Uri},
 title={Integer Points on Spheres and Their Orthogonal Lattices},
 year={2015}, eprint = {1502.04209}, archivePrefix = {arXiv}
}

@article{brionVergne1997,
  author = {Brion, Michel and Vergne, Mich{\`e}le},
  title = {Residue formulae, vector partition functions and lattice points in rational polytopes},
  journal = {J. Amer. Math. Soc.},
  volume = {10},
  number = {4},
  pages = {797--833},
  year = {1997},
  doi = {10.1090/S0894-0347-97-00242-7}
}

@article{mackenzie1962,
  author = {Mackenzie, J. K. and Moore, A. J. W. and Nicholas, J. F.},
  title = {Bonds broken at atomically flat crystal surfaces---{I}: Face-centred and body-centred cubic crystals},
  journal = {J. Phys. Chem. Solids},
  volume = {23},
  number = {3},
  pages = {185--196},
  year = {1962},
  doi = {10.1016/0022-3697(62)90001-X}
}
\end{document}